\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Nonlinear Images and Exterior Density Profiles},pdfauthor={Fengyou Sun},pdfsubject={The Halo Programme, maximal operators and differentiation bases}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\B}{\mathcal B}

\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\diam}{\operatorname{diam}}

\allowdisplaybreaks[2]
\title[Nonlinear images and exterior density profiles]{Beyond the Halo Conjecture: Nonlinear Images and Exterior Density Profiles}
\author{Fengyou Sun}
\date{December 31, 2026}
\theoremstyle{plain}
\newtheorem{imageresult}[theorem]{Theorem}
\newtheorem{imagecorollary}[theorem]{Corollary}
\newtheorem{imageproposition}[theorem]{Proposition}
\newtheorem{flatlemma}[theorem]{Lemma}
\newtheorem{nextimage}[theorem]{Theorem}
\begin{document}
\begin{abstract}
Two homothety-invariant differentiation bases constructed by
rational cuts have opposite differentiation behaviour. We
prove that every dimension-lowering $C^1$ submersion sends
them to the same family of averaging sets, even with
restrictions on both source and image diameters. Finite
linear programs determine the halo and two exterior density
profiles. At almost every point outside a measurable test
set, the profiles bound the upper fraction of an image
occupied by that set. One rule requires both diameters to
shrink. The other requires only the images to shrink. A
single test of arbitrarily small positive measure attains
both bounds almost everywhere on its complement in the range.

For scalar submersions the possible constant profiles are
exactly $\{0\}\cup[2/3,1]$. We classify measurable pairs on
flat values and, separately, on ranges where all fibres are
nonflat. We give a joint prescription when the nonflat values
approach an end of the range. When they are confined between
flat levels, a gap between the profiles forces at least
$\exp(c h^{-\alpha})$ components on a positive fraction of
horizontal sections of the inverse window at image scale $h$.
In every source dimension at least three we construct a smooth
map with confined nonflat values for which the two profiles
are $2/3$ and $1$ almost everywhere on the same interval.
\end{abstract}
\maketitle

\section{What the image of a region remembers}\label{intro}
A set average after projection weighs each point of the
image by the same amount. An average taken before projection
weighs it according to the mass of its preimage. These
operations agree for a product projected onto a factor.
For disconnected regions the difference can persist even
as the regions shrink. We ask how large the density of
a measurable set can appear to an observer outside it.

Take a $C^1$ submersion $F:\R^D\to\R^q$, $1\le q<D$,
and a specified source family $\mathcal A$.
An observer $v$ may use any image $F(R)$ containing $v$.
Write $Z=F(\R^D)$. We use the upper limits of
\[
                  \frac{|E\cap F(R)|}{|F(R)|}
\]
under two rules. In $D^*E(v)$ both $\diam R$ and
$\diam F(R)$ tend to zero. In $D^*_{\rm im}E(v)$ only
$\diam F(R)$ tends to zero. Each upper limit is the
decreasing limit of suprema under strict cutoffs. The
sharp profiles are the least measurable almost-everywhere
bounds for these quantities on $Z\setminus E$, valid for
each measurable $E$. The exceptional set may depend on
$E$. Theorem~\ref{localclass} proves existence and
simultaneous attainment. In the scalar discussion we
write $p=d^*$ and $q=d^*_{\rm im}$, using $q$ for the
second profile once the target dimension has been fixed
at one. A scalar value is flat if $\nabla_y F$ vanishes
everywhere on its level, with $(x,y)\in\R\times\R^{D-1}$.
The remaining values form the open set $U$.

\subsection*{Main results}
For the pair with rational cuts, Theorem~\ref{cutimages}
classifies proper linear images. Theorems~\ref{diffimage}
and~\ref{analyticimage} show how this classification can fail
for a real-analytic submersion. The two image families still
coincide and their numerical halo is infinite at every $t>1$.
For these same images Theorems~\ref{smallimage}
and~\ref{cutoffimage} distinguish a fixed source cutoff
$\delta>0$ from a limit of shrinking sources. At any fixed
positive image cutoff the transition from finite to infinite
halo occurs at
\[
              t_\delta=1+\frac{1}{1+e^{\delta/(2\sqrt2)}} .
\]
The common part of the rows can meet a single small test.
The cuts must also retain at least half the parent area. In
logarithmic coordinates the least expensive half lies on the
left. This accounts for the dependence on $\delta$. As the
source cutoff shrinks, $t_\delta$ tends to $3/2$.
Corollary~\ref{extdensity} shows that almost everywhere
outside any measurable set the upper density is at most $2/3$,
even if only the images are required to shrink. A single set
of arbitrarily small measure attains this bound almost
everywhere on its complement.
Proposition~\ref{zerofibre} determines both pointwise limits
at the exceptional value zero.

Theorem~\ref{nonlinearclass} extends this analysis to the same
rational cuts in every dimension $D\ge2$. For maps of the form
$H(x+g(y))$ the relevant weight is $|H'|$. One minimizes the
fraction of that weight carried by half of an interval, subject
to the two diameter bounds. The theorem distinguishes variation
that becomes small at a fixed scale from variation that becomes
small only at shrinking scales. It also treats sign-changing
vertical factors. Theorem~\ref{coupledmap} allows interaction
between the horizontal and vertical variables. For the hyperbolic
sine the two cutoffs enter a single explicit formula.
The distribution of vertical values matters even for analytic
maps. Theorem~\ref{spikemap} constructs one with infinite halo
at every $t>1$ under both restrictions and sharp exterior
density one. Theorem~\ref{equaldiff} shows that two analytic
maps with bounded gradients and identical sets of differentials
on corresponding fibres can have different thresholds.

\subsection*{A classification for arbitrary submersions}

For the same pair of bases, Theorems~\ref{geoment}--\ref{localclass}
give exact criteria for every $C^1$ submersion to a lower
dimension. They depend on full images and on source volumes
above target boxes. A small portion of the source can cover
a large part of the target because local sections have zero
source volume. Consequently the region used to test an average
and the region reached by successful averages can be different.
The resulting finite linear programs determine the whole halo.
Even when the transition varies with the diameter bounds,
blow-up at a finite threshold greater than one is automatic.
For a bounded collection with totally bounded test kernels,
\eqref{netcost29} quantifies the error of replacing the tests
by a finite list while retaining the observer unions.
Formula \eqref{compactentry30} determines the infimum of the
possible approximation radii from weak limits of indicators.

The local problem asks for the least almost-everywhere bound
on upper density off every measurable set. The answer is a
function of the target point. Both versions, with and without
a shrinking source requirement, are attained off one arbitrarily
small test set. Theorem~\ref{continuumimage} realizes every
constant $d$ strictly between $2/3$ and one with threshold
$1/d$. Proposition~\ref{escapethreshold} shows how the global
halo can be infinite at all $t>1$ even when both local bounds
vanish.

For a scalar submersion on $\R^D$, $D\ge2$,
Theorem~\ref{constantspectrum} proves that \emph{no positive
constant sharp exterior density below $2/3$ occurs}. Two
geometric facts explain the gap. On fibres with arbitrarily
small positive ratios of transverse to horizontal derivative,
the common masks give density at least $2/3$ almost everywhere.
On fibres where this ratio stays away from zero,
Theorem~\ref{localdichotomy} leaves only zero and one almost
everywhere. Here a path in the fibre crosses the gaps of
each sufficiently late parent. For earlier parents, enlarging
a target test a bounded number of times reaches an interval
as long as the hull of the original image. The proof works
even if the enclosing source cube has a much larger image.
Corollary~\ref{globalgap} gives the corresponding global
alternative under a uniform positive lower bound on the ratio.

Theorem~\ref{flatspectrum} explains how a nonconstant profile
can nevertheless take values between zero and $2/3$.
At a flat value every preimage lies on a plane where the
map is constant. If the number of such planes is finite, the
sharp profile is almost everywhere zero in the flat interior
and one on its boundary. Infinitely many planes allow a
different outcome. With the flat set prescribed to be a
compact interval inside the range, smooth maps realize every
measurable pair $0\le p\le q\le1$ there. Here $p$ requires
both diameters to shrink, while $q$ requires only the image
diameter to shrink. The construction changes a short portion
of each of many separate inverse branches. Lemma~\ref{flatselect}
controls all other placements in both source families.
Corollary~\ref{flatanalytic} gives the analytic obstruction.

\paragraph{What the two profiles measure.}
Mapping an averaging region onto a line forgets how
much source volume lies above each point of its image.
For a measurable test $E$ the new average is the fraction
of the image length in $E$. The first profile $p$ asks
how large that fraction can remain outside $E$ when
the original regions and their images both shrink.
The second profile $q$ allows a large region to have
a small image. Both bounds hold almost everywhere for
each test. Their difference records a loss of information
under the map that a single global halo bound cannot detect.

Theorem~\ref{nonflatpair} determines all possibilities when
every fibre is nonflat. One can prescribe measurable pairs
$(0,0)$, $(0,1)$ and $2/3\le p\le q\le1$ on different
parts of the same target interval, even with both active
partial derivatives strictly positive. The proof separates
the effect of changing the slope of a level from the effect
of stretching the source distances required to reach it.
Theorem~\ref{jointpair} gives the joint prescription when
flat values are present and the nonflat values approach
an end of the range. If the nonflat part stays strictly
between flat values, Theorem~\ref{confinedpair} proves
equality there even if the number of horizontal components
grows more slowly than every positive power of the reciprocal
window length.
Without further control of horizontal sections, equality
can fail. In dimension $D\ge3$, Theorem~\ref{confinedgap25}
constructs a smooth submersion with relatively compact
nonflat range and a whole interval on which $p=2/3$
and $q=1$ almost everywhere. In a source of fixed size the
ordinary part of a late row receives tiny amplitude, while
an exceptional abscissa can reach the observer. At short
scales the same arrangement cannot be reused. Theorem~\ref{cost25} bounds below the number of
components of the horizontal inverse windows on a positive
fraction of the transverse sections. For the masks of
\cite{exact}, their full product estimate gives the stronger
bound $\exp(c h^{-\alpha})$ in \eqref{fullorder27}.
Here $h$ is twice the image diameter along a sequence witnessing
a gap, and $c,\alpha>0$ may depend on the observer and the
positive lower bound on source scale.

\section{Bases, averages and linear images}
\subsection*{The observation rule and the cost}
Throughout the Euclidean part of this paper, $\B$ is a nonempty family of
bounded nonempty open sets in $\R^d$. The Busemann--Feller (BF) convention
allows every $x\in R$ to use $R\in\B$. Homothety invariance means that
$u+sR\in\B$ for $u\in\R^d$ and $s>0$. We impose both unless explicitly
stated otherwise. Put
\[
 \avg_R f=\frac1{|R|}\int_R f,\qquad
 M_{\B,\delta}f(x)=
 \sup_{\substack{x\in R\in\B\\\diam R<\delta}}\avg_R|f|,
 \qquad M_\B=M_{\B,\infty}.
\]
The diameter is Euclidean. We use Lebesgue measure, and take
the supremum of an empty family of nonnegative averages to be zero.
Being a differentiation basis requires rows of arbitrarily small
diameter through every point. The stated invariance guarantees
this property. The basis differentiates $f$ if $\avg_R f\to f(x)$ almost
everywhere as $x\in R$ and $\diam R\to0$. A density basis
differentiates every indicator. The halo function, with its
usual extension at small arguments, is
\[
 \Phi_\B(t)=
 \begin{cases}
 t,&0\le t\le1,\\
 \displaystyle\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>1/t\}|}{|E|},&t>1.
 \end{cases}
\]
Here we allow an infinite halo. A family with finite halo
at every finite argument differentiates indicators if it
admits arbitrarily small sets through each point. Indeed
on any bounded window localize the test to a larger box.
Approximate it from within by compact sets. Outside the test
each compact core is missed by all sufficiently small rows,
and the halo bound at any fixed positive level controls the
remaining exceptional measure by a constant times the omitted
measure. Apply also to the complement. We call a density
basis positive if it differentiates every function with
$\int\Phi_{\mathcal B}(|f|)<\infty$, and negative otherwise.
This is the native formulation of the Halo question
\cite{deguzman}. We use $k_R=\ind_R/|R|$. All constants
in comparisons are independent of test functions and
placements unless otherwise specified.

\subsection{The source model and its inputs}
We specify which data from the rational-cut construction
\cite{exact} are needed. They can equally be taken as the
hypotheses on a fixed pair. The distinction between projected sets and
projected probabilities is developed in the companion paper
\cite[Lemma~7.1, Proposition~7.18 and Theorem~7.22]{geometry}.
We include the slab argument and the linear classification
here because the horizontal estimate enters the nonlinear
proofs. Neither argument requires a result from that paper.

\begin{enumerate}
\item The source pair $\mathcal G\subseteq\mathcal D$ consists
of translates and positive homothetic copies of cubes,
products $G_i\times(0,1)^{D-1}$ called parents, and
rational cuts of first-family parents. Both contain all
second-family parents and all allowed cuts. The larger
family also contains the full first-family parents.
For such a parent $P$, assign disjoint pieces
$C_0,C_1,\ldots,C_N$ up to null sets. The ordinary part
$C_0$ is assigned first. The remaining pieces are called
columns. A cut $P\cap O$, with $O$ a finite union of
rational open boxes in normalized coordinates, retains
strictly more than half the volume and the full diameter.
For some choice of up to the allowed number of free columns
it retains strictly less than $c_j|P|$ on each other column
$j\ge1$, where each allowance $c_j$ is positive.
The integer budget and the allowances belong to the given
parent data. For image questions the only further conditions
on these parameters used below are existence of a cut and
the stated strict inequalities.
\item The horizontal prototypes are finite unions of open
intervals. The decomposition, the grid balance and the
two discrepancy estimates used below are spelled out in
the proofs of Theorems~\ref{smallimage}, \ref{cutoffimage}
and Lemma~\ref{flatcorrelation}. They concern each family
separately. The number of prototypes at each stage is
finite. The horizontal data are unchanged when unused
transverse interval factors are adjoined.
\item The external existence input is the pair in
\cite[Theorem 1.1 and Sections 1.1--1.5]{exact}.
The upper halo bound for $\mathcal D$, the horizontal
lower tests and the divergent line witness used in
Theorem~\ref{cutimages} are part of that input.
The proofs of the exterior estimates use the resulting
finite horizontal halo. They do not assume any endpoint
claim about the image families.
\end{enumerate}

\subsection{The projection estimate}
Let $\mathcal H$ be a homothety-invariant BF family in
$\R^{d+k}$ and let $\pi(x,y)=x$. Write
\[
 A_R=\pi R,\quad R_z=\{y:(z,y)\in R\},\qquad
             \ell_R(z)=\frac{|R_z|}{|R|}.
\]
Then $\pi_\#(k_R\,dx\,dy)=\ell_R\,dx$.
Even when $\pi R=A$ exactly, the latter density may be far from
$k_A$. The correct observation for an input constant in the
transverse variable is
\[
       P_{\mathcal H}g(x)=\sup_{R:\,x\in A_R}
                                 \int |g(z)|\ell_R(z)\,dz .
\]
Its strict superlevel sets are open. Use full transverse translations
of the lifts, as guaranteed by homothety invariance.

\begin{lemma}[Testing on large slabs]\label{slab}
For every nonnegative locally integrable $g$ and $\lambda>0$,
\[
 |\{P_{\mathcal H}g>\lambda\}|
 \le\liminf_{L\to\infty}
 \frac{|\{M_{\mathcal H}(g\otimes\ind_{(-L,L)^k})>\lambda\}|}{(2L)^k}.
\]
\end{lemma}
\begin{proof}
Take a finite list of active projected rows with union $U$ and
let $D$ exceed their upstairs diameters. For each $x\in U$ choose
one such region with a point above $x$. Translate this point in
the transverse direction to any $y\in(-L+D,L-D)^k$. The whole
translated region lies in the slab and has unchanged mean of $g$
there. The active volume is at least $|U|(2L-2D)^k$ when $L>D$.
Take the limit and then exhaust the open union.
\end{proof}
\subsection{What becomes of exact coincidence under projection?}

We take the pair constructed by rational cuts in
\cite[Theorem 1.1, Sections 1.1--1.2]{exact}.
It concerns the \emph{unweighted images of the open sets}.

\begin{theorem}[Proper linear images of the pair with rational cuts]\label{cutimages}
Let $\mathcal G\subset\mathcal D$ be that pair in dimension
$D\ge2$, with prescribed order $A$ as in \cite[(1.a)]{exact}.
Thus $A$ is finite, equals $t$ on $[0,1]$, has $A(t)/t$
nondecreasing for $t>0$, and satisfies $A(2t)\lesssim A(t)$
and $A(t)\gtrsim t(1+\log t)$ for $t\ge1$.
Let $P:\R^D\to\R^q$ be a surjective linear map,
$1\le q<D$, and $T=\{0\}\times\R^{D-1}$. Then
\[
                        P\mathcal G=P\mathcal D .
\]
If $\ker P\subseteq T$, the common image is negative with halo
comparable to $A$. Otherwise the common image has linear halo
order and differentiates $L^1_{\rm loc}$.
\end{theorem}
\begin{proof}
We specify the construction data used here. Apart from cubes
and a second family of full parents common to both bases, the
larger basis adds full first-family parents
$R_i=G_i\times Q$, where $G_i\subset(0,1)$ is a finite union of
open intervals and $Q=(0,1)^{D-1}$. All translates and positive
dilates are included. The smaller basis contains the variants
$V=R_i\cap O$ from \cite[(1.h)]{exact}, where $O$ is a finite
union of rational open boxes, $|V|>|R_i|/2$, the diameter is
unchanged, and there are finitely many strict upper volume
constraints on the nonfree columns. At least one variant exists
by \cite[Lemma 1.2]{exact}, applied to the constant test on the
parent at a strict lower threshold.

Fix a variant and keep its free columns. The boundary of $R_i$
is compact and null. Enlarge $O$ by a finite union of rational
open boxes covering that boundary, of total volume less than the
minimum of the positive slacks in the constraints, with any
positive budget if there are no constraints. The new variant
$V'$ is still allowed. In particular it contains the intersection
of $R_i$ with an open neighbourhood of its whole boundary, and
$\diam V'=\diam R_i$ by inclusion. Each fibre meeting $R_i$ meets $V'$.
Indeed move from an interior point along a nonzero kernel vector
to the first exit. Points just before the exit lie in the added
open cover. Thus $PV'=PR_i$. Linear images commute with the
allowed transformations, proving equality.

If $\ker P\nsubseteq T$, then $P|_T$ is onto, since a kernel
vector can cancel the first coordinate of any preimage. All
normalized parents have bounded diameter and their images
contain a translate of $P(\{0\}\times Q)$ of fixed positive
$q$-volume. Each variant has a transverse slice with measure
greater than $1/2$ by Fubini. Its image has measure at least
$c_P>0$ by Fubini again in fixed kernel and complementary
coordinates, since the slices lie in the bounded cube $Q$.
The projected ordinary cube also has fixed positive volume.
Cube enclosure gives the linear conclusion.

If $\ker P\subseteq T$, the functional $(x,y)\mapsto x$
factors through $P$. Choose $P(1,0)$ as the first target basis
vector and complete it by a basis of $P(T)$. In these coordinates
$P(x,y)=(x,Ly)$ with $L$ onto $\R^{q-1}$.
For $q=1$ omit the transverse factor. The projected full parents
have the form $G_i\times LQ$. For every cut,
$|PV|\gtrsim_P |V|\gtrsim |G_i|$ by the same bounded-fibre
argument. Enclose $LQ$ in a fixed translate of an axis-parallel
cube. The family of these enlarged projected parents is a fixed
transverse linear rescaling of the coordinate projections of
the full parents. The latter have halo at most that of
$\mathcal D$ by Lemma~\ref{slab}, since the omitted sections
are constant on each projected parent. Doubling of $A$ absorbs
the fixed enclosure ratio for cuts and parents. The projected
ordinary cubes contribute only linear order.

For the reverse estimate we use two facts from the construction
in \cite[Section 1.5]{exact}. The second family supplies horizontal
indicator tests of order $A$ using translates at one common scale.
The first supplies a finite-$A$-cost line function with unbounded
averages along translates of $sG_i$ with $s\to0$ on a positive
measure set. The horizontal lower tests extend over $LQ$ by the
large slab argument. For the witness, extend constantly on a
bounded transverse box with the unit cube in its interior.
Translate $sLQ$ through the observer in that cube. The diameters
tend to zero and the averages agree eventually. The tensor has
finite native cost by the upper estimate. Since both images
contain all these parents, both are negative.
\end{proof}

The image of the smaller basis can therefore be negative even
though the smaller basis is positive. The boundary cover gives a cut meeting
every fibre that meets the parent. The projected set records only
this incidence. The pushforward of normalized volume also records
the retained fibre volumes. The theorem does not identify those
pushforwards.

\section{What survives for a nonlinear map}

We use ordinary images of open sets, with Lebesgue measure in
the target. In this discussion the numerical halo is defined
by the same strict indicator test even if the image family
is not invariant or its halo is infinite.

\begin{imageresult}[Lower bound from a differential]\label{diffimage}
Let $\mathcal A$ be a homothety-invariant family of finite unions
of bounded open boxes in $\R^D$. Suppose $F:\R^D\to\R^q$ is a
$C^1$ submersion, $1\le q<D$, and $P=DF(z)$. For $\delta>0$
write
\[
 \mathcal I_\delta=\{F(R):R\in\mathcal A,\ 
           \diam R<\delta,\ \diam F(R)<\delta\}.
\]
Then $\Phi_{\mathcal I_\delta}(t)\ge \Phi_{P\mathcal A}(t)$
for every $t>1$. The same inequality holds with $P\mathcal A$
replaced by the union of all $DF(z')\mathcal A$ with
$F(z')=F(z)$.
\end{imageresult}

\begin{proof}
Put $w=F(z)$ and $F_s(u)=(F(z+su)-w)/s$ for $s>0$.
On bounded sets $F_s\to P$ uniformly. Each image $F_s(R)$
is bounded and open by continuity on $\overline R$ and the
submersion theorem. We claim that
\[
                   |F_s(R)\triangle PR|\longrightarrow0.
\]
Here is a quantitative justification that also controls losses
on very narrow boxes. Choose a linear right inverse $J$ of $P$,
and put $e_s=\sup_{u\in R}|F_s(u)-Pu|$. Fix a constituent
open box $B$ of $R$ with centre $u_0$ and inradius $r>0$.
Write $G=PB-Pu_0$ and $\alpha=2\|J\|e_s/r$. For small $s$
with $0<\alpha<1$,
\[
 Pu_0+(1-\alpha)G\ \subseteq\ F_s(B)\
       \subseteq\ Pu_0+(1+\alpha)G .
\]
For the right inclusion, $G$ contains the ball of radius
$r/\|J\|$ about zero and is convex. For the left, write a
point of the smaller copy as $y=Pu$ with
$u=(1-\alpha)v+\alpha u_0$, $v\in B$. Then
$u+Jh\in B$ for $|h|\le e_s$, since $\|J\|e_s<\alpha r$.
The continuous map $h\mapsto y+h-F_s(u+Jh)$ takes this closed
ball into itself and hence has a fixed point by Brouwer's
theorem. This gives $F_s(u+Jh)=y$. If $e_s=0$ the images agree
exactly. Otherwise
\[
 |F_s(B)\triangle PB|
 \le \big((1+\alpha)^q-(1-\alpha)^q\big)|PB|.
\]
Sum over the finitely many boxes to get the claim. The constants
may depend on their inradii and on the chosen right inverse.

Now take a finite nonempty list $A_i=DF(z_i)R_i$ with
$F(z_i)=w$, active on $\ind_E$ at the strict threshold $1/t$,
where $0<|E|<\infty$. Write $A_{i,s}=(F(z_i+sR_i)-w)/s$.
For $\sigma(A)=\int_A(\ind_E-1/t)$ one has
\[
 |\sigma(A_{i,s})-\sigma(A_i)|\le |A_{i,s}\triangle A_i|,
 \qquad
 \left|\left(\bigcup_i A_{i,s}\right)\triangle
             \left(\bigcup_i A_i\right)\right|
 \le\sum_i|A_{i,s}\triangle A_i|.
\]
Fix the list first. Given $\epsilon>0$, take $s$ so small that
the sum is below $\min(\epsilon,\min_i\sigma(A_i))$, which is
positive by strict success. Every row remains successful and
the error in the union volume is below $\epsilon$. Undoing the normalization uses the single
test $w+sE$ and rows $F(z_i+sR_i)$, with $z_i+sR_i\in\mathcal A$.
The common value $w$ makes the translation of the test independent
of $i$. Both volumes in the ratio acquire the factor $s^q$.
The source diameters are $s\diam R_i$, and the image diameters
are $O(s)$ by boundedness of the finitely many normalized images.
This gives both strict cutoffs. Exhaust the open projected level
set by finite lists and then take the supremum over $E$.
\end{proof}

\begin{imageresult}[A real-analytic image of the rational cuts]\label{analyticimage}
For the planar pair in Theorem~\ref{cutimages} put
\[
 h(y)=1+(y-1)^3,\qquad F(x,y)=e^x h(y),\qquad \pi(x,y)=x .
\]
Then $F$ is a surjective real-analytic submersion and
$F^{-1}(0)=\ker DF(0,0)=\R\times\{0\}$. Nevertheless
\[
 F\mathcal G=F\mathcal D,\qquad
 \Phi_{F\mathcal G}(t)\ge\Phi_{\pi\mathcal G}(t)
                  \gtrsim A(t),\qquad t>1 .
\]
The equality of image families persists under any common
restriction on source diameters. With both diameters restricted,
$\Phi_{\mathcal I_\delta}(t)\ge\Phi_{\pi\mathcal G}(t)$
for the family of Theorem~\ref{diffimage} built from
$\mathcal A=\mathcal G$ or $\mathcal D$.
If only the image diameter is restricted, then for every
$\delta>0$,
\[
 \Phi_{\{V\in F\mathcal G:\,\diam V<\delta\}}(t)
       =\Phi_{F\mathcal G}(t)=\infty \qquad(t>1).
\]
There is also a nonnegative compactly supported $g$ with
$\int_{\R}A(g)<\infty$ whose upper averages on the common
image family are infinite on a set of positive measure along
sequences with both diameters tending to zero.
\end{imageresult}

\begin{proof}
The map is onto on $x=0$, and its partial derivatives
$F$ and $3e^x(y-1)^2$ never vanish together. The assertions
at zero follow by substitution. Each fibre $F=c$ is the
unbounded continuous graph
\[
                    y=1+\sqrt[3]{ce^{-x}-1}.
\]
For any copy of a full first-family parent use the corresponding
copy of the enlarged variant $V'$ in Theorem~\ref{cutimages}.
It contains the part of the parent in an open neighbourhood of
the whole boundary. From each point of the parent follow its
fibre in the direction of increasing $x$ to first exit. The
exit occurs at finite $x$ by boundedness, and points just
before it lie in the variant. Thus this one variant of the same
diameter has the entire image of the parent. This proves the
family equality without commuting $F$ with homotheties.

At $z=(0,1)$ one has $DF(z)=\pi$. More explicitly,
\[
 \frac{F(z+s(x,y))-1}{s}
     =\frac{e^{sx}(1+s^3y^3)-1}{s}\longrightarrow x
\]
uniformly on bounded sets. The lower bound now follows from
Theorem~\ref{diffimage} and Theorem~\ref{cutimages} with
$\ker\pi=T$.

\emph{An infinite halo with small images.}
Fix $\delta>0$, $t>1$ and $E=(0,\varepsilon)$, with
$0<\varepsilon<\delta/2$. We show that every
$v\in(0,\delta/2)$ belongs to a successful image of diameter
below $\delta$.

Fix one first-family parent $R=G\times(0,1)$ and an allowed
variant $R\cap O$. Put $l=\inf G$, $r=\sup G$. Choose rational
$c<r$ so close to $r$ that the core
$C=R\cap O\cap\{x<c\}$ still has volume greater than $|R|/2$.
It satisfies all strict upper constraints with the original
choice of free columns. We restore the diameter below.
Choose a homothety $H_s(x,y)=(b_s+sx,1+sy)$ with
$b_s=\log(2v/h(1+s))-sr$. On $R$ we have
\[
 0<F(H_s(x,y))=2v e^{s(x-r)}
               \frac{1+s^3y^3}{1+s^3}<2v<\delta .
\]
For large $s$ the image of $C$ lies in $E$, since it is bounded
above by $2v e^{s(c-r)}$. Also $v\in F(H_s R)$ for large $s$.
Indeed the rightmost interval of $G$ times $(0,1)$ has connected
image with supremum $2v$ and infimum below $v$. Fix such an $s$
and a point $p\in R$ mapping to $v$. Since $F\circ H_s$ is
open and $C$ is nonempty and open, $m=|F(H_s C)|>0$.
The choices of $s,p$ and hence $m$ may depend on $v$.
The test $E$ is common to the whole target interval.

Adjoin to the truncated rational open set $O\cap\{x<c\}$
three rational open boxes about $p$, $(l,0)$ and $(r,1)$.
After intersecting with $R$, the resulting set $V$ contains $p$
and has both extreme corners in its closure, so
$\diam V=\diam R$. The boxes may be chosen with total area
smaller than every remaining positive slack in the finitely
many column bounds. By continuity of the now fixed $F\circ H_s$
we can simultaneously make the sum of the lengths of their
images less than $(t-1)m$. Thus $V$ is an allowed variant,
$F(H_s V)$ contains $v$, and
\[
 \frac{|F(H_s V)\cap E|}{|F(H_s V)|}
       \ge\frac{m}{|F(H_s V)|}>\frac1t.
\]
The output-to-input ratio is at least $\delta/(2\varepsilon)$.
Let $\varepsilon\downarrow0$. This argument uses arbitrarily
large source dilations. An estimate with both cutoffs requires
a separate argument.

\emph{Divergence with both diameters shrinking.}
Use the nonnegative horizontal witness $f$ from
the last part of the proof of Theorem~\ref{cutimages}. Fix a
bounded open interval $I$ containing a positive-measure set of
its divergent observers. Define $g(v)=f(\log v)$ on $\exp I$
and zero elsewhere. Then
\[
 \int_{\R} A(g)=\int_I A(f(u))e^u\,du<\infty .
\]
At each such observer $u$ take a sequence of horizontal rows
$S=a+sG_i\ni u$ with $s\to0$ and $\avg_S f\to\infty$.
Eventually $S\subset I$. For each fixed row and large $b$
the full parent
\[
       (S-\log h(b))\times(b-s/2,b+s/2)
\]
has image $V_b=\exp(S+J_b)$, where
$J_b=\log h((b-s/2,b+s/2))-\log h(b)$ is an interval containing
zero. Its length tends to zero as $b\to\infty$, since
$h'(y)/h(y)\to0$ there. Thus $V_b$ contains $\exp S$ and
$|V_b|\to|\exp S|$ because $S$ has finitely many components.
Choose $b$ separately on each row so that $|V_b|\le2|\exp S|$
and $|J_b|\le s$. For $s\le1$ the source diameter is at most
$\sqrt2\,s$ and $\diam V_b\le 2e^{\sup I+1}s$ by the mean value
theorem. Thus both tend to zero. We have $e^u\in V_b$ and
\[
 \avg_{V_b} g\ge
 \frac{\int_S f(x)e^x\,dx}{2\int_S e^x\,dx}
 \ge \tfrac12 e^{\inf I-\sup I}\avg_S f .
\]
The exponential map preserves positivity of measure on $I$.
The boundary argument above produces the very same images
from the smaller basis at the same source diameters. This is
a statement about target observers. The sources need not all
pass through a single marked point in the plane.
\end{proof}

The horizontal axis is not contained in $T$, whereas
$A(t)\gtrsim t(1+\log t)$. Replacing the linear kernel by the
zero fibre or by the kernel of the differential at the origin
would therefore predict the wrong growth. The divergent witness is measured at the prescribed
source cost $A$. The distinction matters here. Since the
unrestricted image halo is infinite for every $t>1$, a function
of finite cost for this latter halo would have absolute value
at most one almost everywhere and could not have unbounded
averages.

\begin{imageresult}[Simultaneously small sources and images]\label{smallimage}
For the specific planar construction and $F$ of
Theorem~\ref{analyticimage}, with $\mathcal A=\mathcal G$ or
$\mathcal D$, one has
\[
 \Phi_{\mathcal I_\delta}(t)=\infty
          \qquad(\delta>0,\ t\ge3/2).
\]
For every $\epsilon>0$ there is a measurable $E\subset[1,2]$
with $0<|E|<\epsilon$ such that at almost every point of
$[1,2]\setminus E$ there are images containing that point with
both diameters tending to zero and averages of $\ind_E$ strictly
greater than $2/3$. The same $E$ works for both families.
\end{imageresult}

\begin{proof}
We work with the rational variants common to both families.
First we explain why the full parents give the factor $2$.
We then retain just over half of the ordinary part of each
parent while preserving the common part of its projected image.
This reduces the factor to $3/2$.

\emph{The finite tests.}
We specify the data from \cite[Sections~1.1--1.2 and Appendix~C.2,
(10)--(11)]{exact} used in addition to the description in
Theorem~\ref{cutimages}. In a stage with $N$ rows, $N$ running
through large powers of two, put $b=3/2$, $m=\lceil\log_b N\rceil$
and $a=b^{-m}\asymp N^{-1}$. A mask consists of selected cells
of a dyadic grid in $(0,1)$. The grids are nested. Each mesh is
less than $1/1000$ of the previous one. The mask at step $p$,
numbered consecutively across stages of the first family,
retains the fraction $b^{-1}(1\pm 2^{-p-4})$ in every cell of
the immediately preceding grid.

In each of the first $m$ rounds one common mask is followed by
a private mask for each row in order. Let $S$ be the intersection
of these $m$ common masks and $P_i$ the intersection of the $m$
private masks of row $i$. Write $\rho$ for the mesh at the end
of the $m$ rounds. We work with cell interiors, ignoring endpoints
in volume computations. For $R_i=G_i\times(0,1)$ we have
\[
  G_i\subset\overline{S\cup P_i},\qquad
  G_i\cap J\ne\varnothing
  \quad\text{for every open mesh-$\rho$ cell }J\subset S\cup P_i.
\]
Indeed, the ordinary part of $G_i$ imposes $P_i$ and later
private masks. Each column imposes $S$, later column masks and
a private suffix starting after depth $m$, since $a_{ij}>m$
in the notation of \cite{exact}. On a surviving cell use the
ordinary part for $P_i$ and any one column for $S$. Each finite
sequence of the remaining mask conditions retains positive
measure there by successive conditioning.

Let $p_0$ be the first mask index of the stage. For any $k$
distinct masks of this stage the measure of their intersection
is $b^{-k}(1+O(2^{-p_0}))$, uniformly in $k$. Indeed, condition
at each selected step on the preceding grid and multiply the
upper and lower fractions, using $\sum_{p\ge p_0}2^{-p-4}
=O(2^{-p_0})$. Thus $|S|,|P_i|=(1+o(1))a$ uniformly, and
$|P_i\cap P_j|\lesssim a^2$ for $i\ne j$. The same relative
balance holds in each cell of any grid preceding the selected
masks. In particular, if $Z$ is any intersection of $k$ masks
of this stage and $\sigma$ is the mesh immediately before the
stage, then uniformly in intervals $J\subset(0,1)$,
\[
 \left| b^k |Z\cap J|-|J|\right|
             \lesssim 2^{-p_0}|J|+\sigma .
\]
Indeed sum over whole cells and bound the two end cells by
their full masses. Since $\sigma\to0$, the measures
$b^k\ind_Z\,dx$ converge weakly to Lebesgue measure on $[0,1]$,
uniformly over these choices for each continuous test. In particular
$\big|\bigcup_{i\le N/2}P_i\big|\gtrsim1$ by Cauchy--Schwarz,
since $\sum_{i\le N/2}\ind_{P_i}$ has integral bounded below
and bounded second moment.

\emph{The projection and the strict threshold.}
Put $L_\rho(x,y)=x+2\rho y$ and $B_i=L_\rho R_i=G_i+(0,2\rho)$.
Up to endpoints, $(S\cup P_i)+\rho\subset B_i$. Indeed for
$x$ in a surviving mesh-$\rho$ cell choose $g\in G_i$ in that
cell, so $0<x+\rho-g<2\rho$. For $i\le N/2$ at least $N/2$
more masks follow the last mask determining $S\cup P_i$ before
the mesh reaches $\rho$. Thus its closure is a union of closed
grid cells of length at least $1000^{N/2}\rho$ with disjoint
interiors. Enlarging each to the right by $2\rho$ gives
\[
 |B_i|\le(1+2\cdot1000^{-N/2})|S\cup P_i|
       \le (2+\eta_N)|S|
\]
for some $\eta_N>0$ tending to zero, uniformly for $i\le N/2$.

Thus one common set $S+\rho$ of size $O(1/N)$ covers at
least a fraction $1/(2+\eta_N)$ of every $B_i$, whose union
has measure bounded below. The strict endpoint adjustment
below would give success at $1/2$ for the full parents.

\emph{Using rational cuts.}
Let $X_i$ be the ordinary part of $G_i$, the intersection
of all the private masks of row $i$. In the disjoint assignment
of \cite[(1.d)--(1.h)]{exact}, this part is assigned first.
Every remaining column occupies at most $C_* b^{-x_j}|R_i|$
in the plane and $N\le b^{x_j/12}$. Hence
\[
       |X_i|\ge (1-C_*N^{-11})|R_i|.
\]
The ordinary part uses open dyadic cell interiors. Removing
finitely many grid faces where needed does not affect this
estimate or any of the following cell masses.

For $i\le N/2$ let $r_i$ be the mesh of the last private mask
of row $i$ in the first $m$ rounds. Then
$r_i/\rho\ge1000^{N/2}$ and $r_i\le 1000^{-m}=o(a)$.
Up to endpoints $P_i$ consists of $M_i=|P_i|/r_i$ such cells,
where $\min_{i\le N/2}M_i\to\infty$. Take these cells in order from the
left. Let $P'_i$ be the shortest initial list, viewed as a
union of open cells, carrying at least $(1/2+1/N)|X_i|$ of the
ordinary part. Then, uniformly for $i\le N/2$,
\[
 |X_i\cap P'_i|\ge(1/2+1/N)|X_i|>|R_i|/2,\qquad
 a^{-1}\ind_{P'_i}\,dx\ \longrightarrow\
                       \ind_{[0,1/2]}\,dx\quad\text{weakly}.
\]
The strict inequality uses the column estimate above. For the
limit, the right endpoint of the last selected cell tends to
$1/2$ by the interval estimate for $X_i$ and $r_i\to0$.
Indeed the two endpoints bracket the specified quantile.
Apply the same estimate to $P_i$ up to that endpoint.
In particular $|P'_i|=(1/2+o(1))a$. The position of these
cells will matter in Theorem~\ref{cutoffimage}.

The first and second moment argument above
still gives $\big|\bigcup_{i\le N/2}P'_i\big|\gtrsim1$, since
$|P'_i\cap P'_j|\le |P_i\cap P_j|$.

Start the rational open set $O_i$ with
$(X_i\cap P'_i)\times(0,1)$, a finite union of rational open
boxes disjoint in measure from every assigned column.
In each mesh-$\rho$ cell contained in $S$ put a rational open
interval inside that cell about one point of $G_i$ there,
and add its product with $(0,1)$ to $O_i$. Add also such
full-height strips about the two extreme abscissae of $G_i$,
with widths less than $\rho$. All these additions can have
total area less than $\min_j c_j |R_i|$ for the positive
column allowances $c_j$ of \cite[(1.h)]{exact}, since their
number at this stage is finite. Then
$V_i=R_i\cap O_i$ has the parent diameter by the extreme
corners in its closure, has area greater than $|R_i|/2$, and
satisfies all the strict column bounds with no free columns.
Thus it is an allowed variant.

Write $B'_i=L_\rho V_i$. Each surviving mesh-$\rho$ cell in
$P'_i$ meets $X_i$ by the later private masks. Each such cell
in $S$ meets a retained strip over $G_i$. In either case the
whole vertical interval is present at some abscissa in the cell.
The earlier projection argument gives, up to endpoints,
\[
  (S\cup P'_i)+\rho\subset B'_i,\qquad
  |B'_i|\le(1+2\cdot1000^{-N/2})(|S|+|P'_i|)+6\rho .
\]
Indeed $S$ and $P'_i$ are unions, up to endpoints, of cells
of length at least $1000^{N/2}\rho$. Each of the two extreme
strips contributes at most $3\rho$ in projection. It follows
that $|B'_i|\le(3/2+\theta_N)|S|$ for some $\theta_N>0$
tending to zero uniformly, and $\big|\bigcup_i B'_i\big|\gtrsim1$,
where the union is over $i\le N/2$.

\emph{Strict success with one test.}
Start with $S+\rho$. For each $i\le N/2$ add a measurable
subset of $B'_i\setminus(S+\rho)$ of length $\theta_N|S|$,
or that entire difference if it is smaller. For the union $T_N$
of the initial set and these additions,
\[
 |T_N|\le(1+N\theta_N)|S|=o(1),\qquad
                   |B'_i\cap T_N|>\tfrac23|B'_i|.
\]
In fact either the row is covered up to a null set or the test
occupies at least $(1+\theta_N)|S|$ there, which is strictly
greater than $\tfrac23(3/2+\theta_N)|S|$. Overlaps of additions
cause no loss because they are all included in one test.

\emph{Transfer to the image.}
On $0<y<1$, $h'(y)/h(y)$ is continuous, with limits
$+\infty$ at zero and $0$ at one. Choose $y$ with this ratio equal to $2\rho$ and set
$z=(-\log h(y),y)$. Then $F(z)=1$ and $DF(z)=L_\rho$.
Apply Theorem~\ref{diffimage} at this point separately for
each $N$. The ratio $\big|\bigcup_i B'_i\big|/|T_N|$ tends
to infinity, proving the halo assertion at $t=3/2$ and hence
at every $t\ge3/2$.

For the assertion about a single indicator, fix the variants
and the test at each stage before choosing $s=s_N\downarrow0$.
The finite-list proof of Theorem~\ref{diffimage} gives strict
success at $2/3$ on every $F(z+sV_i)$ for $1+sT_N$ and union
measure at least $cs$, with $c>0$ independent of $N$. The test
and images lie in $(1,1+4s)$ for sufficiently small $s$ by
monotonicity near $z$ and the uniform convergence to $L_\rho$
on the unit square after normalization. The source diameters
are at most $\sqrt2\,s$. No uniform estimate in the number
of boxes of $V_i$ is used.

\emph{Replication in the target.}
Multiply this test and its successful images by each
$u=(1+4s)^j$, $j=0,1,\ldots$, with $u(1+4s)\le2$. Translation
of the sources by $(\log u,0)$ realizes this multiplication
exactly and does not change source diameters. The disjoint
intervals $(u,u(1+4s))$ cover $[1,2]$ up to endpoints and
a final gap of length at most $8s$. The union $E_N$ of the
tests has measure at most $C|T_N|$, since each copy has
measure $us|T_N|$ in an interval of length $4us$. The union
$U_N$ of successful images fills at least the fraction $c/4$
of each such interval. Every image has diameter at most $8s$.

Pass to a subsequence with $\sum_N |E_N|<\epsilon$ and set
$E=\bigcup_N E_N$. For every fixed interval $J\subset(1,2)$
the two incomplete end intervals and the final gap have total
length at most $24s_N$. Hence
\[
 \liminf_N |J\cap U_N|\ge (c/4)|J|.
\]
Indeed for every $p$ the set $J\cap\bigcup_{N\ge p}U_N$
has measure at least $(c/4)|J|$ by the preceding bound.
Continuity from above gives the same estimate for
$|J\cap\limsup_N U_N|$, also along any subsequence. The Lebesgue
density theorem excludes a positive-measure complement of
this limsup in $(1,2)$. At every limsup point outside $E$ the
successful images along a subsequence prove the assertion.
\end{proof}

\subsection{The exact transition at a fixed source diameter}

The differential in Theorem~\ref{smallimage} describes the
limit as the source scale tends to zero. At a positive scale
the exponential factor assigns different lengths to the two
ends of the horizontal interval. We now keep this weight in
both estimates.

\begin{imageresult}[Sharp threshold under two diameter restrictions]\label{cutoffimage}
For the specific planar pair in Theorem~\ref{cutimages} and
$F(x,y)=e^x(1+(y-1)^3)$, let $\mathcal A$ be either member of
the pair. For $\delta,\eta>0$ set
\[
 \mathcal I_{\delta,\eta}=
 \{F(R): R\in\mathcal A,\ \diam R<\delta,\ \diam F(R)<\eta\},
 \qquad
 t_\delta=1+\frac1{1+e^{\delta/(2\sqrt2)}} .
\]
Then $\mathcal I_{\delta,\delta}=\mathcal I_\delta$ in the
notation of Theorem~\ref{diffimage}. The numerical halo is
independent of $\eta$ and satisfies
\[
 \Phi_{\mathcal I_{\delta,\eta}}(t)
 \begin{cases}
  <\infty &\text{if }1<t<t_\delta,\\
  =\infty &\text{if }t\ge t_\delta .
 \end{cases}
\]
In particular, with both diameters below $\delta$ and
$1<t<3/2$, the halo is infinite if and only if
\[
                   \delta\ge 2\sqrt2\log\frac{2-t}{t-1}.
\]
\end{imageresult}

\begin{proof}
Translation of every source in a finite list by $(\log c,0)$
multiplies its image by $c>0$. Dilating the test by the same
factor preserves all fractions and the union-to-test ratio.
Taking $c$ sufficiently small imposes any positive image
cutoff. Finite unions exhaust the open strict level sets, so
we can drop the image cutoff throughout. Write
\[
 s_*=\delta/\sqrt2,\qquad I(s)=\int_0^1e^{sx}\,dx,\qquad
 J(s)=\int_0^{1/2}e^{sx}\,dx .
\]
Splitting the unit interval at its midpoint gives
$J(s)/I(s)=1/(1+e^{s/2})$, also at $s=0$.

\emph{Blow-up at the transition.}
Use $V_i,B'_i,S,P'_i,\rho,a$ from Theorem~\ref{smallimage}
and let $s=s_N$ increase strictly to $s_*$ from below.
Choose $z\ge1$ so that
\[
       s^{-1}\log\frac{h(z+s)}{h(z)}=2\rho .
\]
The left side is continuous, tends to zero as $z\to\infty$
and at $z=1$ stays bounded away from zero for large $N$.
Every nonempty vertical section of $V_i$ is the whole
$(0,1)$. Thus the change of variable on that section gives
the exact identity
\[
  A_i:=F\big((-\log h(z),z)+sV_i\big)=\exp(s B'_i).
\]
The source diameter is at most $\sqrt2\,s<\delta$.
Let $T=\exp(s(S+\rho))$. Up to a null set every $A_i$ contains
$T$, and uniformly for $i\le N/2$,
\[
 |T|=s a\big(I(s_*)+o(1)\big),\qquad
 |A_i|\le s a\big(I(s_*)+J(s_*)+o(1)\big).
\]
Indeed the Jacobian is $s e^{sx}$. The measures of $S$ and
$P'_i$ divided by $a$ converge weakly to length on $[0,1]$
and $[0,1/2]$, respectively. The right enlargements by
$2\rho$ and the extreme strips cost only $o(a)$ in the
logarithmic coordinate by the cell count in
Theorem~\ref{smallimage}. The weight there is uniformly bounded.
Also $|\bigcup_i A_i|$ stays bounded below since $s_*>0$
and $|\bigcup_i B'_i|\gtrsim1$.

Choose $\theta_N\downarrow0$ positive with
$|A_i|\le(t_\delta+\theta_N)|T|$. For each row add to $T$
a subset of $A_i\setminus T$ of measure $\theta_N|T|$, or
that whole difference if smaller. The resulting single test
has measure at most $(1+N\theta_N)|T|=o(1)$. Every row is
covered up to a null set or has test fraction at least
$(1+\theta_N)/(t_\delta+\theta_N)>1/t_\delta$.
This proves the infinite half, including equality despite both
strict diameter restrictions.

\emph{Construction data for the upper bound.}
We need estimates uniform over \emph{all} variants, which
may cut both coordinates. Besides the finite horizontal halo
in Theorem~\ref{cutimages}, the argument uses the order and
balance of the masks and an interval discrepancy bound. We record exactly which features
of \cite[Sections~1.1--1.2, Appendix~C.2 and
Corollary~C.6]{exact} enter. Keep $b=3/2$ and let $M$ be the
total private depth of a row. With $X_{i,l}$ the private mask
at depth $l$, the horizontal parent has the form
\[
 X_i=\bigcap_{l=1}^M X_{i,l},\qquad
 G_i=X_i\ \cup\ \bigcup_{j=1}^N
      \left(S\cap Y_j\cap\bigcap_{l>a_{ij}} X_{i,l}\right).
\]
Here $S$ uses the $m=\lceil\log_b N\rceil$ common masks
described above. Each $Y_j$ uses $\ell_j$ masks, all placed
after private depth $m$ and before depth $m+1$. Empty
intersections mean $(0,1)$. We have $m<a_{ij}<M$ and
\[
 b^{a_{ij}-m-\ell_j}\le b^{-x_j},\qquad
                         \sum_j b^{-x_j}=o(1).
\]
Indeed $b^{a_{ij}}\le N F_0(x_j)$ and
$b^{\ell_j}\ge b^{x_j}F_0(x_j)$ with
$F_0(x)=A(b^{x-1})/b^{x-1}$, while $N\le b^m$.
In the first family the sum is at most $N^{-11}$. In the
second, $N=1$, $m=0$ and $x_1\to\infty$. Both families have
the successive balance used in Theorem~\ref{smallimage}, with
steps numbered across stages within each family. Consequently
\[
 |G_i\setminus X_i|=o(b^{-M}),\quad
 |G_i|\sim |X_i|\sim b^{-M},\quad \diam G_i\longrightarrow1
\]
as the stage tends to infinity. For the first estimate sum the
bounds for the individual intersections. The last follows
from the uniform interval estimate for $X_i$ near both ends.
In image enclosures we take closures of the finitely many
mask pieces. Indeed their union agrees with the open $G_i$
up to grid endpoints, so the union of their closures contains
every point of $G_i$. We never infer that a planar null
set has a null image.

One additional fact is needed at fine scales. If $Z_p$ is a
private mask at global step $p$, $\sigma_p$ is the mesh
\emph{immediately before} that step, and $U$ is a product of
any subset of earlier normalized private masks $b\ind_{Z_q}$
on $(0,1)$, then for every interval $D\subset(0,1)$,
\[
 \left|\int_D U(x)(b\ind_{Z_p}(x)-1)\,dx\right|
                                      \le 2^{-p}\sigma_p .
 \tag{D}\label{imraw}
\]
This uses the single identity map in the raw interval test
of \cite[Appendix~A.4, (4), and Appendix~C.2, (12)]{exact}.
For clarity, split $D$ where the earlier masks change.
The tolerance on each piece is $2^{-p}\sigma_p/(K_p b^{pn_*})$
in the notation there, with $K_p$ bounding the number of
pieces and $n_*\ge1$. The multiplier is at most $b^{p-1}$.
Summing gives \eqref{imraw}. There is no pair of maps to separate.
This input is stronger than balance on whole cells alone.

\emph{Choosing an observer outside two auxiliary level sets.}
Fix $1<t<t_\delta$ and suppose the halo is infinite.
Let $M_{\rm int}$ denote the uncentred interval maximal
operator. On the logarithmic line use
$M_{\rm int}^{\,L}$ and $M_{\pi\mathcal D}^{\,L}$ restricted to
diameters below $L=10(1+\delta)$. The latter uses the horizontal
projection in Theorem~\ref{cutimages}. For a measurable test
$E$ of finite positive length and $\xi\in\{-1,1\}$ put
\[
 E_\xi=\{q:\xi e^q\in E\},\quad
 H_\xi=\{M_{\rm int}^{\,L}\ind_{E_\xi}>1/n\},\quad
 K_\xi=\{M_{\pi\mathcal D}^{\,L}\ind_{H_\xi}>1/n\},
 \qquad n\ge2.
\]
The exceptional set
\[
 \{M_{\rm int}\ind_E>1/n\}\ \cup\
              \bigcup_{\xi=\pm1}\{\xi e^q:q\in K_\xi\}
\]
has length at most $C_{n,\delta}|E|$. Indeed, on each unit
interval in the logarithmic line enlarge by $L$ on both sides
for each of the two maximal operations. The ordinary interval
bound and the finite horizontal halo at $n$ give the unweighted
estimate there using $E_\xi$ on the twice enlarged interval.
The ratio of extreme values of $e^q$ on this interval is at
most $e^{1+4L}$. Sum using bounded overlap. This argument
allows $E_\xi$ itself to have infinite length.

For each $n$ choose $E=E_n$ so that the successful union at
height $1/t$ has measure greater than this bound. Choose a
nonzero observer in the union outside the exceptional set
and one successful row through it. Below we suppress $n$ and
take limits as $n\to\infty$, passing to subsequences when needed.
The ratio of image length to the length of its interval hull
is at most $t/n$ by the first exceptional set. Thus ordinary
squares, whose images are intervals, are excluded for large $n$.
The selected source is of the form
\[
  (a_0,z)+sV,\qquad V\subset G_i\times(0,1),\quad
  |V|\ge |G_i|/2,\qquad
  s\sqrt{1+(\diam G_i)^2}<\delta.
\]
The diameter identity holds for full parents and is required
of the variants. In particular $0<s<\delta$.

\emph{Reduction to a narrow logarithmic image.}
Write $H=\max_{0\le y\le1}|h(z+sy)|$ and
$\Delta=h(z+s)-h(z)>0$. The image hull has length at most
$e^{a_0+\delta}(sH+\Delta)$ by varying one coordinate at a
time. The image itself has length at least $c e^{a_0}\Delta$
for an absolute $c>0$. In fact some vertical section of $V$
has length at least $1/2$. Put
$D_0=\max_{0\le y\le1}|z+sy-1|$. Outside
\[
         A_\varepsilon=\{y\in(0,1):|z+sy-1|<\varepsilon D_0\},
            \qquad 0<\varepsilon<1/2,
\]
the derivative in $y$ of $h(z+sy)$ is at least
$3s\varepsilon^2 D_0^2\ge\varepsilon^2\Delta$.
If $A_\varepsilon$ is nonempty, $D_0\le s/(1-\varepsilon)$,
so $|A_\varepsilon|\le4\varepsilon$. Use $\varepsilon=1/16$
on the chosen section and integrate the derivative, using
strict monotonicity. Thus the hull ratio is bounded below by a positive
constant depending only on $\delta$ times $\Delta/(sH+\Delta)$.
It follows that $\Delta/(sH)\to0$. Since $s$ is bounded,
$\Delta/H\to0$, so eventually $h$ has constant nonzero sign
$\xi$ on the entire vertical interval. Put
\[
 c_0=\min_{0\le y\le1}\log|h(z+sy)|,\quad
 v(y)=\frac{\log|h(z+sy)|-c_0}{s},\quad
 w=\frac1s\log\frac H{H-\Delta}\sim\frac{\Delta}{sH}\to0.
\]
The strictly monotone $v$ has range $[0,w]$ on $[0,1]$.
In the coordinate $u$ defined by target value
$\xi\exp(a_0+c_0+su)$, write
\[
 B=\{x+v(y):(x,y)\in V\},\qquad
 T=\{u:a_0+c_0+su\in E_\xi\},\qquad
                 \mu_s(D)=\int_D e^{su}\,du .
\]
The absolute Jacobian is $s e^{a_0+c_0}e^{su}$ for
either sign. Its constant factor cancels, giving
\[
                    \mu_s(B\setminus T)<(t-1)\mu_s(B\cap T).
 \tag{S}\label{imsuccess}
\]
A horizontal section gives $|B|\ge |G_i|/2$. Indeed $V$ has
area at least $|G_i|/2$ and on a horizontal section the map
to $B$ is a translation. As $B\subset[0,1+w]$ and the weight
has bounded ratio there,
the vanishing ratio of image length to hull length forces $|G_i|\to0$. Only finitely
many parents occur in any finite set of stages. Thus the
stages tend to infinity and, after taking a subsequence,
$s\to s_0\in[0,s_*]$ by the diameter identity and
$\diam G_i\to1$.

\emph{The part of the image that can meet the test.}
Write the observer in normalized coordinates as
$x_*+v_*$ with $(x_*,y_*)\in V$ and $v_*=v(y_*)$.
The set $a_0+c_0+s(G_i+v_*)$ is a horizontal row of
$\pi\mathcal D$ of diameter below $L$ through the logarithm
of the absolute observer. Call $x\in G_i$ marked when
$a_0+c_0+s(x+v_*)\in H_\xi$. Since the logarithm is outside
$K_\xi$, at most $|G_i|/n$ of $G_i$ is marked.
For every unmarked $x$, any interval of length at most three
through $x+v_*$ meets $T$ in at most $1/n$ of its length.
This follows by scaling the interval by $s$ and translating
into the logarithmic line. Endpoints may be handled by
arbitrarily small enlargements.

The following choice separates the private masks according to
the vertical range $w$. Let $p_0$ be the first global index
of the stage, and put
$D=\min(2^{p_0/2},w^{-1/2})$. Thus $D\to\infty$,
$D2^{-p_0}\to0$ and $Dw\to0$. Write $p(l)$ for the global
step of the $l$th private mask of row $i$. Choose
\[
 k=\max\big(\{l:1\le l\le M,\ \sigma_{p(l)}\ge Dw\}
                                        \cup\{0\}\big),
 \qquad a=b^{-k}.
\]
The distinction between the preceding mesh and the mesh
of the step itself is important. The first $r=(k-1)_+$
private masks still have mesh at least $Dw$. Their intersection
is a union of cells $Q$ at the last of these meshes, with
$Q=(0,1)$ if $r=0$. Its length is $O(b^{-r})=O(a)$ and
\[
               |X_i\cap Q|\asymp b^{-(M-r)}|Q|
\]
by successive balance. The total length of cells on which
all of $X_i\cap Q$ is marked is bounded by
$C b^{M-r}|G_i|/n=O(b^{-r}/n)=O(a/n)$, by summing the
lower bound over those disjoint cells.
For every other cell, $Q+[0,w]$ contains an unmarked
$x+v_*$ and has length at most $(1+1/D)|Q|$. Summing these
bounds, and allowing the same enlargement for the wholly
marked cells, yields
\[
                  \mu_s\big(T\cap(X_i+[0,w])\big)=o(a).
 \tag{P}\label{imprivate}
\]
Open cells can be replaced by their closures for upper
bounds. All the weights here are bounded by $e^{2\delta}$
for large $n$.

These bounds also cover $k=0$ and $k=1$. In those cases
$r=0$, the unit cell has unmarked ordinary points for large
$n$ since $|X_i|\sim|G_i|$, and $a\ge b^{-1}$. For every
$k$, the length of a cell enlarged by $[0,w]$ is below three
for large $n$, as required for the interval comparison.

For $k\le m$ every column lies inside the first $k$ common
masks. For $k>0$ these precede the $k$th private step,
so their intersection consists of cells of length at least
$Dw$. At $k=0$ use the unit interval. By the interval
estimate this intersection has weighted measure
$a(I(s_0)+o(1))$. Enlarging to the right by $w$ adds
$O_\delta(a/D)$. For $k>m$ all column masks precede private
depth $k$. Enclose column $j$ in
\[
             S\cap Y_j\cap\bigcap_{a_{ij}<l\le k-1} X_{i,l}.
\]
All defining meshes are again at least $Dw$. The sum of
lengths after enlargement, divided by $a$, is at most
\[
 (1+1/D)(1+o(1))
       \sum_j b^{k-m-\ell_j-(k-1-a_{ij})_+}
              \le (1+1/D)(1+o(1))b\sum_j b^{-x_j}=o(1).
\]
Since every image point comes from the ordinary part or a
column, these estimates and \eqref{imprivate} give
\[
                     \mu_s(B\cap T)\le a(I(s_0)+o(1)).
 \tag{H}\label{imhit}
\]

\emph{The unavoidable part missed by the test.}
Let $O=\{x+v(y):(x,y)\in V,\ x\in X_i\}$. We show
\[
                      \mu_s(O)\ge a(J(s_0)-o(1)).
 \tag{O}\label{imoutside}
\]
This estimate must allow a different vertical cut at every
abscissa. Give $X_i\times(0,1)$ the probability measure
$d\nu=|X_i|^{-1}\,dx\,dy$ there. For fixed
$0<\varepsilon<1/16$ delete $A_\varepsilon$ in the vertical
variable. Let $K_\varepsilon$ be the density on $\R$ obtained
by sending $\ind_{(0,1)\setminus A_\varepsilon}\,dy$ through
$v$. It has integral at most one and
\[
       \|K_\varepsilon\|_\infty+
       \operatorname{Var}_{\R} K_\varepsilon
                                   \le C_\varepsilon/w.
\]
Indeed, on the retained intervals,
$|v'|\ge\varepsilon^2\Delta/(sH)\ge\varepsilon^2 w/2$
eventually. There $v'=h'(z+sy)/h(z+sy)$ has a bounded
number of intervals of monotonicity, since the numerator of
its derivative after clearing the denominator is a nonzero
polynomial of bounded degree. On each such interval use the
inverse density $1/|v'|$, allowing the jumps to zero at its
endpoints.

Let $U$ now denote the product of the normalized private masks
at depths $k+1,\ldots,M$ on $(0,1)$, with empty product one.
For every subinterval $D'$ of $(0,1)$, remove these factors
from last to first using \eqref{imraw}. This gives
\[
 \left|\int_{D'}(U-1)\right|
 \le\sum_{l>k} 2^{-p(l)}\sigma_{p(l)}
 \le 2^{1-p_0}Dw=o(w).
\]
The bound also holds when $k=M$. Integration by parts against
$K_\varepsilon(u-\cdot)$ now gives, uniformly in $u$,
\[
 \int_0^1 U(x)K_\varepsilon(u-x)\,dx
 \le \int_0^1 K_\varepsilon(u-x)\,dx+o_\varepsilon(1)
 \le 1+o_\varepsilon(1).
\]
Here and below $o_\varepsilon(1)$ tends to zero with $n$
for fixed $\varepsilon$. Since
$\ind_{X_i}/|X_i|\le (1+o(1))b^k U$ on $(0,1)$, the image
of $\nu$ after the vertical deletion under $q=x+v(y)$
has density at most $(1+o_\varepsilon(1))/a$.

Restrict further to $V$ and denote the resulting image measure
by $\lambda$. Its mass is at least $1/2-4\varepsilon-o(1)$,
since $|V|\ge |G_i|/2$ and $|G_i\setminus X_i|=o(|X_i|)$.
It is carried by $O$ and obeys the same density bound. Before
either restriction the law of $q$ tends weakly to uniform
measure on $[0,1]$ by the interval estimate for $X_i$ and
$0\le v\le w\to0$. With $c=e^{s_0/2}$ we thus have
\begin{align*}
 \frac{1+o_\varepsilon(1)}a\mu_s(O)
 &\ge \int e^{su}\,d\lambda(u)\\
 &\ge c\lambda(\R)-\int (c-e^{s q})_+\,d\nu\\
 &\ge J(s_0)-4c\varepsilon-o_\varepsilon(1).
\end{align*}
In the last line the subtracted integral tends to
$c/2-J(s_0)$, also when $s_0=0$. Take the lower limit in $n$
first, then let $\varepsilon\downarrow0$. This proves \eqref{imoutside}.

Finally $O\subset B\cap(X_i+[0,w])$. Thus \eqref{imprivate} and
\eqref{imoutside} give $\mu_s(B\setminus T)\ge a(J(s_0)-o(1))$.
Combining with \eqref{imsuccess} and \eqref{imhit}, dividing by $a$ and
passing to the limit yields
\[
              t-1\ge\frac{J(s_0)}{I(s_0)}
                   \ge\frac{J(s_*)}{I(s_*)}=t_\delta-1 .
\]
This contradicts the choice of $t$. Solving $t\ge t_\delta$
for $\delta$ gives the last assertion.
\end{proof}

\begin{imagecorollary}[Sharp exterior density]\label{extdensity}
For the same images and any measurable $E\subset\R$ put
\[
 D^*E(x)=\lim_{\delta\downarrow0}
 \sup_{\substack{x\in F(R),\, R\in\mathcal A\\
          \diam R<\delta,\ \diam F(R)<\delta}}
                          \frac{|F(R)\cap E|}{|F(R)|}.
\]
Then $D^*E\le2/3$ almost everywhere on $\R\setminus E$.
For every $\epsilon>0$ there exists a single $E$ of measure
between zero and $\epsilon$ for which equality holds almost
everywhere on $\R\setminus E$ for both families, with strict
exceedances along a sequence. Removing the source diameter
condition in the definition of $D^*E$ leaves the value unchanged
at every $x\ne0$ for every $E$.
\end{imagecorollary}

\begin{proof}
Fix $2/3<\alpha<1$ and choose $0<\delta<1$ so small
that $1/\alpha<t_\delta$. On a bounded interval $J$ localize
$E$ to $E'=E\cap(J+[-1,1])$. For each compact $K\subset E'$
every point of $J\setminus E$ eventually sees only images
disjoint from $K$. Hence
\[
 |\{x\in J\setminus E:D^*E(x)>\alpha\}|
       \le \Phi_{\mathcal I_{\delta,\delta}}(1/\alpha)
                                              |E'\setminus K|.
\]
Use inner regularity, then countably many $J$ and $\alpha$.

The set in Theorem~\ref{smallimage} therefore has upper
density exactly $2/3$ almost everywhere on $[1,2]\setminus E$,
with strict exceedances along a sequence. One can also attain
equality almost everywhere on the entire complement in $\R$.
To see this, repeat the finite-list argument there at value
$-1$. Choose $y<0$ with $-h'(y)/h(y)=2\rho$, possible by the
limits at $-\infty$ and $0$ from the left. At
$(-\log|h(y)|,y)$ the differential is $-x+2\rho y'$ on
increments $(x,y')$. Its image of $V_i$ is $2\rho-B'_i$
by the full vertical sections. Reflect and translate the test
to $2\rho-T_N$. By uniform convergence on the unit square the
normalized images lie in $(-2,3)$ for small source scale $s$,
hence the actual images lie in $(-1-2s,-1+3s)$. The test may be restricted to the union
of the normalized linear images before applying the finite-list
argument. Multiply the resulting configuration by
$1/(1-3s)$, placing it in $(-1-8s,-1)$ since
$5s/(1-3s)<8s$ for $s<1/8$.
Replication by factors $(1+8s)^j$ now gives the same conclusion
on $[-2,-1]$ with a fixed positive filling fraction.

Dilate the two interval constructions to the intervals
$\pm[2^j,2^{j+1}]$, $j\in\mathbb Z$, by horizontal translations
of the sources. Choose positive test lengths with summable
upper bounds after dilation, of total less than any prescribed
$\epsilon>0$. Their union still has strict exceedances at
almost every exterior point along images with both diameters
tending to zero. The upper bound just proved yields equality
there for both families.

\emph{Why the source condition disappears pointwise.}
There exists $\kappa>0$ such that for every normalized parent
and every interval $I$ of length at most $\kappa$,
\[
                      |I\cap G_i|<|G_i|/2.
\]
Indeed the interval estimate of Theorem~\ref{smallimage} and
$|G_i\setminus X_i|=o(|X_i|)$ give this uniformly in late
stages of either family, for instance with length at most
$1/4$. Reduce $\kappa$ for the finitely many earlier parents
and include the ordinary square by taking $G_i=(0,1)$.
Thus any allowed normalized $V$ has a horizontal section of
diameter at least $\kappa$, since some section has length
at least $|G_i|/2$.

Let $x\in F(R)$ be nonzero and write $d'=\diam F(R)<|x|/2$.
The image has constant sign, and on the horizontal section
just found the logarithm of its absolute value varies by
at least $s\kappa$, where $s$ is the source scale. On the
entire image its variation is at most $2d'/|x|$ by the mean
value theorem. It follows that
\[
          \diam R\le\sqrt2\,s\le
                      \frac{2\sqrt2}{\kappa}\frac{d'}{|x|}.
\]
Consequently shrinking images through $x$ automatically
have shrinking sources. The two limits agree.
\end{proof}

\begin{imageproposition}[The exceptional fibre]\label{zerofibre}
For the cubic map of Theorem~\ref{cutoffimage}, write
$D^*_{\rm im}$ for the upper density with only the image
diameter tending to zero. Define
\[
 d_E=\lim_{r\downarrow0}\sup_{0\in I,\ |I|<r}
                    \frac{|E\cap I|}{|I|}
\]
using bounded open intervals. For both bases,
\[
 D^*E(0)=\min(1,2d_E).
\]
Furthermore
\[
 D^*_{\rm im}E(0)=
 \begin{cases}
  1&\text{if every neighbourhood of zero meets $E$ in positive measure},\\
  0&\text{otherwise}.
 \end{cases}
\]
\end{imageproposition}

\begin{proof}
Write the source as $(a,z)+sV$ as before, allowing also the
unit square for $V$. A row through zero has $-s<z<0$.
For $s\downarrow0$ the derivative of the image map in the
normalized vertical coordinate is uniformly
$3s e^a(1+O(s))$ on the square. The whole square maps onto
an interval $I$ through zero of length $3s e^a(1+O(s))$,
by taking both extrema at the right edge in the closure.
A vertical section of length at least $1/2$ therefore gives
image length at least $(1/2-O(s))|I|$. In particular $|I|\to0$
when both diameters shrink, proving the upper bound.

Conversely fix $I=(l,r)$ through zero, $b=r-l$, $u=-l/b$
and a small $\epsilon>0$. Choose a finite union $W$ of rational
open intervals in $(0,1)$, containing $u$ and collars at both
ends, with
\[
  1/2<|W|<1/2+\epsilon,\qquad
  |E\cap(l+bW)|\ge \min(|E\cap I|,b/2)-\epsilon b.
\]
Indeed choose half the unit interval measurably, first taking
as much of the pulled back test as possible. Enlarge slightly
and approximate in measure, then add arbitrarily small collars
and an interval about $u$. For a sufficiently late first-family
parent $X_i\times W$ has area greater than $|G_i|/2$. Use it
as the core of a variant. Add tiny rational boxes inside the
collars reaching the opposite extreme corners of the parent
in closure, intersecting with the parent throughout. Their total
area can be below all column allowances, since the ordinary
part is assigned first. The resulting variant has full diameter.
On its normalized square use the source homothety
\[
             (x,y)\longmapsto(\log(b/(3s))+sx,\ s(y-u)).
\]
Its composition with $F$ converges uniformly to $l+by$ as
$s\downarrow0$. The image contains zero and converges in
measure to $l+bW$. Indeed one fixed abscissa of $X_i$ supplies
all the limiting intervals from within up to vanishing endpoint
errors, and every image lies in a vanishing enlargement.
Now take intervals tending to zero realizing $d_E$, let
$\epsilon\to0$ and choose $s$ last for each interval. This
gives the reverse inequality with both diameters shrinking.

For the image-only assertion suppose every neighbourhood has
positive intersection. Fix $R>0$ small and an interval $I$
with closure in $(-R/2,R/2)$ on which the test fraction is
arbitrarily close to one, by the density theorem. Fix a
first-family parent with $|X_i|>|G_i|/2$. Write $l_i,r_i$
for its extreme abscissae. Use an ordinary core
$(X_i\cap(0,c))\times(0,1)$ of area greater than $|G_i|/2$
with rational $c<r_i$. Now take $s\to\infty$ in
\[
 (x,y)\longmapsto
       \left(\log\frac R{h(s/2)}+s(x-r_i),\ s(y-1/2)\right).
\]
The full parent image is in $(-2R,R)$ for large $s$ since
$h(-s/2)/h(s/2)\to-1$. The core image contains zero, since $y=1/2$ is
available, and has length $O(R e^{-s(r_i-c)})$. At $x_s=r_i-s^{-2}\in G_i$ the vertical
image covers $[-R/2,R/2]$ for large $s$. Fix such an $s$
with core image negligible compared with $|I|$. Enclose the
compact vertical preimage of $\overline I$ at $x_s$ in a
thin rational open box. By continuity its image contains $I$
and is in an arbitrarily small enlargement. Add tiny rational
boxes about the two opposite extreme corners
$(l_i,0),(r_i,1)$. For this fixed $s$ the additional image
lengths from the two boxes can be arbitrarily small, as can
the total area of all additions. Intersect with the parent
to obtain an admissible variant through the required value.
Let the errors tend to zero and $R\downarrow0$. The other
case is immediate.
\end{proof}

For example $E=\bigcup_{j\ge2}(2^{-j},2^{-j}+2^{-2j})$
has $|E\cap(-r,r)|=O(r^2)$, giving the respective values
zero and one.

\section{A threshold formula in arbitrary dimension}

We keep the pair of Theorem~\ref{cutimages} in dimension
$D\ge2$, write $Y=(0,1)^{D-1}$, and use coordinates $(x,y)$
with $x\in\R$. All cubes in the $y$ variables are axis-parallel.
Write $\mathcal I^F_{\delta,\eta}$ for the images of rows of
either basis with source diameter below $\delta$ and image
diameter below $\eta$. The upper densities $D^*,D^*_{\rm im}$
refer to this map as in Corollary~\ref{extdensity} and
Proposition~\ref{zerofibre}. We use the following condition
on a real $C^1$ function $f$ on $\R^{D-1}$.

\emph{Condition on the distributions of vertical values.}
On every closed cube $Q=z+s\overline Y$ of positive side set
$\Delta_Q=\max_Q f-\min_Q f$. Require $\Delta_Q>0$ and, for
each $L<\infty$, require the laws of
\[
              \frac{f(z+sy)-\min_Q f}{\Delta_Q},
             \qquad y\text{ uniform on }Y,\quad 0<s\le L,
 \tag{V}\label{vlaw}
\]
to have densities forming a relatively compact set in
$L^1[0,1]$. This imposes no monotonicity. Two consequences
will be used. First, given $\theta>0$, the image under $f$ of
a measurable subset of $Q$ of relative volume at least $\theta$
has outer length at least $c_{\theta,L}\Delta_Q$. Indeed a
compact set in $L^1$ has uniformly absolutely continuous
integrals by a finite net argument. In particular any subcube
occupying a fixed positive proportion has oscillation comparable
to $\Delta_Q$. Second, along any sequence of cubes of bounded side one can approximate
the normalized densities in $L^1$, after passage to a subsequence,
by a single step function to any prescribed accuracy throughout
a sufficiently late tail.

For a $C^1$ diffeomorphism $H$ of $\R$ onto an open interval
assume $\log|H'|$ is uniformly continuous on $\R$. For a positive
continuous weight $W$ on $[0,1]$ define
\[
  m(W)=\min_{|B|=1/2,\ B\subset[0,1]}\int_B W,\qquad
            R(W)=\frac{m(W)}{\int_0^1 W}.
\]
The minimum uses the lowest values of $W$, splitting a level
set if necessary. In fact if $c$ is a median of $W$ then
$m(W)=c/2-\int_0^1(c-W)_+$. This follows by first bounding
$\int_B(c-W)$ above by the positive-part integral and then
taking a minimizing half. For $s>0$ put
\[
 W_{a,s}(u)=\frac{|H'(a+su)|}{|H'(a)|},\qquad
 \mathcal T_D(H;\delta,\eta)=
  1+\inf_{\substack{a\in\R,\ 0<s<\delta/\sqrt D\\
                     |H(a+s)-H(a)|<\eta}} R(W_{a,s}).
 \tag{W}\label{weighttransition}
\]
Both restrictions are strict. We allow $\eta=\infty$.
The weights for bounded $s$ are uniformly bounded above and
away from zero and equicontinuous on any fixed bounded
$u$-interval. Indeed subdivide bounded increments into steps
on which $\log|H'|$ varies by at most one, and use uniform
continuity for small increments. Consequently
$1<\mathcal T_D\le3/2$, and $\mathcal T_D\to3/2$ as
$\delta\downarrow0$, uniformly in $\eta>0$.

\begin{imageresult}[Nonlinear changes of the target and vertical factors]\label{nonlinearclass}
Consider either of the following maps.
\begin{enumerate}
\item $F(x,y)=H(x+g(y))$, where $H$ is as above and $g$
satisfies \eqref{vlaw}. Assume either that $g$ has bounded
oscillation uniformly on cubes of side at most $L$ for each
finite $L$, or that $H$ is globally bi-Lipschitz.
\item $F(x,y)=e^{c x}h(y)$ with $c>0$, where $h$ satisfies
\eqref{vlaw} and $\nabla h\ne0$ on its zero set.
\end{enumerate}
For the first map use one domain $\Omega=\R^{D-1}$ with
the given $g,H$. For the second use each nonempty sign domain
$\Omega=\{\xi h>0\}$, $\xi=\pm1$, with
\[
                 g=c^{-1}\log|h|,\qquad H(q)=\xi e^{cq}.
\]
Thus on each domain $F=H(x+g(y))$. Here a sign domain
means the entire open set of the specified sign, possibly
disconnected. For closed cubes $Q\subset
\Omega$ write $\ell(Q)$ for their side and define
\[
 \beta=\inf_{\ell(Q)=1}\operatorname{osc}_Q g,\qquad
 \gamma=\inf_{0<\ell(Q)\le1}
                 \frac{\operatorname{osc}_Q g}{\ell(Q)}
\]
with empty infimum $+\infty$. The two bases have identical
image families, including under both diameter restrictions.
For $0<\delta<\infty$ and $0<\eta\le\infty$, assign the
following threshold to each domain.
\[
\begin{array}{c|c}
 \text{Condition}&\text{Threshold }\tau_\Omega\\ \hline
 \beta=0&\mathcal T_D(H;\delta,\eta)\\
 \beta>0,\ \gamma=0&3/2\\
 \gamma>0&+\infty
\end{array}
\]
With $\tau=\min_\Omega\tau_\Omega$, the halo of
$\mathcal I^F_{\delta,\eta}$ is finite for $1<t<\tau$
and infinite for $t\ge\tau$ when $\tau<\infty$.
If $\tau=\infty$ it is comparable to $t$ at these cutoffs.
For the exponential map the first entry simplifies to
\[
                       1+\frac1{1+e^{c\delta/(2\sqrt D)}} .
\]

The following density conclusions apply separately to each
domain, using its own $H$ and $\gamma$. At every point of
$H(\R)$ the two upper densities agree.
For any measurable $E$, almost everywhere on $H(\R)\setminus E$,
\[
 D^*E\le
 \begin{cases}
       2/3&\gamma=0,\\
       0&\gamma>0 .
 \end{cases}
\]
A single set of arbitrarily small positive measure attains
these bounds almost everywhere on its complement in all
the indicated intervals, for both bases. Where $\gamma=0$
there are strict exceedances of $2/3$ along a shrinking
sequence at almost every such point.
\end{imageresult}

\begin{proof}
\emph{Geometry of the rows.}
Both maps are submersions. Every fibre through a point has a
path leaving any bounded parent. In the first case vary $y$
along a ray and solve for $x$. In a sign domain do the same
until the ray escapes to infinity or approaches a zero of $h$,
where $x$ becomes unbounded. A zero fibre contains horizontal
lines. The boundary enlargement in Theorem~\ref{cutimages}
therefore preserves the entire image of each full parent at
its original diameter. This proves equality. For a normalized
variant $V\subset G_i\times Y$ or a full parent,
\[
     |V|\ge |G_i|/2,\qquad
     \diam V=\sqrt{D-1+(\diam G_i)^2}.
\]
Its horizontal span is exactly $\diam G_i$ by the diameter
identity. In addition, a horizontal section has length at
least $|G_i|/2$ and a vertical section has volume at least
$1/2$, by Fubini. The horizontal section has diameter bounded
below by the same type of constant $\kappa>0$ as in
Corollary~\ref{extdensity}. These statements include cubes
with $G_i=(0,1)$.

\emph{Which scales permit small vertical variation?}
For fixed $\delta$, call
$w=\operatorname{osc}_Q g/s$ the normalized oscillation on
a cube of side $s\le\delta$ in a domain. If $w\to0$ with
$s$ bounded below, then $\beta=0$. Conversely $\beta=0$
allows $w$ arbitrarily small at each fixed $s>0$. To see both
statements, shrink cubes or enlarge them concentrically to
the desired fixed side. For enlargements the old cube occupies
a fixed positive fraction. Apply the first consequence of
\eqref{vlaw}. For a sign domain use it on $h$ before taking
logarithms. On the old cube
$\operatorname{osc}h/\max|h|\to0$. On the enlarged cube
the oscillation is at most a constant times the old oscillation,
so it still has the same sign and its logarithmic oscillation
tends to zero.

When $\beta=0$, at a fixed $s$ every sufficiently small
positive value of $w$ can be prescribed. Move the cube
continuously from one with arbitrarily small $w$ towards a
fixed cube of the same size with positive oscillation. If
it first touches a zero in the signed case, $w$ tends to
infinity there, since the limiting cube is nonconstant.
When $\beta>0$ and $\gamma=0$, the cubes realizing the
infimum must have $s\to0$. Then $\inf_\Omega|\nabla g|=0$.
Indeed, on such a cube with centre $z_0$, minimize
\[
            g(y)+8(\operatorname{osc}_Q g)|y-z_0|^2/s^2 .
\]
The minimum is interior and gives $|\nabla g|\le C_D w$.
At a fixed interior point the normalized oscillation on
centred cubes tends to $\|\nabla g\|_1$ by differentiability.
Choose two such points with limiting values below and above
a prescribed sufficiently small positive number, using
nonconstancy for the second. For every sufficiently small $s$ the two closed cubes
belong to $\Omega$, and their normalized oscillations bracket
the prescribed number strictly. Move the centre from the
lower end of this bracket. Even if the sign domain is
disconnected, first contact with a zero makes the oscillation
of $\log|h|$ unbounded before the moving cube leaves the
domain. The intermediate value theorem therefore gives the
prescribed oscillation at this same $s$.
Thus $\gamma>0$ precludes $w\to0$ at bounded
scales. Indeed a vanishing sequence of sides contradicts the
definition of $\gamma$, and a subsequence bounded below gives
$\beta=0$.

\emph{An upper bound with variable weights.}
Suppose the halo is infinite at some $t>1$. Choose the tests
and observers of Theorem~\ref{cutoffimage}, replacing the
logarithmic line by the parameter line of each $H$. More
precisely use $H^{-1}(E\cap H(\R))$ in the two truncated
maximal operations there and send the resulting exceptional
set back by $H$. Take the union over the at most two domains,
also excluding the ordinary interval level set in the target
and the single value zero in the signed case. Its measure is
at most $C_{n,\delta,F}|E|$, by the same unit-interval argument
since $|H'|$ has bounded ratios on intervals of bounded length.
Choose a successful observer outside this union. The ratio
of image length to hull length tends to zero.

Write the selected sources as $(a_0,z)+sV$. For the additive
form let $\Delta=\operatorname{osc}_Q g$, $Q=z+s\overline Y$.
In the parameter line the hull length is at most $s+\Delta$,
while a vertical section gives length at least $c_\delta\Delta$
by \eqref{vlaw}. The two lengths change by comparable factors
under $H$, using the bounded oscillation or bi-Lipschitz
assumption. Hence $w\to0$. For the exponential form put
$B_0=\max_Q|h|$ and $\Delta=\operatorname{osc}_Q h$.
The hull length is at most $C_{\delta,c}e^{ca_0}(sB_0+\Delta)$,
and a vertical section gives at least
$c_\delta e^{ca_0}\Delta$. Thus $\Delta/(sB_0)\to0$.
Eventually $Q$ lies in a single sign domain and
$w\sim\Delta/(csB_0)\to0$. Pass to a subsequence with the
domain fixed. If every domain has $\gamma>0$, the same
estimates bound all hull-to-image ratios uniformly, since
an unbounded sequence would give $w\to0$. Interval enclosure
then gives the linear halo bound. The lower bound $t$ follows
by testing a subset of any one image of fraction just above
$1/t$.

In the remaining cases write
\[
 \begin{gathered}
 a_1=a_0+\min_Q g,\qquad
 v(y)=\frac{g(z+sy)-\min_Q g}{s},\\
 B=\{x+v(y):(x,y)\in V\},\qquad
             T=\{u:H(a_1+su)\in E\}.
 \end{gathered}
\]
On $[-1,3]$ the weights $W_n=W_{a_1,s}$ converge uniformly
along a subsequence to a strictly positive $W$. Put
$\mu_n(U)=\int_U W_n$. The image fraction is computed with
$\mu_n$ on $B$. As before $|B|\ge |G_i|/2$ forces late stages,
and $\limsup s\le\delta/\sqrt D$.

Apply the marking and mesh selection of
Theorem~\ref{cutoffimage} to the horizontal coordinate.
Indeed the observer has the form $H(a_1+s(x_*+v_*))$
with $0\le v_*\le w$. Its horizontal comparison row in
parameter space is $a_1+s(G_i+v_*)$. The same fraction at
most $1/n$ of $G_i$ is marked. The private and column
estimates \eqref{imprivate} and \eqref{imhit} give, with
$b^{-k}=a$ chosen there,
\[
 \mu_n(T\cap(X_i+[0,w]))=o(a),\qquad
                  \mu_n(B\cap T)\le a\left(\int_0^1 W+o(1)\right).
 \tag{M}\label{weightedhit}
\]
Only boundedness of the weights was used for the enlargements
and private cells. On the common cells use their weak
equidistribution against $W$, with uniform convergence of
$W_n$. The extra coordinates do not enter these enclosures.

\emph{The cost of the retained half.}
The densities of $v/w$ for uniform $y\in Y$ are relatively
compact in $L^1$. This is exactly \eqref{vlaw} for $g$ in
the first case. In the signed case the normalized change
from $h$ to $\log|h|$ is a diffeomorphism of $[0,1]$
converging in $C^1$ to the identity or reflection, since
$\Delta/B_0\to0$. Such changes preserve convergence of
densities in $L^1$ along a convergent subsequence. Approximate
the limiting density by a continuous function and use the
change of variables formula, which preserves the $L^1$
distance under a common change.

Write $f_n$ for the densities of $v/w$. Pass to a further
subsequence on which $f_n\to f$ in $L^1$. For fixed
$\epsilon>0$ take a nonnegative probability density $p$,
constant on finitely many intervals, with
$\|p-f\|_1<\epsilon/2$. Thus $\|p-f_n\|_1<\epsilon$
eventually. Give each vertical point weight
$\min(1,p(v/w)/f_n(v/w))$, taking one at zero denominator.
The weighted law of $v/w$ has density $\min(f_n,p)$.
The lost mass is $\int(f_n-p)_+\le\epsilon$, and the
density of $v$ is bounded above by $p(\cdot/w)/w$,
extended by zero. No renormalization is made. This
construction requires no pointwise convergence of $f_n$.
For the product $U$ of the fine private masks in
Theorem~\ref{cutoffimage}, \eqref{imraw} gives
$\sup_{I\subset(0,1)}|\int_I(U-1)|=o(w)$ over intervals.
Summing over the finitely many steps of $p$ therefore gives
\[
           \int_0^1 U(x)\,p((u-x)/w)\,\frac{dx}w
                                        \le 1+o_\epsilon(1)
\]
uniformly in $u$. Since $\ind_{X_i}/|X_i|\le(1+o(1))U/a$,
the thinned measure on $X_i\times Y$, restricted further
to $V$ and mapped by $q=x+v(y)$, gives a measure $\lambda$
of density at most $(1+o_\epsilon(1))/a$ and mass at least
$1/2-\epsilon-o(1)$. Indeed the restricted
mass before thinning is at least
$(|V|-|G_i\setminus X_i|)/|X_i|$, and the thinning loses at
most $\epsilon$ relative to normalized volume $\nu$ on
$X_i\times Y$. Under $\nu$,
$q$ tends in law to uniform measure on $[0,1]$.

Let $O$ be the image in the $u$ coordinate of the ordinary
part of $V$. For a median $c_0$ of $W$ on $[0,1]$,
\[
 \frac{1+o_\epsilon(1)}a\mu_n(O)
 \ge \int W_n\,d\lambda
 \ge c_0\lambda(\R)-\int(c_0-W_n(q))_+\,d\nu
 \ge m(W)-c_0\epsilon-o_\epsilon(1).
\]
Since $O\subset X_i+[0,w]$, \eqref{weightedhit} gives
$\mu_n(B\setminus T)\ge a(m(W)-o(1))$ after taking limits
in order. Strict success implies $t-1\ge R(W)$.

If $\beta>0$ then $s\to0$, so $W=1$ and $t\ge3/2$.
If $\beta=0$, put $p_n=\inf B$, $q_n=\sup B$. The full
horizontal span of $V$, $\diam G_i\to1$ and $w\to0$ give
$p_n\to0$, $q_n\to1$. Use the interval starting at
$a_1+s p_n$ of length
\[
          s'=(1-1/n)\min(s(q_n-p_n),\delta/\sqrt D).
\]
It satisfies both strict restrictions of \eqref{weighttransition}
since its $H$-image is within the actual image hull.
Moreover $s'/s\to1$. Its normalized weight has the same limit
$W$ by uniform continuity of $\log|H'|$. Continuity of $m$
in the uniform norm gives $t\ge\mathcal T_D$. This step is
necessary because the parameter interval associated with the
entire normalized cube need not itself satisfy the image cutoff.

\emph{Attaining the weighted minimum, including equality.}
First suppose $\beta=0$. Fix an admissible $(a_1,s)$ in
\eqref{weighttransition}. Choose a finite union $A\subset(0,1)$
of open intervals with $|A|>1/2$ and
$\int_A W_{a_1,s}$ within $\epsilon$ of $m(W_{a_1,s})$.
This follows by enlargement and approximation in measure.
In Theorem~\ref{smallimage} keep as $P'_i$ all the whole
$r_i$-cells of $P_i$ inside $A$, for $i\le N/2$. In this
construction $a=b^{-m}\asymp N^{-1}$. For fixed $A$ the
interval estimates there give
\[
 |X_i\cap P'_i|/|G_i|\to |A|,\qquad
                    a^{-1}\ind_{P'_i}\,dx\ \longrightarrow\
                       \ind_A\,dx\quad\text{weakly}
\]
uniformly over these rows. Indeed the closure of each discarded cell meeting $A$
contains an endpoint of $A$. There are only finitely many such endpoints, and
$r_i=o(a)$ uniformly.
For the ordinary mass use successive balance after depth
$m$ on each selected cell of $P_i$. It gives
\[
 \frac{|X_i\cap P'_i|}{|G_i|}
       =(1+o(1))\frac{|P'_i|}{a}
\]
uniformly, since $|G_i|\sim b^{-M}$ and the remaining
$M-m$ private masks retain the fraction
$(1+o(1))b^{-(M-m)}$ on each of these cells.
Use the same rational strips with full section $Y$, including
the strips near the two extremes. The column constraints and the mask estimates are unchanged
in higher dimension. The parents and all assigned column
pieces are products with the unit transverse cube by
\cite[Sections~1.1--1.2]{exact}, so their volume fractions
are the one-dimensional length fractions. The cuts thus retain strictly
more than half the volume, have full diameter and meet the
column constraints. Cauchy--Schwarz still gives a uniform
positive lower bound on the union of the $P'_i$ since
$|P'_i|\ge a/3$ eventually and $|P_i\cap P_j|\lesssim a^2$.

Choose a cube with $w=2\rho$ at this $s$, possible for
large $N$, and translate horizontally to give the desired
$a_1$. All nonempty vertical sections are full, so the
normalized images are exactly the horizontal projections of
these cuts plus $(0,2\rho)$ in the sense of set addition.
Indeed $v(Y)$ contains $(0,2\rho)$ by connectedness and
continuity, and possible endpoints add nothing to a sum
with an open set. The estimates for $B'_i$ in
Theorem~\ref{smallimage} now apply. Both diameter bounds
hold for large $N$, using the strict slack and
$B'_i\subset[0,1+2\rho]$.

In target length divided by $s|H'(a_1)|$, the common test
$H(a_1+s(S+\rho))$ has size $a(\int_0^1 W_{a_1,s}+o(1))$.
Every image contains this test up to a null set and has size
at most
\[
             a\left(\int_0^1 W_{a_1,s}+\int_A W_{a_1,s}
                                                  +o(1)\right).
\]
The union has size bounded below independently of the
admissible interval by the uniform weight bounds. Choose
intervals approaching the infimum, let $\epsilon\downarrow0$,
and take $N$ sufficiently large after each choice. The ratio
of every row length to the common test length is at most
$\tau_\Omega+\theta$ with $\theta>0$ tending to zero. Adjoin
a fraction $\theta$ of the test length inside each row outside
the original test, or its whole remainder if smaller. The
enlarged test has normalized size $O(N^{-1}+\theta)$ and
every fraction is strictly greater than $1/\tau_\Omega$,
as in Theorem~\ref{cutoffimage}. Normalization is common to
the entire list, even if the length unit tends to zero.
For $H(q)=\xi e^{cq}$ the least expensive half is the left
half and any $s<\delta/\sqrt D$ is allowed by translating
$a_1$ sufficiently far to the left. This gives the formula
in the statement.

\emph{Shrinking scales and one exterior test.}
Whenever $\gamma=0$, for each sufficiently late stage one
can realize $w=2\rho$ at all sufficiently small $s$, by the
scale argument above. In the case $\beta=0$ this last
uniformity in small $s$ follows also from $\gamma=0$ by the
same interior minimization on unit cubes. Take the original
$P'_i$ and strict test $T_N$ of Theorem~\ref{smallimage}.
For fixed $N$ every strict fraction above $2/3$ persists
after applying $u\mapsto H(a_1+su)$, uniformly in $a_1$
for sufficiently small $s$, since $W_{a_1,s}\to1$ uniformly
on $[0,2]$. The normalized test length tends to zero with
$N$ while the normalized union stays bounded below. Fix
$a_1$ before shrinking $s$ so that the actual image diameter
also falls below $\eta$. This proves blow-up at $3/2$ in
the second case of the table.

For a pointwise conclusion partition each parameter interval
$[j,j+1]$, $j\in\mathbb Z$, into cells of length $2s=1/l$
for a sufficiently large integer $l$. Use the left endpoint
as $a_1$ in each cell. The configurations lie in the cell
in parameter coordinates. Their target union fills a fixed
positive proportion of every image cell and the tests together
cost $O(|H([j,j+1])|\,|T_N|)$. Take $s\to0$ with $N$.
On this compact interval the image mesh tends to zero, as
do the source diameters. The interval and density argument
of Theorem~\ref{smallimage} gives a full-measure limsup in
$H([j,j+1])$ along any subsequence. Choose subsequences with
summable test lengths, allocating a summable positive budget
over all $j$ and domains. Their union gives the asserted
single test. The matching upper bound follows from finiteness
for each $1<t<3/2$ at sufficiently small cutoffs and compact
approximation as in Corollary~\ref{extdensity}.

For a target point inside $H(\R)$ all sufficiently small
images through it stay in this interval. A horizontal section
of diameter at least $\kappa$ gives
$s\kappa\le\diam H^{-1}(F(R))$, since on this section the
parameter is a translate of the horizontal coordinate.
Continuity of the inverse forces $s\to0$. In a domain with
$\gamma>0$ the hull-to-image ratio for these rows is bounded.
In fact a sequence violating this would by the vertical
section argument have $w\to0$ in this very domain. Ordinary
Lebesgue differentiation on enclosing intervals now gives
exterior density zero almost everywhere there. If there is
no domain with $\gamma=0$, any positive test of sufficiently
small finite measure suffices.
\end{proof}

\paragraph{Checking the distribution condition.}
One convenient sufficient condition for \eqref{vlaw} is
relative compactness in $C^1(\overline Y)$ of the normalized
functions there, with each limit having nonzero gradient
almost everywhere. Here is a proof. Along a convergent
subsequence cover all but $\epsilon$ of $Y$ by finitely many
disjoint open grid boxes on each of which one coordinate
derivative of the limit is bounded away from zero on the
closure. This is possible by refining a dyadic grid inside
the open regular set. On each box use that coordinate as
variable, fixing the others. The inverse densities on the
resulting intervals converge pointwise except at limiting
endpoints and are uniformly bounded. Dominated convergence
and Fubini give $L^1$ convergence for the box, and the
discarded mass is at most $\epsilon$. By exhaustion the same argument
gives absolute continuity for each individual
function, which is itself a possible limit.

For every nonconstant polynomial, normalized restrictions
to cubes lie in a fixed finite-dimensional polynomial space,
are bounded in supremum norm, and have oscillation one.
All limits are nonconstant polynomials, whose critical sets
are null by the one-variable root bound and induction using
Fubini. This verifies \eqref{vlaw}. In the signed theorem
one still requires regular zeros. For a polynomial $h$ at
least one sign has $\beta=0$. Translate a unit cube out along
a ray on which the leading homogeneous part is nonzero.
The values on that cube are a common nonzero leading term
times $1+O(1/r)$ at distance $r$. Thus every such exponential
polynomial map has the stated exponential threshold globally,
even if its two sign domains behave differently.

For $g(y)=\sin y_1$ the normalized restrictions also satisfy
the criterion. Reduce the first coordinate modulo $2\pi$.
At positive limiting side length the claim follows from
continuity and nonconstancy. As $s\to0$ a regular base point
gives a linear normalized limit. Near a critical point, if
the displacement from it divided by $s$ stays bounded, Taylor
expansion along a subsequence gives a normalized translate
of a quadratic. If the quotient tends to infinity in modulus,
the derivative varies by a vanishing relative amount and the
limit is linear. These convergences hold in $C^1$. Here
$\beta>0$ by periodicity, but $\gamma=0$ at an extremum.
Thus even for $H(q)=e^q$ the threshold is exactly $3/2$ at
every finite source cutoff. In contrast $g(y)=y_1$ gives
$\gamma=1$ and linear halo at fixed cutoffs.

\subsection{Interaction between the two coordinates}

The proof also works when a horizontal change of coordinates
depends on the vertical variable. The key issue is to keep
the constant one in the estimate for the ordinary part.

\begin{imageresult}[Coupled maps]\label{coupledmap}
Use $D,H,\delta,\eta$ as in Theorem~\ref{nonlinearclass}.
Let $P\in C^2(\R^2)$, and suppose that for some $0<\omega\le1$
on $\R$ with $\inf \omega=0$ and $\log \omega$ Lipschitz, and constants
$0<c<C<\infty$, one has everywhere
\[
 \begin{split}
       P_x&\ge c,\qquad c \omega(y)\le P_y\le C \omega(y),\\
       |P_x-1|+|P_{xy}|+|P_{yy}|&\le C \omega(y).
 \end{split}
\]
Then for $F(x,y)=H(P(x,y_1))$ the two image families agree
and their sharp threshold is $\mathcal T_D(H;\delta,\eta)$,
with infinite halo at equality. The two upper densities agree
throughout $H(\R)$ and have the same sharp exterior bound
$2/3$ and single-set attainment as in
Theorem~\ref{nonlinearclass}.
\end{imageresult}

\begin{proof}
For every $y_1$, $P(\cdot,y_1)$ is increasing onto $\R$
by its derivative bound. Thus fibres are unbounded graphs
and the boundary argument still applies. Use the first
vertical variable only, denoted below by $y$, and integrate
out the other $D-2$ variables. For a cut this gives a weight
between zero and one, supported on its projection and of the
original total mass. For a source of scale $s\le\delta$ put
\[
 \begin{split}
 a_1&=P(a_0,z),\qquad
 w=\int_0^1 \omega(z+st)\,dt,\\
 q(x,y)&=\big(P(a_0+sx,z+sy)-a_1\big)/s .
 \end{split}
\]
The Lipschitz bound on $\log \omega$ gives $\omega(z+sy)\asymp_\delta w$
on the unit interval. Consequently on the unit square
\[
 q=x+O_\delta(w),\quad q_x=1+O_\delta(w),\quad
 q_y\asymp_\delta w,\quad
 |q_{xy}|+|q_{yy}|\lesssim_\delta w ,
\]
where constants may also depend on the hypotheses. The
parameter range has bounded length for bounded $s$. A
vertical section of relative volume at least $1/2$ projects
onto $y$ in length at least $1/2$. It therefore gives
$q$-image length $\gtrsim_\delta w$. The vanishing hull ratio
in the observer argument forces $w\to0$. The bound $q_x\ge c$
then forces late stages as before, by taking a horizontal
section.

Write $B=q(V)$ with the unused variables understood. If the
observed value has normalized coordinate $q_*$ from abscissa
$x_*$, use the horizontal comparison row
$a_1+s(G_i+q_*-x_*)$. It is admissible for the auxiliary
maximal operator because $q_*-x_*=O_\delta(w)$ is just a
translation. Enlarge every relevant cell on both sides by
$C_\delta w$ so that it covers the normalized image over that
cell as well as the translated abscissae. In the mesh argument
of Theorem~\ref{cutoffimage} the enlargement factor becomes
$1+O_\delta(1/D')$, where $D'=\min(2^{p_0/2},w^{-1/2})$.
Intervals through unmarked points still have length below
three for large $n$. This proves \eqref{weightedhit} with
the symmetric enlargement in its first bound.

We give the density estimate because the distribution in $y$
now depends on $x$. For fixed $u$ put
\[
 K(u,x)=
 \begin{cases}
  1/q_y(x,y(x))&q(x,0)<u<q(x,1),\quad q(x,y(x))=u,\\
  0&\text{otherwise}.
 \end{cases}
\]
Inside $0<x<1$ its nonzero set is an interval of length
$O_\delta(w)$ by monotonicity in $x$ and $q=x+O_\delta(w)$.
On this interval $y'=-q_x/q_y$, so
\[
 |\partial_x K|
   =\frac{|q_{xy}+q_{yy}y'|}{q_y^2}
   \lesssim_\delta w^{-2}.
\]
Including the endpoint jumps gives variation $O_\delta(1/w)$.
Changing variable from $x$ to $y$ on the level curve gives
\[
             \int_0^1 K(u,x)\,dx
        =\int_{\text{corresponding }y\text{ interval}}
                   \frac{dy}{q_x(x(y),y)}
        \le 1+O_\delta(w)
\]
for sufficiently small $w$, with value zero for empty support.
The interval discrepancy $o(w)$ for the fine product $U$
therefore gives $\int_0^1 U(x)K(u,x)\,dx\le1+o(1)$ uniformly.
The ordinary probability after restriction has image density
at most $(1+o(1))/a$, by vertical substitution and Fubini.
No thinning is needed. Its mass is at least $1/2-o(1)$,
and before restriction $q$ still converges in law to uniform
measure. The median estimate, the horizontal span argument
and the shortening of the admissible interval in
Theorem~\ref{nonlinearclass} apply without change. This proves
finiteness below the stated threshold.

For the lower bound fix $(a_1,s)$ as in \eqref{weighttransition}.
For the entire list choose one $z$ with $w=L_0\rho$,
where $L_0$ is fixed so large
that $q(x,1)-q(x,0)\ge4\rho$ throughout. This is possible
for all large $N$, uniformly for $0<s\le\delta$, because
$w$ is continuous in $z$, comparable to $\omega(z)$ uniformly,
and $\inf \omega=0$. Solve $P(a_0,z)=a_1$. Use precisely the
full-section variants of the weighted construction. With
$d(x)=q(x,0)$ we have $d(0)=0$ and $d'=1+O_\delta(\rho)$.
If a mesh-$\rho$ cell $I$ contains a retained full section
at $\xi$, then
\[
           d(I)+2\rho\subset(q(\xi,0),q(\xi,1)),
\]
since the oscillation of $d$ there is less than $2\rho$.
Thus $d(S)+2\rho$ is a common test up to endpoints and
$d(P'_i)+2\rho$ is covered by the corresponding row. The
upper enclosures cost only an extra $O_\delta(\rho)$ per
coarse cell, which is $o(a)$ in total by
$r_i/\rho\ge1000^{N/2}$ and the analogous common mesh bound.
The two extreme strips cost $O_\delta(\rho)=o(a)$.
Since $d$ tends uniformly to the identity with derivative
tending uniformly to one, all normalized weighted estimates
and the strict equality adjustment follow as before.

For exterior attainment use the left halves of
Theorem~\ref{smallimage}, let $s\to0$ with the stages and
repeat the construction in the cells of length $2s$ of the
parameter line. Here $0\le q\le1+O_\delta(\rho)<2$ by
monotonicity. Uniformly over cell positions the ratio of
each row length to the common test length is at most
$3/2+\theta_N$ with $\theta_N\downarrow0$, by the preceding
bounds and $W_{a_1,s}\to1$. Make the strict additions separately
in each cell. The relative cost is $O(N^{-1}+\theta_N)$,
and the filled proportion stays bounded below. This gives
the single test by the same summable subsequence argument.
The upper bound follows by compact approximation, and
$c s\kappa\le\diam H^{-1}(F(R))$ proves pointwise agreement.
\end{proof}

\begin{imagecorollary}[Both cutoffs can affect the threshold]\label{sinhformula}
For $|\lambda|<1$ put
\[
 F(x,y)=\sinh\left(x+\operatorname{arsinh} y_1+
                    \frac{\lambda\sin x}{\sqrt{1+y_1^2}}\right).
\]
For finite positive $\delta,\eta$, define
\[
 z_\delta=\sinh\frac{\delta}{4\sqrt D},\qquad
 4\sqrt2\,z_\eta(1+z_\eta^2)=\eta,\quad z_\eta>0,\qquad
                         z=\min(z_\delta,z_\eta).
\]
Then the sharp transition, with infinite halo at equality, is
\[
        \tau=\frac32-\frac12
               \sqrt{\frac{z^2}{1+z^2}-\frac{16z^4}{\eta^2}} .
\]
With only the source cutoff the transition is
$1+(1+e^{\delta/(2\sqrt D)})^{-1}$. With only the image
cutoff the displayed formula holds with $z=z_\eta$.
The sharp exterior density is $2/3$ on the whole target line.
\end{imagecorollary}

\begin{proof}
Take $\omega(y)=(1+y^2)^{-1/2}$. We have $|\omega'|\le \omega/2$ and
$|\omega''|\lesssim \omega$, so $P_y=\omega+\lambda \omega'\sin x\asymp \omega$
and $P_x\ge1-|\lambda|$. All other hypotheses of
Theorem~\ref{coupledmap} follow directly, with
$(\log H')'=\tanh$ for $H=\sinh$. When $\lambda\ne0$ the
ratio $F_{y_1}/F_x$ depends on $x$ even at $y_1=0$, excluding
a representation by a function of $x+g(y)$.

To evaluate \eqref{weighttransition} use an interval of length
$s$ centred at $m\ge0$ by reflection. Its image length is
$L=2\cosh m\,\sinh(s/2)$. For weight $\cosh$ the minimizing
half is the left half if $m\ge s/4$, and the central interval
$[-s/4,s/4]$ otherwise. The corresponding fractions are
\[
 \begin{cases}
 (1-\tanh m\,\tanh(s/4))/2 & m\ge s/4,\\
 2\sinh(s/4)/L & m<s/4 .
 \end{cases}
\]
Both decrease in $m$. For a finite image cutoff take $L=\eta$
in the closure of the admissible parameters. Equality at either
cutoff can be approached by shortening the interval about
its centre, which decreases both diameters. The minimizing
fraction varies continuously at the join $m=s/4$. Put
$u=\sinh(s/4)$. The first branch requires
$4u(1+u^2)\le\eta$, and minimizing its fraction amounts to
maximizing
\[
        f(u)=\frac{u^2}{1+u^2}-\frac{16u^4}{\eta^2},
 \qquad f'(u)=2u\left((1+u^2)^{-2}-32u^2/\eta^2\right).
\]
The maximum without the source constraint occurs at $z_\eta$
strictly inside this branch. The second branch has fraction
$2u/\eta$, increasing in $u$, and agrees at the join. This
gives the formula. For $\eta=\infty$ let $m\to\infty$ in
the first branch and then $s\uparrow\delta/\sqrt D$.
For the image-only result $H'\ge1$ gives $c s\kappa<\eta$.
Hence every source has diameter below
$\sqrt D\,\eta/(c\kappa)$. Take $\delta$ larger than this
bound and large enough that $z_\delta\ge z_\eta$.
\end{proof}

\section{Concentration can raise the exterior density to one}

The preceding estimates use the distribution of the vertical
values as well as their range. Even a real-analytic increasing
diffeomorphism in the vertical variable can concentrate almost
all its variation in a small fraction of an interval.

\begin{imageresult}[An analytic submersion with exterior density one]\label{spikemap}
Let
\[
 g(y)=\int_0^y\left(1+u^2\exp\{-u^8\sin^2(\pi u)\}\right)\,du,
 \qquad F(x,y)=x+g(y_1).
\]
In every $D\ge2$ the two bases have identical image families.
For every $t>1$ and $\delta,\eta>0$ their common halo under
both restrictions is infinite. For every $\epsilon>0$ there
is one measurable $E\subset\R$, $0<|E|<\epsilon$, with
$D^*E=1$ almost everywhere on $\R\setminus E$ for both bases.
\end{imageresult}

\begin{proof}
The function $g$ is real analytic with $g'\ge1$, hence is
a diffeomorphism onto $\R$. The graph argument gives the
image equality. Fix one first-family parent with
$|X_i|>(3/4)|G_i|$. Let $q=3/4$, $r=7/8$, $s=n^{-3}$ and
$z=n-rs$ for integers $n\to\infty$. For $|u-n|\le1/2$,
\[
       0\le g'(u)-1\le C n^2\exp(-c n^8(u-n)^2)
\]
since $|\sin\pi u|\ge2|u-n|$. Thus
\[
 \begin{split}
    g(z+qs)-g(z)&=qs+o(s),\\
    \Delta_n=g(z+s)-g(z)&\sim n^{-2}/\sqrt\pi .
 \end{split}
\]
Indeed the first interval stays at distance at least
$(r-q)s$ from $n$. For the second, use $v=n^4(u-n)$.
The rescaled integrand $(g'(n+v/n^4)-1)/n^2$ tends to
$e^{-\pi^2 v^2}$, is dominated by a fixed integrable Gaussian
on the expanding interval and the baseline $s$ is $o(n^{-2})$.
The normalized law in \eqref{vlaw} therefore puts mass at
least $q$ in an interval of length tending to zero. This
violates even uniform absolute continuity of the integrals.

At scale $s$ translate the horizontal coordinate by $-g(z)$
and the first vertical coordinate by $z$. The normalized
parent now maps by
\[
               (x,y)\longmapsto sx+g(z+sy_1)-g(z)
\]
into $(0,L_n)$, where $L_n=s+\Delta_n$. Use the rational
core $X_i\times(0,q)\times(0,1)^{D-2}$, suppressing the last
factor for $D=2$. Its volume exceeds $|G_i|/2$ and its image
is in the common test $(0,3s)$ for large $n$. At any fixed
$x_0\in G_i$ the full vertical image contains
$(L_n/4,3L_n/4)$ for large $n$, because $s/L_n\to0$.

For each observer in this middle interval add a tiny rational
open box about a preimage and two more at opposite extreme
corners, intersecting with the parent. These additions restore
the diameter and can meet all column allowances with no free
columns. Their total image length can be made less than
$1/n$ times the positive image length of the core, by continuity
at the three points for fixed $n$. The variant therefore has
test fraction greater than $1/(1+1/n)$. The variant may
depend on the observer. The test and length bound are common
to all of them. The source diameter is at most $\sqrt D\,s$,
and the ratio of successful length to test length is at least
$L_n/(6s)\to\infty$.

Finally tile each unit interval by consecutive whole intervals
of length $L_n$, leaving a gap of length less than $L_n$.
Horizontal translation realizes exact copies. The cost per
unit interval is at most $3s/L_n=O(1/n)$. The middle halves
have full-measure limsup along any subsequence by the interval
density argument of Theorem~\ref{smallimage}. Use a subsequence
on each unit interval with total test lengths summable over
all intervals and below $\epsilon$. Their union has exterior
upper density one almost everywhere off the test as claimed.
\end{proof}

Thus the lower bound $g'\ge1$ alone cannot give the linear
halo conclusion for $x+g(y_1)$. For the map just constructed
even the image diameter condition forces the source diameter
to shrink through a fixed point, by the horizontal section
bound. The failure comes from variation concentrated on
shrinking vertical intervals.
\begin{imageresult}[Identical differential families, different thresholds]\label{equaldiff}
The following two real-analytic surjective submersions have
$1\le|\nabla F_j|\le\sqrt2$ and the same collection of
differentials over every target value. Put
\[
 \begin{split}
 F_j(x,y)&=x+g_j(y_1),\qquad g_0(u)=\arctan u,\\
 g_1(u)&=\int_0^u
  \frac{dv}{1+v^2\exp\{v^2(v^8\sin^2(\pi v)-1)\}} .
 \end{split}
\]
For either basis in every $D\ge2$ and all finite positive
cutoffs, $F_0$ has threshold $3/2$ and sharp exterior density
$2/3$. For $F_1$ the halo is infinite for every $t>1$ and
the sharp exterior density is one, attained almost everywhere
off a single set of arbitrarily small positive measure.
\end{imageresult}

\begin{proof}
Both derivatives $g_j'$ have range $(0,1]$. For $g_1'$ use
its value at zero and its limit along the positive half-integers.
Each vertical parameter occurs on every fibre by solving for
$x$. Thus for any $v\in\R$,
\[
 \{DF_j(z):F_j(z)=v\}
    =\{(1,\theta,0,\ldots,0):0<\theta\le1\}
\]
for both maps. For $F_0$ use Theorem~\ref{coupledmap} with
identity $H$ and $\omega(y)=(1+y^2)^{-1}$.

For $F_1$ a vertical interval cannot expand by an arbitrarily
large factor. Instead we use a part of the interval where
the variation is very small compared with the total variation.
Fix $t>1$ and choose $0<\theta<\min(t-1,1/2)$. In a large
first-family stage stop the initial rounds at
$k=\lfloor m/2\rfloor$, and write $\rho$ for the mesh there,
$S_k$ for the first $k$ common masks intersected, $P_{i,k}$
for the first $k$ private masks intersected in row $i$,
and $a=(3/2)^{-k}$. For $i\le N/2$ let $P'_{i,k}$ be the
whole cells of $P_{i,k}$ inside $(0,\theta)$, on its last
private grid. Then
\[
 |S_k|\sim a,\quad |P'_{i,k}|\sim\theta a,\qquad
              \left|\bigcup_{i\le N/2}P'_{i,k}\right|
                            \gtrsim_\theta1 .
\]
Indeed the interval estimates of Theorem~\ref{smallimage}
hold at every prefix. The pair intersections are $O(a^2)$
and $Na\to\infty$, giving the last bound by Cauchy--Schwarz.
All defining cells have length at least $1000^{N/2}\rho$.
Each surviving mesh-$\rho$ cell in these sets meets $G_i$
by the unused common, column and private masks as in that
theorem. Also $|X_i|=o(a)$ uniformly since $M>m$.

Fix this stage before the following limit. This order is
essential because $\rho$ and the number of components of $X_i$
can both depend on the stage. Take
$r=7/8$, $q=3/4$, $B=2/(3\pi\rho)$,
$s=B n^{-4}$ and $z=n-rs$ for integers $n\to\infty$. Then
\[
   w=\frac{g_1(z+s)-g_1(z)}s\longrightarrow 3\rho,\qquad
   w_0=\frac{g_1(z+qs)-g_1(z)}s\longrightarrow0 .
\]
In fact $g_1'(n+u n^{-4})\to\ind_{\{|u|<1/\pi\}}$
except at the two endpoints. The expression inside the
outer exponential is $(n+u n^{-4})^2$ times a factor tending
to $\pi^2u^2-1$. Dominated convergence on
$[-rB,(1-r)B]$ applies because $g_1'\le1$. For a sufficiently
late stage this interval contains $[-1/\pi,1/\pi]$ and
$[-rB,(q-r)B]$ misses it. This proves both limits.

Translate by $-g_1(z)$ horizontally, by $z$ in the first
vertical variable and divide target lengths by $s$. The
normalized image coordinate is
$x+(g_1(z+sy_1)-g_1(z))/s$. Every row keeps
$X_i\times(0,q)\times(0,1)^{D-2}$, of volume greater than
half the parent for large $N$. Its normalized image is in
$X_i+[0,w_0]$. Choose $n$ so large that $2\rho<w<4\rho$,
$s<1/N$ and all these last enlargements add length at most
$a/N$. This is possible since at the fixed stage the $X_i$
are finitely many finite interval unions.

Add full vertical strips of arbitrarily small rational width
inside each mesh-$\rho$ cell of $S_k\cup P'_{i,k}$ about
a point of $G_i$ there, as well as strips at the extreme
abscissae of width less than $\rho$. Use rational endpoints
and intersect with the parents. Their total volumes can meet
all column bounds, and the extreme strips restore the diameter.
The normalized images contain
$(S_k\cup P'_{i,k})+\rho$ up to endpoints. Their lengths
are at most $(1+\theta+o(1))a$, since the core contributes
$o(a)$, the coarse cells enlarge by a relative
$O(1000^{-N/2})$ and the extremes cost $O(\rho)=o(a)$.
Thus the common test $S_k+\rho$ succeeds strictly at $1/t$
for large stages. Its length tends to zero while the union
has length bounded below for this fixed $\theta$.
The physical lengths acquire the common factor $s$, both
diameters tend to zero and the halo assertion follows.

For fixed $t$ tile unit intervals by cells of length $2s$,
using horizontal translation as before. Each whole cell
has a filled fraction bounded below in terms of $\theta$
and a test fraction $O(a)$. On each unit interval take a
subsequence with summably small total cost. Do this separately
for the countably many $t=1+1/j$, $j\ge1$, allocating total
cost below $\epsilon$ over all intervals and $j$. Each fixed
$j$ gives a full-measure limsup on each unit interval. Their
countable intersection gives exterior upper density one for
the union test. No uniformity of the filled fraction as
$t\downarrow1$ is needed.
\end{proof}

The common family of differential images itself has threshold
$3/2$, including blow-up at equality. For finiteness apply
Theorem~\ref{diffimage} to $F_0$ at one output. For blow-up,
the differentials include $(1,2\rho,0,\ldots,0)$ at each late
stage of Theorem~\ref{smallimage}. Its rational strips times the
unused unit cube give the same one-dimensional tests.
Thus the differential bound is sharp for $F_0$ and misses the
transition for $F_1$. Their vertical changes on small but
positive intervals have different distributions.

\paragraph{Comparison at fixed finite cutoffs.}
The table records the infimum of infinite halo parameters and the
sharp almost-everywhere exterior bound on the indicated
target interval. The symbol $\infty$ in the threshold column
means finiteness at every finite $t>1$. Put
$T_c=1+(1+e^{c\delta/(2\sqrt D)})^{-1}$.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llcc@{}}
\toprule
Map & Target & Threshold & Exterior bound\\
\midrule
$e^{cx}y_1$, $c>0$ & $\R\setminus\{0\}$ & $T_c$ & $2/3$\\
$e^{x+\sin y_1}$ & $(0,\infty)$ & $3/2$ & $2/3$\\
$x+y_1$ & $\R$ & $\infty$ & $0$\\
Corollary~\ref{sinhformula} & $\R$ & Formula on p.~\pageref{sinhformula} & $2/3$\\
$x+\arctan y_1$ & $\R$ & $3/2$ & $2/3$\\
$F_1$ of Theorem~\ref{equaldiff} & $\R$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

In the last row $1$ denotes the infimum of the infinite
parameters, since the halo test uses $t>1$. The first row
uses the polynomial criterion on both signs. Different signs
can also give different exterior bounds for the same map.
For $F=e^x(e^{y_1}-1)$ the normalized vertical profiles are
$(e^{s y_1}-1)/(e^s-1)$ on the unit cube, including their
$C^1$ limit $y_1$ at $s=0$. Thus \eqref{vlaw} holds. On the
negative sign domain, unit cubes translated towards $-\infty$
give $\beta=0$. On the positive sign domain,
$\partial_{y_1}\log(e^{y_1}-1)>1$ gives $\gamma\ge1$.
The global transition is $T_1$, while the sharp exterior
bounds are $2/3$ on the negative half-line and zero on the
positive half-line.

\section{Arbitrary submersions and finite geometric data}

We now give a necessary and sufficient classification which
does not require a separated form, a lower bound on a partial
derivative in a fixed direction, or condition \eqref{vlaw}.
The price of this generality is a limit over finite lists.
The inputs are images of full parents and volumes over target
boxes. We can eliminate the search over the rational cuts
themselves. There are two distinct limiting operations.
For the halo one compares cost to the volume reached, however
small. For exterior density one asks how much of a fixed
neighbourhood can be reached for a cost tending to zero.

Throughout this discussion let $F:\R^D\to\R^q$ be a $C^1$
submersion, $1\le q<D$, with open range $Z$. Use the pair of
Theorem~\ref{cutimages}, and let $\delta,\eta\in(0,\infty]$
be the source and target diameter bounds. A bound of infinity
imposes no restriction. The target measure is $q$-dimensional
Lebesgue measure. In particular our formulas concern ordinary
images and unweighted averages. Write $\mathcal I$ for the
resulting image family.

\begin{imageproposition}[Equality without an assumption on the fibres]\label{anyimage}
The two bases have exactly the same image families, also
when any common restrictions are placed on the two diameters.
\end{imageproposition}
\begin{proof}
We first record a consequence of $q<D$. If $P$ is open and
$K\subset F(P)$ compact, a finite union of open boxes of
arbitrarily small total volume inside $P$ can have image
containing $K$. Indeed the submersion theorem gives local
$C^1$ sections with values in $P$. Cover $K$ by finitely
many smaller target neighbourhoods with closures inside
these charts. The images under the sections of the
corresponding compact pieces of $K$ form a compact null set
in $P$, since locally Lipschitz maps of $q$ variables have
$D$-null image. Cover this set by boxes. Throughout, boxes
can be rational in the original normalized source coordinates,
by compactness and the open box basis. If $K$ is in a
prescribed open target set the boxes can be kept over that set.

Only first-family full parents need attention. Work with a
placed parent $P$ and an admissible variant as in
Theorem~\ref{cutimages}. Enlarge the variant by a neighbourhood
of the entire boundary inside $P$ using less than half the
available column slacks. Write $V'$ for this enlargement and $K=P\setminus V'$.
Then $K$ is compact since it is relatively closed in $P$
and separated from its boundary. Apply the preceding
observation to $F(K)$, spending less than the remaining
slacks. The new boxes need only cover one preimage of each
value of $F(K)$. In particular $K$ itself may have positive
source volume. The final variant
has image exactly $F(P)$ and diameter exactly $\diam P$.
This argument also covers compact components of a fibre.
\end{proof}

\paragraph{The geometric data.}
A list entry consists of a test region $A$ and an observer
region $B$ in the target. All entries below have
$0<|A|<\infty$, and $A\subseteq B$. Use placed parents $P$
with $\diam P<\delta$.
\begin{enumerate}
\item For an ordinary cube or a full parent of either family
we may use $A=B=F(P)$ when $\diam F(P)<\eta$.
\item For a first-family parent let $C_0$ be its ordinary
part and $C_1,\ldots,C_N$ its disjoint assigned columns,
in placed coordinates. The column allowances $c_j$ are
fractions of $|P|$. Let $K$ be the fixed limit on the number
of free columns in \cite[(1.h)]{exact}. For a set $J$ of at
most $K$ free columns define
\[
 \begin{split}
 u_j(A)&=\frac{|C_j\cap F^{-1}(A)|}{|P|},\\
 b_J(A)&=u_0(A)+\sum_{j\in J}u_j(A)
                   +\sum_{j\notin J,\ j\ge1}\min(c_j,u_j(A)).
 \end{split}
\]
Use finite unions $A\subseteq B$ of rational open target
boxes with $\overline B\subset F(P)$. Require $b_J(A)>1/2$
for some such $J$, and require a pair $p,p'\in\overline P$
with
\[
 |p-p'|=\diam P,\qquad
       \diam\big(\overline B\cup\{F(p),F(p')\}\big)<\eta .
 \tag{C}\label{cornerwindow}
\]
Only opposite corners of the enclosing box need be tested,
by equality in the coordinate diameter bound.
\end{enumerate}
The numbers $u_j$ record how much of the source lies above
$A$. They do not weight target averages. By the submersion
charts they can equivalently be found by integrating the
source volume densities in target coordinates. The strict
inequality on $b_J$ is essential.

\begin{imageresult}[Eliminating the variants]\label{geoment}
For every measurable target set $E$ and $0<\alpha<1$,
\[
   \{M_{\mathcal I}\ind_E>\alpha\}
     =\bigcup\{B:\ (A,B)\text{ is an entry and }
                         |E\cap A|>\alpha|A|\}.
 \tag{R}\label{regiontest}
\]
One may use just placements with rational translation and
positive rational scale. Thus one countable collection works
for all $E,\alpha$.
\end{imageresult}

\begin{proof}
Suppose a variant $V\subset P$ succeeds and contains the
observer in its image. Put $O=F(V)$. Exhaust $O$ from within
by finite unions of rational boxes compactly contained in $O$.
The quantities $b_J$ increase to $b_J(O)\ge |V|/|P|>1/2$
for the free columns of $V$. Strict success persists in a
sufficiently late union $A$, which may contain the observer.
Take $B=A$. The closure of $V$ contains a diametral pair and
its image is $\overline O$, proving \eqref{cornerwindow}.
Full parents and cubes already have entries.

Conversely suppose the second kind of entry succeeds. In each
piece $C_j\cap F^{-1}(A)$ select volume up to its allowed
amount, with a small positive slack for every constrained
column, keeping more than $|P|/2$ in all. This is possible
by nonatomicity and the strict bound on $b_J$. Approximate
this selection by a finite union of rational boxes inside
$P\cap F^{-1}(A)$, first taking a compact subset and then a
small open enlargement. Preserve strictness of all inequalities.
Choose a compact $K_0\subset A$ so that $|E\cap K_0|>\alpha|A|$.
By Proposition~\ref{anyimage}'s section argument add arbitrarily
little source volume over $A$ to cover $K_0$ in the image.
For a specified observer in $B$ add a tiny box about a
preimage in $P$ and tiny boxes about $p,p'$, intersecting
with $P$. They restore the diameter. By continuity and
\eqref{cornerwindow} we can keep the image diameter below
$\eta$ and the sum of the three added image measures below
$\varepsilon$, where $0<\alpha\varepsilon<
|E\cap K_0|-\alpha|A|$. All earlier boxes lie over $A$.
Thus the final image has measure at most $|A|+\varepsilon$
and meets $E$ in measure at least $|E\cap K_0|$.
The rational cut still succeeds and respects every column
slack, since the added source volumes can also be made
arbitrarily small. The cut may depend on the observer.
In particular the entire observer region can be reached
without placing that region inside a single cut image.
This proves equality for unrestricted placements.

To verify countability, fix an actual successful placed row
$R$. Perturb only its placement. The images converge in
Hausdorff distance on closures by uniform continuity. Each fixed
point in $F(R)$ belongs to all sufficiently close perturbed
images, since an interior preimage stays in the perturbed
source. The required closeness may depend on that point. Also
$|\partial F(R)|=0$. In fact, each boundary value comes from
a point of $\overline R$ at which a box of $R$ contains an
inward cone. At each sufficiently small scale $r$ this cone
contains a ball of radius comparable to $r$ within distance
$r$ of the point. In a submersion chart, the image of that
ball contains a $q$-ball of radius comparable to $r$ and lies
within distance $O(r)$ of the boundary value, by the local
bi-Lipschitz coordinate changes and projection. Thus no
boundary value is a density point of the boundary, which
proves the null assertion. It follows that the images converge
in symmetric difference measure. Strict success, both strict
cutoffs and a specified observer therefore persist at a nearby
rational placement. Apply the first part at that placement.
\end{proof}

The rest of the classification uses only \eqref{regiontest}.
For a general family of open rows the choice $A=B$ equal to
each actual row always works. In particular the formulas
below also apply in equal dimensions to any local
diffeomorphism, separately for each basis, using the actual
variants and the same countability argument. The elimination
of variants in Proposition~\ref{anyimage} uses positive
fibre dimension.

\paragraph{Finite linear programs.}
For a finite nonempty list $\mathcal L=((A_i,B_i))_{i=1}^m$
let $U=\bigcup_i B_i$, $V=\bigcup_i A_i$.
Use the nonnull Boolean atoms $P$ of $(A_i)$ inside $V$.
For $0\le\alpha\le1$ put
\[
 C_\alpha(\mathcal L)=
 \min\left\{\sum_P z_P:\ 0\le z_P\le |P|,\quad
             \sum_{P\subseteq A_i}z_P\ge\alpha |A_i|
                           \quad(1\le i\le m)\right\}.
 \tag{L}\label{imageprogram}
\]
Only the test regions enter the constraints. The costs are
subadditive under concatenation,
by taking the union of realizing sets. More explicitly, select
volume $z_P$ in each atom. Conversely every test gives these
variables by restriction. Strict success at $0\le\alpha<1$
has the same infimum by mixing a minimizer with the full
choice $z_P=|P|$. Finite linear programming duality gives
\[
 C_\alpha(\mathcal L)=\sup_{\lambda_i\ge0}
 \left\{\alpha\sum_i\lambda_i|A_i|-
       \int_V\left(\sum_i\lambda_i\ind_{A_i}-1\right)_+\right\}.
\]
Indeed the minimum over $[0,|P|]$ of the Lagrangian in each
variable is the negative of the corresponding positive-part
term.

\begin{imageresult}[Exact global classification]\label{globalclass}
For any of the cutoffs above, including no cutoffs, set
\[
 c(\alpha)=\inf_{\mathcal L}\frac{C_\alpha(\mathcal L)}{|U|},
 \qquad
 h=\sup\{\alpha\in[0,1]:c(\alpha)=0\}.
\]
Then for $t>1$
\[
                 \Phi_{\mathcal I}(t)=\frac1{c(1/t)}.
\]
With $1/0=\infty$, the sharp threshold is $\tau=1/h$.
The halo is finite for $1<t<\tau$ and infinite for
$t\ge\tau$, in both cases restricted to $t>1$. Thus if
$h=0$ all parameters are finite, and if $h=1$ all are infinite.
When $0<h<1$ the halo is always infinite at the transition.
\end{imageresult}
\begin{proof}
A finite list has strict tests of mass arbitrarily close to
$C_{1/t}$, and \eqref{regiontest} makes every such test
successful throughout $U$. Conversely any finite portion of
the successful union has cost at most the measure of the
given test. Exhaust that open union and take the supremum
to prove the formula. Let $0\le\alpha<\beta<1$ and
$\theta=(\beta-\alpha)/(1-\alpha)$. For a fixed list
scale a minimizer at $\beta$ by $\alpha/\beta$ to get
a feasible choice at $\alpha$. Conversely, fill the fraction
$\theta$ of each atom's unused volume in a minimizer at
$\alpha$. This is feasible at $\beta$ and costs
$(1-\theta)C_\alpha+\theta |V|$. Divide by $|U|$, use
$|V|\le|U|$ and take infima separately to obtain
\[
 \frac{\beta}{\alpha}c(\alpha)\le c(\beta)
    \le (1-\theta)c(\alpha)+\theta
    \qquad(0<\alpha<\beta<1).
\]
The upper bound also holds at $\alpha=0$. In particular
$c$ is nondecreasing and Lipschitz on $[0,b]$ for every
$b<1$, with constant at most $(1-b)^{-1}$ independent of
list size. This gives $c(h)=0$ for $0<h<1$. At $h=0$ this holds by
definition of the program. At $h=1$ monotonicity gives
$c(\alpha)=0$ for every $\alpha<1$, which is all the
strict halo tests require. No continuity at $1$ is being
asserted. For instance, using actual rows $A_i=B_i$ gives
$C_1(\mathcal L)=|U|$ even for families whose halo is
infinite at every $t>1$.
\end{proof}

\paragraph{A lower bound as the threshold is approached.}
When $1<\tau<\infty$, the same filling estimate at
$\alpha=h=1/\tau$ and $\beta=1/t$ gives
\[
  c(1/t)\le\frac{1/t-1/\tau}{1-1/\tau},
  \qquad
  \Phi_{\mathcal I}(t)\ge\frac{t(\tau-1)}{\tau-t}
                     \quad(1<t<\tau).
\]
In particular $\liminf_{t\uparrow\tau}(\tau-t)\Phi_{\mathcal I}(t)
\ge\tau(\tau-1)$.
The estimate needs no regularity of the map beyond that used
to obtain the finite-list formula.

\paragraph{A finite approximation for compact families of tests.}
Fix a nonempty collection of entries $(A,B)$ in a common
bounded target region. We may use either the geometric entries
or actual rows $A=B$. Assume the test kernels
$k_A=\ind_A/|A|$ are totally bounded in $L^1$. No compactness
of the observer regions is required. We retain the assumptions
that $A\subseteq B$ and the observer regions are open. Let $c$ be the cost ratio
of Theorem~\ref{globalclass} restricted to this collection.

Choose a finite $\rho$-net of representative entries in the
distance $\frac12\|k_A-k_{A'}\|_1$, $0<\rho<1$. Assign
each entry to a representative within $\rho$, assigning each
representative to itself. For representative $j$ keep $A_j$
and replace $B_j$ by the union $B'_j$ of the observer regions
assigned to it. Then $A_j\subseteq B'_j$. Write $c_\rho$
for the minimum cost ratio over the nonempty sublists of
these finitely many pairs. Given the test atom volumes and
the volumes of the unions of the $B'_j$, this requires only
finitely many programs \eqref{imageprogram}. The merged pairs
are data for the programs and need not be actual rows. We claim
\[
 |c_\rho(\alpha)-c(\alpha)|
       \le \frac{\rho}{1-\alpha+\rho}\qquad(\rho\le\alpha<1).
 \tag{FN}\label{netcost29}
\]

Indeed any indicator has averages differing by at most $\rho$
on assigned test regions and their representatives, since the
difference of the two kernels integrates to zero. A minimizing
test for an original list at level $\alpha$ therefore works
for its representatives at $\alpha-\rho$, with observer volume
at least as large. Conversely a minimizing test for a merged
list at $\alpha$ works for all its assigned entries at
$\alpha-\rho$. Exhaust their open observer union by finite
sublists, keeping the same test. Thus
\[
 c_\rho(\alpha-\rho)\le c(\alpha),\qquad
 c(\alpha-\rho)\le c_\rho(\alpha).
\]
Apply the filling inequality of Theorem~\ref{globalclass} to
each cost function between $\alpha-\rho$ and $\alpha$ to get
\eqref{netcost29}. For $0\le\alpha<\rho$ both ratios lie in
$[0,\alpha]$. Convergence is consequently uniform on every
$[0,b]$ with $b<1$.

For example, take finitely many source prototypes and a compact
set of translations and scales bounded away from scale zero.
For actual images, continuity in symmetric difference from
Theorem~\ref{geoment} and positivity of the image volumes imply
the required compactness. The same conclusion holds for
geometric tests in a bounded box with a bounded number of
target boxes per test and test volumes bounded below, by
compactness of the endpoint parameters after allowing degenerate
boxes. Either diameter rule may be imposed before forming a net.
The estimate controls the cost ratio and hence the reciprocal
halo whenever the restricted family admits the same entry formula.
It gives no uniform net over arbitrary cuts and shrinking scales.

\paragraph{An exact test for the finite approximation hypothesis.}
For a nonempty collection of entries in a fixed bounded region,
write $\mathcal A$ for the collection of test sets, and put
\[
 \chi=\inf_{\substack{\varnothing\ne\mathcal F\subseteq\mathcal A\\
                                    \mathcal F\ {\rm finite}}}
       \ \sup_{A\in\mathcal A}\ \min_{D\in\mathcal F}
                     \tfrac12\|k_A-k_D\|_1 .
\]
This is the least radius in the sense of an infimum, with
representatives drawn from the given tests. If $\inf_A |A|=0$,
then $\chi=1$, since every finite list has a positive minimum
volume and the mass common to its kernels and a shrinking
test tends to zero.

Otherwise let $\mathcal W$ be the weak-star closure in $L^\infty$
of $\{\ind_A:A\in\mathcal A\}$ on the bounded region. For
$f\in\mathcal W$ put $v_f=\int f$ and
$\omega(f)=1-\int f^2/v_f$. Then
\[
 \chi=\max_{f\in\mathcal W}\inf_{D\in\mathcal A}
       \left(1-\frac{\int_D f}{\max(v_f,|D|)}\right),
 \qquad
 \tfrac12\max_{\mathcal W}\omega\le\chi
                    \le\max_{\mathcal W}\omega .
 \tag{WC}\label{compactentry30}
\]
In particular the approximation in \eqref{netcost29} is available
at arbitrarily fine radii exactly when every limiting $f$ is
an indicator up to null sets and the volumes are bounded below.

To prove this, denote the quantity in parentheses by $d_D(f)$.
It is weak-star continuous and equals $\tfrac12\|k_A-k_D\|_1$
at $f=\ind_A$, by integrating the smaller density. The compact
space $\mathcal W$ is metrizable by separability of $L^1$.
The infimum of the continuous functions $d_D$ is upper
semicontinuous. Any radius strictly above its maximum gives an
open cover $\{d_D<\rho\}$ of $\mathcal W$, hence a finite
subcover. Conversely the minimum for a finite list is continuous
and has the same supremum on the original indicators and their
closure. This proves the equality.

Take $\ind_{A_j}\to f$ weak-star. For fixed $D$ we have
$d_D(f)=\lim_j\tfrac12\|k_{A_j}-k_D\|_1$, while
$\lim_i d_{A_i}(f)=\omega(f)$ by testing against $f$ itself.
Thus $\inf_D d_D(f)\le\omega(f)$. Applying the triangle
inequality through $k_D$ and taking the two limits in order
gives $\omega(f)\le2d_D(f)$. The maximum of $\omega$ exists
by lower semicontinuity of the squared $L^2$ norm and
continuity of $v_f>0$. Finally $0\le f\le1$, so $\omega(f)=0$
precisely for indicators.

For example, take the unions of alternate dyadic subintervals
of $(0,1)$ at each generation, omitting endpoints.
Each has length $1/2$, each distinct pair has intersection
of length $1/4$, and the indicators converge weak-star to $1/2$
by testing dyadic steps. Here $\chi=1/2$ even though the
volumes stay fixed. This example concerns the test sets.
The observer unions are still handled separately in
\eqref{netcost29}.

There is a direct connection with the weak constant calculation
in \cite[Section~5, (WF)]{geometry}. Suppose the tests are actual
rows in a homothety-invariant BF family on $\R^q$ with weak
constant $L<\infty$. Restrict to rows in a bounded region with
volumes bounded below. Then $\omega(f)\le1-2^q/L$ for every
limit $f$, so that $\chi\le1-2^q/L$. Indeed the correlation
proof uses only bounded locations, a positive volume lower
bound and the measure bound on the union of the volume-normalized
differences. The diameters need not coincide. This consequence
requires the indicated hypothesis on the target rows. A
nonlinear image family need not have that invariance.

\subsection{A sharp density at almost every target point}

A global ratio by itself does not determine which points are
reached repeatedly. For $r>0$ use either of the two lists of
cutoffs
\[
          (\delta_r,\eta_r)=(r,r)
                    \quad\text{or}\quad(\infty,r).
\]
Write $\mathfrak L_r$ for the finite lists of entries at
those cutoffs and $D^\circ$ for $D^*$ or $D^*_{\rm im}$,
respectively. For a bounded measurable $Q\subset\R^q$ define
\[
 L_\alpha(Q)=\lim_{r\downarrow0}
   \sup_{\substack{\mathcal L\in\mathfrak L_r\\
                       C_\alpha(\mathcal L)<r}}
                           |Q\cap U(\mathcal L)|,
                   \qquad 0<\alpha<1 .
 \tag{A}\label{locimage}
\]
Empty unions contribute zero. The limit exists by nesting.
The common $r$ is just a choice of sequence tending to zero
for both restrictions and cost. One may use independent
decreasing bounds tending to zero for these quantities.
Only countably many rational levels, dyadic target cubes
and positive rational $r$ are needed below.

\begin{imageresult}[Exact local classification and simultaneous attainment]\label{localclass}
For $x\in Z$ let $Q_j(x)$ be the half-open dyadic cube of
side $2^{-j}$ containing $x$. Put
\[
 d^\circ(x)=\sup\left(\{0\}\cup
   \left\{\alpha\in\mathbb Q\cap(0,1):
       \lim_{j\to\infty}\frac{L_\alpha(Q_j(x))}{|Q_j(x)|}=1
                                            \right\}\right).
\]
Then for every measurable $E$ one has $D^\circ E(x)\le
d^\circ(x)$ almost everywhere on $Z\setminus E$, with a
null exception that may depend on $E$. For every
$\epsilon>0$ a single $E\subset Z$, $0<|E|<\epsilon$, gives
equality almost everywhere there for both cutoff rules at
once. Wherever $d^\circ(x)<1$, this equality can be realized
with strict exceedances of $d^\circ(x)$ along a shrinking
sequence, up to the same null exception. In particular the
least constant valid almost everywhere off every test is
$\operatorname*{ess\,sup}_Z d^\circ$. In fact
\[
 L_\alpha(Q)=|\{x\in Q\cap Z:d^\circ(x)\ge\alpha\}|
                      \qquad(0<\alpha<1).
 \tag{E}\label{exactlocal}
\]
\end{imageresult}

\begin{proof}
\emph{Where lists of vanishing cost can accumulate.}
Fix $\alpha$. Consider all sets $\limsup_i U(\mathcal L_i)$
with $\mathcal L_i\in\mathfrak L_{r_i}$, $r_i\to0$, and
$\sum_i C_\alpha(\mathcal L_i)<\infty$. Let $S_\alpha$
be their essential union, the smallest measurable set modulo
null sets containing each candidate up to a null set. It is the union of a countable
subcollection up to null sets. Indeed on each bounded cube
choose finite subunions approaching the supremum of the
measures of finite subunions there. Their countable union
contains every other candidate up to null sets on that cube.
Use a countable exhaustion.

We claim that $L_\alpha(Q)=|Q\cap S_\alpha|$. Choose lists
within $2^{-i}$ of the supremum in \eqref{locimage} at
$r=2^{-i}$. The limsup of their intersections with $Q$ has
measure at least the limsup of the individual measures,
giving one inequality. For the reverse, fix $r>0$. In each
of the countably many defining sequences of $S_\alpha$
discard enough terms to guarantee membership in
$\mathfrak L_r$ and remaining total cost below $2^{-j-1}r$
for sequence $j\ge1$. The union of all remaining observer
sets covers $S_\alpha$ up to a null set. Finite concatenations
cost less than $r$ and cover arbitrarily much of
$Q\cap S_\alpha$. This proves the claim. In particular
$S_\alpha$ decreases modulo null sets as $\alpha$ increases.
For rational levels take nested representatives, changing
only a null set. Dyadic differentiation of their indicators
identifies $d^\circ$ almost everywhere with the supremum of
the rational levels whose sets contain the point.

\emph{The bound for arbitrary tests.}
Fix a bounded cube $Q$ and localize $E$ to its unit
neighbourhood. In that neighbourhood choose compact subsets
$K_i$ of $E$ leaving remainders $E_i$ of measure below
$2^{-i}$. If $x\in Q\setminus E$ and $D^\circ E(x)>\alpha$,
then for each $i$ one can choose a successful row through
$x$ with the prescribed cutoffs at $r_i=2^{-i}$, missing
$K_i$ since $x$ has positive distance from it. Thus $E_i$
succeeds there. By \eqref{regiontest} choose a finite portion
of this successful union missing measure at most $2^{-i}$ in
$Q$ of the union. The chosen list has cost at most $|E_i|$.
Summability of the missed measures shows that almost every
such $x$ is in $S_\alpha$. Use the countably many rational
levels and cubes to conclude. More precisely, for each fixed
real $\alpha$ this argument puts almost every exterior point
with arbitrarily small strict successes at $\alpha$ in
$S_\alpha$. It uses those successes only, so it applies also
when their limiting upper density is exactly $\alpha$.

\emph{One test for variable levels.}
Use both cutoff rules in the following construction. At stage
$n$ restrict observers to $Q_n'=[-n,n]^q$ and put
$R_n'=[-n-1,n+1]^q$, $\lambda_n=2^{-n}$. Work at cutoffs
$r\le 2^{-n}$. Choose integers $m_n$ with
$m_n^{-1}\le\lambda_n^2$. For each of the finitely many
levels $a=j/m_n$, $1\le j<m_n$, choose a finite list covering
$Q_n'\cap S_a$ up to an error of arbitrarily small measure
and at arbitrarily small cost. This is possible by the tail
construction above. Include level zero with $S_0=Z$ and
zero cost, by exhausting $Z$ with small images of ordinary
cubes. Take the combined measure of the errors and the sum
of the costs, for both rules, each below $2^{-n}$.
Discard entries whose observer regions miss $Q_n'$. All
remaining test regions are in $R_n'$ since $A_i\subset B_i$
and $\diam B_i\le2^{-n}$.

Unite the minimizing test sets for the individual lists.
Write $E_n^0$ for their union. On every atom $P$ of the
common refinement of the remaining test regions take a
subset of $P\setminus E_n^0$ of measure $\lambda_n|P\setminus E_n^0|$
and add it to the test to obtain $E_n$. This costs at most
$\lambda_n|R_n'|$ in total. Since each test region is a
union of atoms modulo null sets, for every assigned level
$a$ one has simultaneously
\[
 \frac{|E_n\cap A_i|}{|A_i|}
   =\lambda_n+(1-\lambda_n)\frac{|E_n^0\cap A_i|}{|A_i|}
   \ge a+\lambda_n(1-a).
\] By \eqref{regiontest}, or
its ordinary-row version at level zero, it gives strict
success throughout $B_i$ at every smaller positive level.

For each rule, outside one null set, $x\in S_a$ for
every positive rational $a<d^\circ(x)$. The combined
covering errors are summable, so almost every $x\in Z$
is missed by none of its assigned lists for all sufficiently
large $n$, when $x\in Q_n'$. This holds simultaneously for
both rules. At such a point choose the largest listed level
strictly below the corresponding $d^\circ(x)$, using zero
if needed. The gap is at most $m_n^{-1}$. If $d^\circ(x)<1$ the
gain is at least $\lambda_n(1-d^\circ(x))>\lambda_n^2$
eventually, so it exceeds the gap. This is pointwise in
$x$ and requires no uniform separation of $d^\circ$ from one.
At zero,
for instance, use strict success at $\lambda_n/2$. If
$d^\circ(x)=1$ the guaranteed levels tend to one.
Since $|E_n|\le 2^{-n}(1+(2n+2)^q)$, a sufficiently late
tail union has measure less than $\epsilon$. If necessary
add a set of arbitrarily small positive measure in $Z$.
Every strict success on a retained stage persists on the
union, with its own diameter bounds. Apply the upper bound
to this final test for both rules to obtain equality almost
everywhere on its complement in $Z$.

Finally for any real $0<\alpha<1$, $S_\alpha$ is contained
modulo null sets in $\{d^\circ\ge\alpha\}$ by rational
approximation from below. On the reverse side use the
simultaneous test of measure $<\epsilon$. Almost every
point with $d^\circ\ge\alpha$ off that test has arbitrarily
small strict successes at $\alpha$, including the equality
case. The compact approximation argument therefore puts
it in $S_\alpha$. Let $\epsilon\downarrow0$ to obtain
\eqref{exactlocal}. The same freedom to take small tests
proves minimality of the stated constant.
\end{proof}

The formula is also a test for equality of the two density
rules as sharp almost-everywhere bounds. They agree if and
only if the two values in \eqref{locimage} agree on dyadic
cubes at every rational level. For individual tests a stronger
sufficient condition at $x$ is that every sequence of images
shrinking through $x$ have shrinking sources. This fails at
the point in Proposition~\ref{zerofibre}. The local formula
does not assign pointwise values on exceptional null sets.

\paragraph{Using actual rows in the local formula.}
At a fixed cutoff pair the supremum of $|Q\cap U|$ with
$C_\alpha<r$ is unchanged if one uses only actual image rows
as entries, each with $A=B$. In fact, for either description
it equals
\[
 \sup_{|E|<r}|Q\cap\{M_{\mathcal I}\ind_E>\alpha\}|.
\]
Given a list, mix its optimizer with the full choice by a
sufficiently small positive fraction, so the cost stays below
$r$ and every inequality is strict. Conversely exhaust the
strict successful union for a given $E$ by finite lists,
using \eqref{regiontest} for the geometric entries. This
also justifies the change of representation in the flat
trace problem below.

For every fixed pair of cutoffs the global reciprocal
threshold $h$ in Theorem~\ref{globalclass} bounds $d^*$
almost everywhere. Indeed a level above $h$ has a fixed
finite halo bound, so its observer volume tends to zero
with the cost. For the image-only rule the same reasoning
uses $\delta=\infty$. The converse requires information on
where the small-cost lists occur.

\begin{imagecorollary}[A differential test on the line]\label{slopetest}
For $q=1$ put
\[
       R(z)=\frac{\|\nabla_y F(z)\|_1}{|F_x(z)|},
\]
with value $\infty$ at $F_x=0$. If $\inf R=0$ and
$R$ is not identically zero, every positive pair of cutoffs
gives infinite halo at $t=3/2$. Moreover both exterior
profiles are at least $2/3$ almost everywhere on the set
of values $v$ for which
\[
       2\rho_N\in\{R(z):F(z)=v\}
             \quad\text{for infinitely many first-family stages }N,
\]
where $\rho_N$ is the mesh in Theorem~\ref{smallimage}.
\end{imagecorollary}
\begin{proof}
The extended ratio is continuous by the rank assumption.
Connectedness gives $R=2\rho_N$ somewhere for each sufficiently
late $N$ under the first hypothesis. At such a point $z$ the
differential on the full vertical strips of
Theorem~\ref{smallimage} has images which are translates
and scaled copies of $B'_i$, with a possible reflection.
Indeed the range on the unit vertical cube is an interval
of length $2\rho_N|F_x(z)|$. Use the same transformation
of the common test. The strict fractions above $2/3$ and
unbounded ratios transfer by Theorem~\ref{diffimage}, separately
at each stage. The value $F(z)$ may change between stages.

For the local claim the specified set is measurable, being
a limsup of countable unions of compact images by exhaustion.
At each of its points $v$, arbitrarily late stages can be
realized on arbitrarily short intervals centred at $v$.
More precisely the finite-list argument for
Theorem~\ref{diffimage}, with source scale $s$ sufficiently
small after $z,N$ are fixed, puts the images in
$(v-4s|F_x(z)|,v+4s|F_x(z)|)$. They fill a fixed fraction
$\kappa_0>0$ of this interval and succeed strictly at $2/3$
on a test of relative size $o_N(1)$. Indeed the full strip images for the differential, divided
by $|F_x(z)|$, are inside $[-2,2]$ for late $N$, with
union length bounded below independently of $N$. Choose $s$
to preserve half this lower bound after normalization and
all the strict margins in the finite list. No uniform rate
of differentiability in $z$ is needed. Both diameters can
be made arbitrarily small.

If a bounded measurable subset $A$ of the specified values outside
$S_{2/3}$ in the proof of Theorem~\ref{localclass} had
positive measure, work at its density points. For any
$r>0$ use the intervals just constructed as a Vitali cover,
taking only intervals $I$ in a fixed bounded enlargement with
$|I\setminus A|<\kappa_0|I|/2$ and cutoffs below $r$. Take the relative
test costs less than $r$ divided by twice the length of the
enlargement. Finitely many disjoint intervals cover at least
half the subset in measure by the Vitali covering theorem.
The united test costs less than $r$ and succeeds on at least
$\kappa_0/4$ times the measure of the subset there.
By \eqref{regiontest} finite lists approximate this coverage.
This contradicts \eqref{locimage} on that subset. The same
argument applies to either rule.
\end{proof}

\section{Intermediate exterior densities}

The values zero, $2/3$ and one seen so far do not exhaust
the possibilities. We give a construction in which a horizontal
change of scale is visible on selected rows, yet the whole
collection of changes still admits the exceptional set
estimate needed in Theorem~\ref{cutoffimage}.

\begin{imageresult}[A continuum of sharp transitions]\label{continuumimage}
For every $2/3<d<1$ and $D\ge2$ there is a smooth surjective
submersion $F:\R^D\to\R$ with bounded gradient and $F_x$
bounded below by a positive constant, such that at every
pair of finite positive cutoffs
\[
       \Phi_{\mathcal I^F_{\delta,\eta}}(t)<\infty
                    \quad\Longleftrightarrow\quad 1<t<1/d
                         \qquad(t>1).
\]
The two sharp exterior profiles are equal to $d$ almost
everywhere. For both bases a single set of arbitrarily small
positive measure attains this value almost everywhere on
its complement, with strict exceedances.
\end{imageresult}

\begin{proof}
Take $M>1$ with $1/d=1+1/(1+M)$. In this proof $M$
denotes a distortion bound. Only the first vertical variable
$y$ is used. Integrate out the remaining variables as in
Theorem~\ref{coupledmap}.

\emph{Periodic changes on different vertical intervals.}
Choose a sequence of first-family stages $N\to\infty$ as
in Theorem~\ref{smallimage}. At each stage put
$\omega_N=2\rho$, with $\rho$ the mesh there, and choose
an integer $L_N\ge4$ with $L_N\omega_N\to\infty$.
Use $L_N$ successive indices $j$ for this stage. Write
$\nu_j=\omega_N$ throughout the block of indices.
Take a smooth $L_N$-periodic function $0\le\psi_N\le1$
supported in $[1/2,1]$ modulo the period, increasing then
decreasing on its support and equal to one on
$[1/2+1/N,1-1/N]$. Let $D_N=1+(M-1)\psi_N$ and
$\overline D_N$ be its mean over a period. Thus
$\overline D_N=1+O_M(1/L_N)$. For a small length $r_j>0$
and phase $\sigma_j$ set
\[
 H_j(t)=\sigma_j+
        \frac{r_j}{\overline D_N}
            \int_0^{(t-\sigma_j)/r_j} D_N(v)\,dv,\qquad
                               p_j=L_N r_j.
\]
Then $H_j(t+p_j)=H_j(t)+p_j$ and
\[
 1/M\le H'_j\le M,\quad
 \|H_j-\mathrm{id}\|_\infty\le C_M r_j,\qquad
 \|H_j''\|_\infty\le B_N/r_j
\]
with $B_N\ge1$ independent of phase and length. The middle
estimate follows by integrating the absolute deviation from
the mean over one period. The total variation of $H_j'$ on
any one period is bounded solely in terms of $M$.

Take a smooth positive function $b\le1$ on the line, equal
to one except on disjoint bounded intervals tending to
$+\infty$. On interval $j$ it is at least $\nu_j$ and
equals $\nu_j$ on a middle interval of length two.
Require $\log b$ to have a common Lipschitz bound. For
example, descend from zero to $\log\nu_j$ in the log
variable by a smooth step stretched to length
$1+|\log\nu_j|$, use the flat middle, and ascend by
reflection. Allow gaps of length ten. Use smooth cutoffs
$0\le\chi_j\le1$ equal to one on these intervals, falling to
zero over unit collars where $b=1$, with uniformly bounded
first derivatives. Put
\[
        g(y)=\int_0^y b,\qquad u=x+g(y),\qquad
        F(x,y)=u+\sum_j\chi_j(y)(H_j(u)-u).
\]
The sum is locally finite. By making all $r_j$ small we have
$1/M\le F_x\le M$ and $F_y\asymp_M b(y)$, since the cutoff
derivatives multiply $O_M(r_j)$ only where $b=1$.
Each function $x\mapsto F(x,y)$ is onto. All estimates
thus far hold for arbitrary phases.

\emph{Choice of lengths and a horizontal maximal estimate.}
For index $j$ keep the finite list of parent abscissa sets
$G_i$ from both families whose mesh immediately before the
stage is at least $\nu_j$. The pre-stage meshes tend to
zero, so the list is finite. Retain all horizontal rows
\[
 S=H_j(a+sG_i),\qquad a\in\R,\qquad
       u_j:=\nu_j r_j/B_N\le s\le v_j:=r_j/\nu_j.
 \tag{B}\label{bands}
\]
We prove that their union over $j$ has a finite halo, with
an appropriate choice of $r_j$.

Write $\mathbb E_l$ for averaging on the half-open dyadic
intervals of length $l$, a dyadic number. Choose a coarse
length $l_j$ just above $M v_j$ and a fine length $f_j<l_j$
so small that for every $S$ in \eqref{bands} and every
$0\le h\le1$,
\[
              \left|\avg_S(h-\mathbb E_{f_j}h)\right|\le1/j .
\]
Indeed $S$ has a bounded number of interval components for
fixed $j$, and length at least $u_j\min_i |G_i|/M$.
Only two end cells per component can contribute. Empty
lists need no constraint. Choose $r_j$ inductively
so small that $l_{j+1}\le f_j$. We may in addition take
$p_j$ to be a dyadic divisor of $2^{-k}$ in block number $k$,
and $r_j\to0$. All choices are uniform in the phases. Only after fixing the
lengths and dyadic scales will we select the phases.
Consequently the differences
$T_j=\mathbb E_{f_j}-\mathbb E_{l_j}$ satisfy
$\sum_j\|T_j h\|_2^2\le\|h\|_2^2$ by orthogonality of the
successive dyadic differences. Explicitly, the projections
are nested. For $i<j$, $T_i h$ is constant on each dyadic
cell of length $l_j$, whereas $T_j h$ integrates to zero
there. Since $T_j$ itself is an orthogonal projection,
Bessel's inequality applies to the resulting disjoint
ranges.

Fix $0<\lambda<1$ and $h=\ind_A$ with $|A|<\infty$.
Take a row $S$ in \eqref{bands} with $\avg_S h>\lambda$.
If $x\in S$ is outside
$\{M_{\rm int}h>\lambda/12\}$, then
$\mathbb E_{l_j}h\le\lambda/4$ almost everywhere on $S$.
Indeed each coarse cell meeting $S$ lies with $x$ in an
interval of length at most $3l_j$. For $1/j<\lambda/4$,
$\avg_S|T_jh|>\lambda/2$, hence more than fraction
$\lambda/4$ of $S$ lies in $\{|T_jh|>\lambda/4\}$,
since $|T_jh|\le1$.
For a fixed $j$ the halo bound for these rows is uniform
in $j$, since pulling back by $H_j$ loses at most $M^2$ in
fractions and the undeformed rows belong to $\pi\mathcal D$
of Theorem~\ref{cutimages}. Thus the length charged to this
index is at most $C_{\lambda,M}\|T_jh\|_2^2$, with dependence
also on the fixed basis. Indeed, writing
$A_j=\{|T_jh|>\lambda/4\}$, its charge is bounded by
\[
 M\,\Phi_{\pi\mathcal D}(4M^2/\lambda)\,
          |H_j^{-1}(A_j)|
 \le 16M^2\lambda^{-2}\Phi_{\pi\mathcal D}(4M^2/\lambda)
                   \|T_jh\|_2^2 .
\] Sum over $j$, and use the same
horizontal halo bound directly for the finitely many remaining
indices. The interval exceptional set costs $O_\lambda(|A|)$
as well. This proves the desired estimate.

\emph{Finiteness below $1/d$.}
Suppose the halo is infinite at $1<t<1/d$. Choose successful
rows and observers as in Theorem~\ref{cutoffimage}, now in
the physical target line. In addition to interval success
on the test $E$ at height $1/n$, exclude success at $1/n$
on $\{M_{\rm int}\ind_E>1/n\}$ for the union of
$\pi\mathcal D$ and the rows \eqref{bands}. The preceding
estimate bounds the excluded length by $C_n|E|$.
Once again the ratio of image length to hull length tends
to zero. For a source of scale $s\le\delta$ put
$w=\int_0^1 b(z+sy)\,dy$, where $z$ is the first vertical
translation. The hull length is $O_M(s)$ and a vertical
section gives image length $\gtrsim_{M,\delta} sw$, since
$b$ is comparable to $w$ over the section by the Lipschitz
bound on $\log b$. Therefore $w\to0$. The whole vertical
interval eventually lies where a single $\chi_j=1$ and
$j\to\infty$. The horizontal section bound forces late parent
stages as well.

In normalized coordinates the image thus has the form
\[
 H_j(a+sB),\qquad B=\{x+v(y):(x,y)\in V\},\qquad
 v(y)=\frac{g(z+sy)-g(z)}s\in[0,w].
\]
The notation $V$ includes the unused coordinates.
Here $w\ge\nu_j$, $v'\asymp_\delta w$ and
$|v''|\lesssim_\delta w$, so the density of $v$ has
supremum and variation $O_\delta(1/w)$, including its jumps.
Use the mesh choice of Theorem~\ref{cutoffimage}, writing
$k'$ for its selected private depth,
$D'=\min(2^{p_0/2},w^{-1/2})$ and $a'=(3/2)^{-k'}$.
The unweighted density argument for \eqref{imoutside} gives
\[
                    |O|\ge a'(1/2-o(1))
\]
for the image $O$ of the ordinary part of $V$. Indeed the fine
private product has interval discrepancy $o(w)$ from one.
Integrating against the vertical density of variation
$O_\delta(1/w)$ gives error $o(1)$ without any deletion.
The pushforward of normalized ordinary volume restricted
to $V$ therefore has density at most $(1+o(1))/a'$ and mass
at least $1/2-o(1)$. Hence $k'=0$ is impossible
along any further subsequence by the vanishing hull ratio
and uniform bi-Lipschitz bounds. In particular the pre-stage
mesh is at least $D'w\ge\nu_j$, so the parent is on
the finite list for $j$.

Write the observer as $H_j(a+s(x_*+v_*))$. For
$u_j\le s\le v_j$ use $H_j(a+s(G_i+v_*))$ as comparison row.
Otherwise choose an affine function $L$ of positive slope
agreeing with $H_j$ at the observer's parameter, with
\[
       |L-H_j|\lesssim_M sw\qquad\text{on }a+s[0,1+w].
\]
For $s<u_j$ use the tangent line and $B_N s^2/r_j\le s\nu_j$.
For $s>v_j$ use slope one and $r_j\le s\nu_j$. The comparison
row $L(a+s(G_i+v_*))$ belongs to $\pi\mathcal D$.

In either case at most $M^2|G_i|/n$ of the abscissae are
marked by the physical interval exceptional set. For every
cell with an unmarked ordinary point in the proof of
\eqref{imprivate}, its image after enlargement by $w$ lies
together with an unmarked comparison point in an interval
of length $O_M(s|Q|)$, where $Q$ is that cell and
$|Q|\ge D'w$. Thus its test intersection has length
$O_M(s|Q|/n)$. The wholly marked cells have total parameter
length $O_M(a'/n)$ by the same private balance. In normalized
units, with $W(x)=H'_j(a+sx)$ and $T=\{x:H_j(a+sx)\in E\}$,
this gives
\[
                 \int_{T\cap(X_i+[0,w])} W=o(a').
\]
The weights vary with the selected rows. We verify that
\[
   \int_{B\cap T}W\le a'\left(\int_0^1 W+o(1)\right),
   \qquad \int_O W\ge a'\big(m(W)-o(1)\big).
 \tag{J}\label{bandweight}
\]
If $s\le p_j$, the weights on $[0,2]$ have bounded variation
uniformly. Thus the weak equidistribution used for the common
masks in \eqref{weightedhit} holds uniformly by integration
by parts against the interval discrepancy of
Theorem~\ref{smallimage}. For the median estimate use the
same observation for the normalized ordinary law of $x$
against $(c_0-W(x+v))_+$, uniformly in $0\le v\le w$ and
a median $c_0$ of $W$. More explicitly, for a finite signed
measure $\mu$ on $[0,1]$ with interval discrepancy
$\sup_I|\mu(I)|\le e$, integration by parts for continuous
$g$ of bounded variation gives
\[
 \left|\int g\,d\mu\right|\le
              e\big(\|g\|_\infty+\operatorname{Var}(g)\big).
\]
Here $\mu$ is a normalized mask measure minus length, with
$e=o(1)$ uniformly. Translation and the positive part do
not increase the variation bound on $[0,2]$. The integral against uniform length
changes by $O_M(w)$ under translation by $v$. These are
the two uses of convergence against varying weights. The
private estimate above, the column enclosures in
Theorem~\ref{cutoffimage} and the density bound for the
ordinary law now prove \eqref{bandweight}.

If $s>p_j$, each full or partial period of $H_j'$ costs
at most $C_M r_j$ in the integral of $|H_j'-1|$. In particular
\[
 \int_0^2|W-1|
  \le \frac{C_M r_j}{s}\left(\frac{2s}{p_j}+1\right)
  \lesssim_M L_N^{-1}.
\] Here $N$ is the stage
assigned to the deformation, which may differ from the
selected parent's stage. The mesh before private step $k'$
is at most $1000^{-(k'-1)}$ and at least $D'w$. Thus
\[
 a'=(3/2)^{-k'}\ge(2/3)1000^{-(k'-1)}
                 \ge(2/3)D'w\ge(2/3)D'\nu_j.
\]
It follows from $L_N\nu_j\to\infty$ that $L_N^{-1}=o(a')$.
In this case the unweighted estimates imply
\eqref{bandweight} directly. In both cases
$\max W/\min W\le M$, so
$m(W)/\int_0^1W\ge1/(1+M)$ by comparing the two halves in
measure. Since $O\subset B\cap(X_i+[0,w])$, the marked-cell
estimate gives $\int_{O\cap T}W=o(a')$. Thus
\[
 a'\big(m(W)-o(1)\big)\le\int_{B\setminus T}W
   <(t-1)\int_{B\cap T}W
   \le(t-1)a'\left(\int_0^1 W+o(1)\right).
\]
Divide by $a'\int_0^1 W$, using $\int_0^1 W\ge1/M$.
This gives $t-1\ge1/(1+M)$ in the limit, a contradiction.

\emph{Equality and sharp exterior density.}
In the middle of vertical interval $j$, choose scale $r_j$
and horizontal translation so that the parameter $u$ on the
normalized square equals
$\sigma_j+r_j(x+2\rho y)$. Use the full-section variants
of Theorem~\ref{smallimage} at the deformation's own stage
$N$. Thus the target images are $H_j(\sigma_j+r_j B'_i)$.
In length units $r_j$, the weight is
$D_N/\overline D_N$ on the normalized coordinate. Its
integrals on $[0,1]$ and $[0,1/2]$ tend to $(1+M)/2$
and $1/2$, respectively. Equidistribution on $S$ and the
selected left parts $P'_i$ follows uniformly from the
interval estimates by bounded variation, as above. In
particular the common test $H_j(\sigma_j+r_j(S+\rho))$
has length comparable to $r_j/N$, the union has length
at least $c_M r_j$, and every row has length at most
$1+1/(1+M)+o(1)$ times the test length. Make the strict
additions of Theorem~\ref{cutoffimage}. The resulting test
has length $\le e_N r_j$, where $e_N\to0$ uniformly over
the block, and succeeds strictly above $d$. This proves
infinite halo at equality for any positive cutoffs.

Repeat the same configuration every $p_j$ in the target,
which is exact by horizontal translation by $p_j$. It fits
in a period for all sufficiently large blocks since the
parameter length is at most $2r_j<p_j$. Make the strict additions once at phase zero and translate
them with the entire pattern. Indeed, writing the phase as
a subscript, $H_{j,\sigma}(\sigma+r_j v)=\sigma+H_{j,0}(r_jv)$,
so the phase translates the full pattern without changing
its cost. In block $k$ choose phases successively. On
$[0,2^{-k}]$ each new pattern covers at least $c_M/L_N$
of the remaining length for some phase, since this holds
on average over one period. All periods divide $2^{-k}$,
so the same choice works on every dyadic interval of that
length. After $L_N$ choices the covered fraction is at
least $1-\exp(-c_M)$. The combined test cost per unit
interval is at most $e_N$ by periodicity.

On each unit interval keep the tests on that interval and
on its two neighbours. Their total cost per block is at
most $3e_N$, and no successful row needed in the middle
interval is lost for late blocks. Choose a summable subsequence
of costs on each unit interval with arbitrarily small total
over all intervals. The successful unions have full-measure
limsup there by dyadic differentiation, since each fixed
dyadic subinterval has a fixed positive covered fraction
throughout sufficiently late blocks. All diameters tend to
zero. Conversely the finite halo bounds below $1/d$ give
exterior density at most $d$ almost everywhere by compact
approximation. The horizontal section bound and $F_x\ge1/M$
give $s\kappa/M\le\diam F(R)$, so the same holds for the
image-only rule. The arbitrariness of the total test cost
and Theorem~\ref{localclass} give both asserted profiles.
\end{proof}

\begin{imageproposition}[Global blow-up with zero exterior density]\label{escapethreshold}
Both upper densities are invariant under any $C^1$
diffeomorphism $H$ of the target onto another open set, with
the point and test transported by $H$. The numerical threshold
need not be invariant. In fact there is an analytic submersion
onto the line with both exterior profiles zero almost everywhere
and infinite halo for every $t>1$ under every pair of positive
diameter cutoffs.
\end{imageproposition}
\begin{proof}
Fix $x$ in the target range and a measurable $E$ there.
Images shrink through $x$ if and only if their transforms
shrink through $H(x)$ by continuity in both directions.
The source is unchanged. On the shrinking images the
absolute Jacobian determinant is uniformly
$|\det DH(x)|(1+o(1))$. Thus
\[
 D^\circ_{H\circ F}(H(E))(H(x))=D^\circ_F E(x)
\]
for either rule. Null sets are preserved in both directions,
so minimality in Theorem~\ref{localclass} transports the
profiles as well.

Start with $P(x,y)=x+y_1$. Every image has hull length at
most $2s$ and length at least $s/2$ at source scale $s$,
using a vertical section and projecting it onto $y_1$.
Thus the halo is linear and ordinary differentiation gives
zero exterior density almost everywhere. Now set $F=H\circ P$
with $H$ the increasing analytic diffeomorphism $g$ of
Theorem~\ref{spikemap}. Take a first-family parent with
$|X_i|>3|G_i|/4$ and right endpoint $b_i=\sup G_i$.
Place it at scale $s=n^{-3}$ so that the parameter before
applying $H$ is
\[
                 n+s(x-b_i+y_1-7/8).
\]
It stays in $[n-2s,n+s/8]$. The core
$X_i\times(0,3/4)\times(0,1)^{D-2}$ has more than half
the parent volume and maps into the test
$H([n-2s,n-s/8])$, of length $O(s)$. On the other hand
a full vertical section with $x>b_i-1/16$ covers the
parameter interval $(n-s/16,n+s/16)$. Its image has length
asymptotic to $n^{-2}/\sqrt\pi$, as does the entire enclosing
interval after applying $H$. Indeed under $v=n^4(u-n)$
both intervals exhaust the rescaled line, whereas the
rescaled core interval lies below $-n/8$. The integrable
Gaussian bound of Theorem~\ref{spikemap} gives the common
leading term and an exponentially small excess over the
baseline on the core. Tiny rational boxes at a
preimage and two extreme corners suffice for each observer
to have test fraction greater than $1/(1+1/n)$.
Both diameters vanish and the halo ratio tends to infinity.
The successful regions escape to infinity. No fixed target
neighbourhood needs to contain these examples.
\end{proof}

\paragraph{Comparison of the examples.}
For the same two source bases, the following table gives
the threshold under any fixed pair of finite positive cutoffs
and the constant exterior profiles for the two shrinking rules.
Here $P=x+y_1$, $g$ is the function in Theorem~\ref{spikemap},
and the profiles are understood almost everywhere.
\[
\begin{array}{lccc}
 \text{Map}&\tau& d^*&d^*_{\rm im}\\ \hline
 P&\infty&0&0\\
 g\circ P&1&0&0\\
 x+\arctan y_1 &3/2&2/3&2/3\\
 \text{Theorem~\ref{continuumimage}, } 2/3<d<1&1/d&d&d\\
 x+g(y_1)&1&1&1
\end{array}
\]
In the last three rows the reciprocal threshold is attained
locally almost everywhere off an arbitrarily small test.
The second and last rows use the same analytic change of
variable at different places in the formula. In the second
row the change acts on the whole target. In the last it acts
on just one source coordinate, so horizontal translations
can move the successful regions to any fixed neighbourhood.

\section{The gap below two thirds for scalar submersions}

We now determine the set of possible \emph{constant} sharp
exterior profiles. It is
\[
                       \{0\}\ \cup\ [2/3,1].
\]
The same set describes the possible least constant bounds
when the profile is allowed to vary. Throughout, the two
source bases are those of Theorem~\ref{cutimages}, $D\ge2$,
and $F:\R^D\to\R$ is a $C^1$ submersion with range $Z$.
The source is the whole space. We use this hypothesis when
continuing paths on a fibre.

There are two mechanisms behind the gap. If small nonzero
slopes recur on a fibre, the common masks force density at
least $2/3$ almost everywhere on this set of values. If the slopes stay away from zero there,
the only possibilities almost everywhere are zero and one.
For this second assertion we must control both sparse parents
of late stages and rows of fixed positive relative volume.
The latter require a separate argument because the variation
of $F$ on the enclosing cube can be arbitrarily large.

\begin{imageproposition}[Slopes on a possibly disconnected fibre]\label{fibrepaths}
Write $z=(x,y)\in\R\times\R^{D-1}$, and use the ratio $R$
of Corollary~\ref{slopetest}. Define
\[
 r(v)=\inf_{F(z)=v}R(z),\qquad
 U=\{v\in Z:\text{some }z\in F^{-1}(v)
                              \text{ has }\nabla_y F(z)\ne0\}.
\]
If $v\in U$ and $r(v)=0$, the range of $R$ on $F^{-1}(v)$
contains $(0,\epsilon_v)$ for some $\epsilon_v>0$.
Consequently $d^\circ\ge2/3$ almost everywhere on this set of
values, for each of the rules of Theorem~\ref{localclass}.
If $Z\setminus U$ is nonempty, $r$ vanishes on all of $Z$.
\end{imageproposition}

\begin{proof}
The sets $U$ and $\{v:r(v)<c\}$ for $c>0$ are open,
since $F$ is open and $R$ is continuous into $[0,\infty]$.
On a part of a level where $R>b>0$ we can use $x$ as the
path parameter and solve
\[
   Y'(x)=-\frac{F_x\nabla_y F}{|\nabla_y F|^2}(x,Y(x)),
           \qquad |Y'|\le \frac{\sqrt{D-1}}{b}.
   \tag{T}\label{trpath}
\]
Here and below unadorned vector norms are Euclidean. The
right side is continuous. Peano's theorem gives local
existence, and uniqueness is unnecessary. The
chain rule keeps $F$ constant. If $b$ is omitted by that
fibre, a path starting above $b$ stays above $b$ and extends
in both directions to all $x\in\R$. Indeed at a finite
endpoint bounded speed gives a limit on the same fibre,
still above $b$, at which the solution continues. The same
continuation works if the ratio is bounded below by a
positive constant $b$ on the fibre. In this case solve on the
open set $\{R>b/2\}$ and use the bound $R\ge b$ along
the solution. In particular equality $R=b$ causes no
loss in the speed estimate.

Suppose the first assertion fails. There are arbitrarily
small positive omitted ratios. Choose one, $b$, below an
attained ratio and a second omitted ratio,
$0<a<b/(2\sqrt{D-1})$. Start \eqref{trpath} above $b$.
There is also a point with ratio below $a$. From that point
lift any specified $C^1$ path $y(t)$ in the transverse space
by solving for the first coordinate $\xi$,
\[
         \xi'(t)=-\frac{\nabla_y F(\xi(t),y(t))\cdot y'(t)}
                              {F_x(\xi(t),y(t))}.
\]
The ratio stays below $a$, $F_x\ne0$, and
$|\xi'|\le a|y'|$, so again continuation holds on every
compact parameter interval. First reach $y=Y(0)$ along a
segment. Then follow $Y(x)$ for all real $x$, giving
$|\xi'(x)|<1/2$. The function $x-\xi(x)$ changes sign,
so the two paths meet. This would give ratios below $a$ and
above $b$ at the same point. The contradiction proves the
interval assertion without assuming connectedness of the
fibre. Corollary~\ref{slopetest} applies since $2\rho_N\to0$.

If $v_0\notin U$ belongs to $Z$, the lift of every transverse
segment from a preimage $(x_0,y_0)$ has constant first
coordinate. Thus $\{x_0\}\times\R^{D-1}\subset F^{-1}(v_0)$.
A different fibre with $r(v)>0$ would cross this plane by
\eqref{trpath}. This proves the last assertion.
\end{proof}

\paragraph{Enlarging a test at a fixed level.}
Fix positive cutoffs $\delta,\eta$, possibly infinite, and
$0<\lambda<1$. For open $A\subset Z$ put
\[
 \mathcal H(A)=A\cup\{M_{\mathcal I^F_{\delta,\eta}}
                                   \ind_A>\lambda\}.
\]
We call a row admissible when it meets the two strict
cutoffs. For a placed source row $V$ let $J(V)$ be the
open interval hull of $F(V)$. In particular,
$|J(V)|=\diam F(V)$. For an interval $J$, $lJ$ denotes
the interval with the same centre and $l$ times its length.

\begin{imageproposition}[Reaching an interval in finitely many steps]\label{cubegrowth}
Fix $\beta>0$. There is an integer $m\ge1$ depending only
on $\beta$, $D$ and the fixed source construction, with the
following property. Let an admissible $V$ be contained in an
open axis-parallel cube $C$ of side $s$, with
\[
       |V|\ge\beta |C|,\qquad \sqrt D\,s/3<\delta.
\]
Let $J=J(V)$ and let $W$ be open in $\R$ and contain
$(2m+1)J$. Start with any open $A_0\subset Z$ containing
$F(V)$ and form $A_{j+1}=W\cap\mathcal H(A_j)$. Then
$A_m\cap(2m+1)J$ contains an open interval of length $|J|$.
No upper bound on $\diam F(C)$ is required.
\end{imageproposition}

\begin{proof}
\emph{A large fraction in a cube.}
Fix one normalized first-family parent with abscissae $G$
and ordinary part $X$ satisfying $|X|>3|G|/4$, as in
Theorem~\ref{spikemap}. Set $\theta=1-3^{-D}|G|/8$.
For any open subcube $Q\subseteq C$ with $\diam F(Q)<\eta$,
\[
   |Q\cap F^{-1}(A)|>\theta |Q|
            \quad\Longrightarrow\quad F(Q)\subset\mathcal H(A).
   \tag{G}\label{cubeprop}
\]
Indeed, for any observer in $F(Q)$ take a preimage in $Q$.
Place a copy $P$ of the fixed parent of scale $\ell(Q)/3$
through it with closure inside $Q$, where $\ell(Q)$ is the
side of $Q$. In the first coordinate, use a point of $G$
arbitrarily close to $\inf G$ if the preimage is in the
left half, or to $\sup G$ in the right half.
Translate the transverse intervals independently. Since $|P|=3^{-D}|G||Q|$,
the total defect in $Q$ is less than $|P|/8$. Thus the
ordinary part over $A$ has volume greater than $5|P|/8$. Retain more than half
the parent volume there by finitely many rational boxes in
normalized coordinates, using the open ordinary cell interiors.
Add tiny boxes at the preimage and two opposite extreme corners,
intersecting with $P$. They keep the column slacks and restore
the full diameter. If the core image has length $b_0>0$,
it lies in $A$. Take the added images of total length less
than $(\lambda^{-1}-1)b_0$, possible by continuity of $F$
at the three points. This gives strict success at $\lambda$. Both
diameter constraints hold by the scale choice and $P\subset Q$.
This proves \eqref{cubeprop}.

\emph{Expansion inside the source cube.}
Write $h=|J|$ and $\theta'=(1+\theta)/2$. Choose $m$ so that
\[
             \beta\big(1+(1-\theta')5^{-D}\big)^m>1.
\]
Set $B_j=C\cap F^{-1}(A_j\cap (2j+1)J)$ for $0\le j\le m$.
These sets increase and $B_0$ contains $V$. For $j<m$ and
$z\in B_j$ expand $Q_u=z+u(C-z)$ from $u=0$ to $u=1$.
The fraction of $B_j$ in $Q_u$ starts at one since $B_j$
is open. Both this fraction for $u>0$ and the image diameter
are continuous in $u$, by convergence in volume of the cubes
and uniform continuity of $F$ on $\overline C$, respectively.
Stop at the first occurrence of either
\[
     |B_j\cap Q_u|=\theta'|Q_u|
                      \quad\text{or}\quad \diam F(Q_u)=h.
\]
A stop exists since $\diam F(C)\ge h$. At either stop
\eqref{cubeprop} applies with $A=A_j$, since $h<\eta$.
The image interval contains $F(z)\in(2j+1)J$ and has length
at most $h$. It is contained in $(2j+3)J$, hence also in
$W$. Thus $Q_u\subset B_{j+1}$.

If an image has reached length $h$, even in a tie, it remains
in every subsequent $A_i$ since it lies in $W$. Otherwise the stopped cubes cover $B_j$. By the
$5$-covering lemma in the maximum norm choose disjoint
ones with total volume at least $5^{-D}|B_j|$. Each adds
the fraction $1-\theta'$ of its volume outside $B_j$, giving
\[
            |B_{j+1}|\ge\big(1+(1-\theta')5^{-D}\big)|B_j|.
\]
This cannot continue for $m$ steps. All uses of
\eqref{cubeprop} occur before any image exceeds the original
length $h$.
\end{proof}

\begin{imageproposition}[Reaching transverse values in a late parent]\label{gapbridge}
Let $K_c=\{v\in Z:r(v)\ge c\}$, $c>0$. Except for finitely
many parent shapes in the two families, every admissible
placed parent or variant $V$ satisfies
\[
          F(V)\subset A\quad\Longrightarrow\quad
                    K_c\cap J(V)\subset\mathcal H(A)
\]
for every open $A\subset Z$.
\end{imageproposition}
\begin{proof}
For both families $G_i$ meets the interior of every cell
of the grid immediately preceding its stage. Indeed the
ordinary part imposes only later private masks, each
retaining positive measure in every preceding cell, as
in the construction data of Theorem~\ref{cutoffimage}.
Consequently $\sup_{u\in[0,1]}\operatorname{dist}(u,G_i)\to0$
uniformly as the stage increases. Take stages where this
supremum is below $c/(4\sqrt{D-1})$.

Write $P$ for the full parent of $V$, with scale $s$.
For $v\in K_c\cap J(V)$ take two points of $V$ whose values
straddle $v$. Join each within its vertical section of $P$
to the centre of the transverse cube. Then join these two
central points horizontally in the enclosing cube. If the
value $v$ is met on a vertical segment it belongs to $F(P)$.
Otherwise it is met on the central segment. By
\eqref{trpath} move on this level to a parent abscissa
within $cs/(3\sqrt{D-1})$. Here $R\ge c$ everywhere on
the chosen level, including the case $r(v)=c$. Hence the
transverse displacement is at most $s/3$, so the path ends inside $P$.
Thus $v\in F(P)$ in either case.

For a full parent this suffices. For a variant adjoin a tiny
rational box at a preimage in $P$ and intersect with $P$.
The added source volume can be smaller than all the positive
slacks. Its image stays in the open interval $J(V)$ and
can have arbitrarily small length. The original image has
positive length and lies in $A$, so we have strict success
at $\lambda$ without changing either diameter. The full
parent itself need not meet the image cutoff.
\end{proof}

\paragraph{Combining the two estimates.}
For fixed $c>0$ choose $\beta>0$ to work for every one of
the remaining finitely many shapes and all their cuts.
Indeed in the enclosing cube of side $s$ the relative
volume is at least $|G_i|/2$ and the diameter is at least
$\sqrt{D-1}\,s$, by the diameter rule for variants.
Ordinary cubes also qualify. In particular the source
condition of Proposition~\ref{cubegrowth} follows from
admissibility, since $\sqrt D/3\le\sqrt{D-1}$.
Let $m$ be as there and put $l=2m+1$.
For a finite family of admissible $V_i$ put $J_i=J(V_i)$
and suppose $W$ contains every $lJ_i$. Starting with
$A_0=\bigcup_i F(V_i)$, iterate as in that proposition.
Then
\[
       K_c\cap\bigcup_i J_i
          \ \subset\ A_m\ \cup\
          \{M_{\rm int}\ind_{A_m}>1/(2l)\}.
    \tag{U}\label{hullreach}
\]
Indeed Proposition~\ref{gapbridge} puts the late contribution
in $A_1$. For each remaining row, $lJ_i$ contains an interval
of length $|J_i|$ in $A_m$. In particular the left side has
measure at most $C_l|A_m|$. The number of steps and $C_l$ are
independent of the cutoffs, $\lambda$ and the list.

\begin{imageresult}[A local dichotomy on transverse fibres]\label{localdichotomy}
For each of the two shrinking rules,
\[
              d^\circ(v)\in\{0,1\}
                  \quad\text{for a.e. }v\text{ with }r(v)>0 .
\]
\end{imageresult}
\begin{proof}
Suppose otherwise. By countable exhaustion and inner regularity
there exist $c>0$, $0<\lambda<1$ and a compact set
$K\subset K_c$ of positive measure on which
$0<d^\circ<\lambda$. Take $m,l$ from \eqref{hullreach}.
Use cutoffs $(1/n,1/n)$ or $(\infty,1/n)$ as appropriate,
and write $\mathcal H_n$ for the corresponding enlargement
at level $\lambda$.

First, whenever $|A_n|\to0$ for open tests we have
\[
                    |K\cap\mathcal H_n(A_n)|\to0 .
    \tag{Y}\label{vanishlocal}
\]
Indeed fix $r>0$ and take $n$ so large that $1/n<r$
and $|A_n|<r$. By \eqref{regiontest} the strict successful
union at these cutoffs is a union of observer regions.
Each finite sublist belongs to $\mathfrak L_r$ and has
$C_\lambda\le |A_n|$. Exhausting the successful
union shows
\[
 |K\cap\mathcal H_n(A_n)|\le |A_n|+
 \sup_{\substack{\mathcal L\in\mathfrak L_r\\
                   C_\lambda(\mathcal L)<r}}
                   |K\cap U(\mathcal L)|.
\]
First take the upper limit in $n$ and then let $r\downarrow0$.
The result is at most $L_\lambda(K)=0$ by
\eqref{exactlocal}, since $d^\circ<\lambda$ on $K$.

Use the attaining set $E$ of Theorem~\ref{localclass} with
$|E|<|K|/4$. At almost every $v\in K\setminus E$ there are
arbitrarily small admissible images through $v$ on which
the test fraction is bounded below by a positive number
depending on $v$. Along this sequence
\[
             \frac{|F(V)|}{|J(V)|}\longrightarrow0.
\]
Indeed $|E\cap J(V)|/|J(V)|\to0$ by ordinary interval
differentiation. For fixed $n$ the hulls through these points
with the stated cutoffs and ratio below $1/n$ form a Vitali
cover. Select finitely many disjoint such $J_i$ covering at
least $|K|/2$ of $K$ in measure. Their total length is
bounded independently of $n$, since they meet $K$ and
have length below $1/n$.

Now $A_{0,n}=\bigcup_i F(V_i)$ has measure $O(1/n)$.
Use the open $(l+1)/n$-neighbourhood $W_n$ of $K$ for
$W$ in \eqref{hullreach}. It contains all $lJ_i$ and
$|W_n\setminus K|\to0$. Thus \eqref{vanishlocal} gives
successively
\[
 |A_{j+1,n}|=|W_n\cap\mathcal H_n(A_{j,n})|\longrightarrow0
                                      \qquad(0\le j<m).
\]
But \eqref{hullreach} and the interval maximal inequality
give $|K|/2\le C_l|A_{m,n}|$. This contradiction works
without any restriction on the source diameters in the
image-only case.
\end{proof}

\begin{imageresult}[Exact spectrum of constant sharp exterior densities]\label{constantspectrum}
For either shrinking rule, as $F$ ranges over smooth scalar
submersions on $\R^D$, $D\ge2$, the set of possible almost
everywhere constant profiles on $Z$ is exactly
\[
                    \{0\}\cup[2/3,1].
\]
It is also the exact set of possible values of
$\operatorname*{ess\,sup}_{v\in Z}d^\circ(v)$. Both conclusions
hold already with surjectivity onto $\R$ imposed, and remain
true with $C^1$ regularity. Each listed constant can be
realized for the two rules simultaneously.
\end{imageresult}
\begin{proof}
On $U$ combine Proposition~\ref{fibrepaths} and
Theorem~\ref{localdichotomy}. Almost everywhere there the
profile is either zero or at least $2/3$. If $U=Z$, this
also gives the assertion about the essential supremum.
If $\varnothing\ne U\ne Z$, Proposition~\ref{fibrepaths}
gives $r=0$ everywhere. Hence $d^\circ\ge2/3$ almost
everywhere on the nonempty open set $U$, again sufficient
for both conclusions.

If $U$ is empty, $F(x,y)=H(x)$ with $H'$ nowhere zero.
The horizontal projection has finite halo at every level
by Theorem~\ref{cutimages}. Compact approximation gives
exterior profile zero for the image-only rule and thus for
both rules. The target diffeomorphism $H$ preserves this
conclusion by Proposition~\ref{escapethreshold}.

For the reverse inclusions use the examples in the table
after Proposition~\ref{escapethreshold}. In particular
Theorem~\ref{continuumimage} supplies the open interval
$(2/3,1)$, and Theorem~\ref{equaldiff} supplies its endpoints.
\end{proof}

The theorem concerns sharp bounds off measurable tests.
It does not prohibit an individual test from having a smaller
upper density. For a varying profile we have proved the
pointwise gap almost everywhere on $U$. The remaining
values, whose fibres consist entirely of planes, are treated
in Theorem~\ref{flatspectrum} below.

\begin{imagecorollary}[A global alternative and the range of thresholds]\label{globalgap}
Fix any two positive diameter cutoffs, allowing infinity.
If $\inf_z R(z)>0$, either the halo is infinite at every
$t>1$ or
\[
                 \Phi_{\mathcal I^F_{\delta,\eta}}(t)\le C t
                                      \qquad(t>1).
\]
For all scalar submersions with $\nabla_yF$ not identically
zero, the threshold belongs to $[1,3/2]\cup\{\infty\}$.
For each fixed pair of finite positive cutoffs every member
of this set occurs among smooth surjective maps of this kind.
\end{imagecorollary}
\begin{proof}
In the first case take $c>0$ with $K_c=Z$. Suppose the halo
is finite at $1/\lambda$ for some $0<\lambda<1$, with value
$B$. With $W=\R$, each step of \eqref{hullreach} increases
measure by a factor at most $1+B$. Let a finite list of
admissible rows succeed on $\ind_E$ at level $1/t$. In
decreasing order of hull length keep disjoint hulls $J_i$,
discarding those meeting one already kept. The original
images lie in $\bigcup_i 3J_i$. The retained images are
disjoint, so their union $A_0$ has measure at most $t|E|$.
Each $J_i\subset Z$ since $Z$ is an interval. Apply
\eqref{hullreach} to the retained list to bound the total
measure reached by the original list by
\[
          3\sum_i |J_i|
              \le 3C_l(1+B)^m t|E|.
\]
Exhaust the open successful union by finite lists.
The factor $3C_l(1+B)^m$ is independent of $t$ and
of the list. No enlargement of either cutoff was used.

If the infimum vanishes but $R$ is not identically zero,
Corollary~\ref{slopetest} gives blow-up at $3/2$, and
Theorem~\ref{globalclass} includes the transition itself
whenever it exceeds one and is finite. The same comparison
table supplies all the thresholds for finite cutoffs.
\end{proof}

For clarity, the arguments separate as follows. The first
two rows concern almost every target value of the indicated
kind. The last two concern the whole map and fixed cutoffs.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Conclusion\\
\midrule
$v\in U,\ r(v)=0$ & $d^\circ(v)\ge 2/3$\\
$r(v)>0$ & $d^\circ(v)\in\{0,1\}$\\
$\inf R=0,\ R\not\equiv0$ & $1\le\tau\le3/2$\\
$\inf R>0$ & $\tau\in\{1,\infty\}$\\
\bottomrule
\end{tabular}
\end{center}
The restriction on $\nabla_yF$ in the threshold statement
matters to the proof. A change $F=H(x)$ preserves the zero
exterior profile, but a target change of variable need not
preserve numerical halo bounds. The variational formula of
Theorem~\ref{globalclass} continues to apply in this case.

\section{Nonconstant profiles on entirely flat fibres}

The gap for constant densities has a precise limitation.
There can be many horizontal sheets over the same target
interval. Although every sheet separately differentiates
indicators there, the union need not do so. In fact the two
sharp bounds can vary independently subject to their order.
We first state the classification, including the constraints
imposed by the ends of the range.

Keep the two fixed bases of Theorem~\ref{cutimages} in
$\R^D$, $D\ge2$. For a scalar submersion $F$ with open
interval range $Z$ put
\[
 T=Z\setminus U=\{v\in Z:\nabla_yF=0
                        \text{ everywhere on }F^{-1}(v)\},
 \qquad f(x)=F(x,0).
\]
The set $T$ is relatively closed by
Proposition~\ref{fibrepaths}. All interiors and boundaries
of subsets of $Z$ below are relative to $Z$. We write
$p=d^*$ for the sharp exterior profile when both diameters
shrink and $q=d^*_{\rm im}$ when only the image diameter
shrinks. Profiles are identified up to sets of length zero.
In particular these are the least bounds off all tests,
not the densities of one preassigned test.

\begin{imageresult}[Classification on the flat values]\label{flatspectrum}
Fix an open interval $Z$ and a relatively closed subset
$T\subset Z$. The following list describes exactly the
measurable pairs $(p,q)$ on $T$ that occur for a $C^1$
submersion $\R^D\to Z$ onto $Z$ with this flat set. Every
pair in the list is attained by a $C^\infty$ submersion.

\begin{enumerate}
\item If $U=Z\setminus T$ is empty, $p=q=0$.
\item If $U$ is nonempty and its closure is compact in $Z$,
then $p=q=\ind_{\partial T}$ on $T$.
\item Otherwise, put $J=(\inf U,\sup U)$, allowing infinite
endpoints. The exact conditions are
\[
 \begin{array}{ll}
 p=q=0 &\text{on }T\setminus\overline J,\\
 0\le p\le q\le1 &\text{on } T\cap J,\\
 q=1 &\text{on }\partial T .
 \end{array}
\]
These conditions, like all conclusions about the profiles,
hold almost everywhere.
\end{enumerate}
For an individual map the two profiles both equal
$\ind_{\partial T}$ almost everywhere on the flat values
of finite multiplicity, meaning $\# f^{-1}(v)<\infty$.
\end{imageresult}

For example, with $Z=\R$ and $T=[0,1]$ the choices
\[
              p(v)=v/3,\qquad q(v)=(1+v)/3
                         \qquad(0\le v\le1)
\]
give two different nonconstant profiles, both strictly
between zero and $2/3$ almost everywhere on $T$. One can
also take $p=1/4$ and $q=1/2$ there. On a compact
nowhere dense flat set of positive measure one can prescribe
$p$ arbitrarily, while $q=1$ almost everywhere. In these
examples $U$ is open and nonempty, and both profiles are
at least $2/3$ almost everywhere on $U$ by
Proposition~\ref{fibrepaths}. There is no conflict with
Theorem~\ref{constantspectrum}.

\paragraph{Flat planes and a test for a given map.}
Every preimage of $v\in T$ lies on a full plane of that
level, by the last part of the proof of
Proposition~\ref{fibrepaths}. In particular, with $\pi(x,y)=x$,
\[
 \begin{gathered}
 F^{-1}(T)=f^{-1}(T)\times\R^{D-1},\qquad
 F(V)\cap T=f(\pi V)\cap T,\\
 F(x,y)\in(a,b)\ \Longleftrightarrow\ f(x)\in(a,b)
                              \quad(a,b\in T,\ a<b).
 \end{gathered}
 \tag{F1}\label{flatbarrier}
\]
The last equivalence follows by connectedness of the vertical
space, since crossing either endpoint would force the entire
plane to have that value. At any preimage of a flat value,
$f'\ne0$. Thus the abscissae of its planes are isolated.
The same barrier argument works with just one flat endpoint.
In particular, for $a\in T$, $F(x,y)<a$ holds if and only
if $f(x)<a$, and likewise for $>a$.

There is also a restricted version of the test in
Theorem~\ref{localclass}. For a bounded measurable
$K\subset T$, use the actual image rows $A_i=B_i=F(V_i)$
with observers restricted to $K$. In \eqref{imageprogram}
use only the atoms in $T$ of the traces $f(\pi V_i)\cap T$,
with the right sides replaced by
\[
             \big(\alpha |F(V_i)|-|F(V_i)\setminus T|\big)_+ .
\]
Then \eqref{locimage} still gives
$|K\cap\{d^\circ\ge\alpha\}|$. Indeed the restricted cost is
no larger. Discard rows missing $K$ and add to a minimizing
test the part outside $T$ of the $r$-neighbourhood of $K$
inside $Z$. This restores all the original constraints.
The added cost tends to zero, since $\overline K\cap Z\subset T$
and the neighbourhoods are bounded. The freedom to let the
cost and diameter bounds tend to zero independently in
\eqref{locimage} proves the assertion. One can thus compute
a given profile on $T$ using the horizontal traces and the
lengths contributed outside $T$.

\begin{flatlemma}[Boundary values and finite multiplicity]\label{flatboundary}
Almost everywhere on $\partial T$ the single test $U$ gives
$D^*_{\rm im}U=1$. At flat values of finite multiplicity,
both profiles equal $\ind_{\partial T}$ almost everywhere.
\end{flatlemma}
\begin{proof}
Put $B=\{x:\nabla_yF(x,y)\ne0\text{ for some }y\}$.
First consider $v\in T$ with arbitrarily small intervals
$I=(a,b)$ about $v$, $a,b\in T$, for which a component
of $f^{-1}(I)$ contains both a root $x_0$ of $f=v$ and
some $x_1\in B$. In one such component fit a closed interval
of length $s$ containing $x_0,x_1$ in its interior. Position
a transverse cube of side $s$ with a point of nonzero
transverse derivative at $x_1$ in its interior. On this
cube the vertical image at $x_1$ contains an interval of
positive length in $U$, and a fixed shorter interval is
still covered at every sufficiently close abscissa.
This follows by taking two interior transverse points
with distinct values and joining them by a segment.

Use full first-family parents at scale $s$, which give
actual images for both bases by Proposition~\ref{anyimage}.
By the mesh property in Proposition~\ref{gapbridge}, an
arbitrarily small horizontal translation places a parent
abscissa at $x_0$ and another arbitrarily close to $x_1$,
keeping the entire horizontal span inside the component.
All images lie in $I$ by \eqref{flatbarrier}. Their length
in $T$ is bounded by $C s |G_i|$, with $C$ a bound for
$|f'|$ on the fixed, slightly enlarged interval. This tends
to zero as the stage goes to infinity. First fix $I$ and
the placement scale, then take the stage sufficiently late.
The fraction in $U$ tends to one along shrinking windows.
If the intervals in the source can also be taken with
$s\to0$, the same proof gives $D^*U(v)=1$.

We check that the window condition holds almost everywhere
on $\partial T$. Ignore the countably many points of $T$
which fail to be accumulation points of $T$ on both sides.
Among the remaining boundary points, let $B_m$ be those
with no such window of length less than $1/m$. For
$v<w$ in $B_m$ with $w-v<1/m$, there can be no nonflat
value between them. Otherwise \eqref{flatbarrier} gives a
point $x_1\in B$ with $f(x_1)\in(v,w)$. Travel along the
line towards any root of $v$, stopping at the first root of
$v$ or $w$. The segment stays over $[v,w]$. Slightly enlarge
that interval on both sides using endpoints in $T$. This
gives a forbidden window for one of the two endpoints.
Hence in any interval shorter than $1/m$ there are at most
two points of $B_m$, since a middle point would be interior
to $T$. This proves the claim. The sharp bound for $U$
now gives $q=1$ almost everywhere on the boundary.

For finite multiplicity keep the exclusion of the countably
many values without two-sided flat accumulation, and exclude
also the at most four
finite limits inferior and superior of $f$ at the two ends
of the line. Then $f^{-1}((v-\epsilon,v+\epsilon))$ is
bounded for some $\epsilon>0$. Otherwise an end has $v$
strictly between its limits inferior and superior and there
are infinitely many roots by continuity. If $v\in\partial T$,
choose nonflat values tending to $v$ and corresponding
points $x_j\in B$. Bracketing by flat values gives
$f(x_j)\to v$. A subsequence therefore tends to a root
$x_0$ of $v$. In the previous argument we can now take
$s\to0$ by using $x_j$ sufficiently close to $x_0$ inside
each fixed window. This proves $p=q=1$ almost everywhere
on this part of the boundary.

For $v\in\operatorname{int}T$ with finite multiplicity as
above, the inverse image under $f$ of a sufficiently small
interval about $v$ consists of finitely many regular branches.
This follows by the inverse function theorem and compactness.
For any open interval $I$ of flat values the map is exactly
$f(x)$ over $I$. An image shrinking through $v$ thus has
horizontal projection in finitely many intervals shrinking
to the roots. Its scale must tend to zero even under the
image-only rule. Indeed the horizontal projection of a
parent or variant retains at least half the parent abscissa
length. For later use we record the uniform estimate
\[
         \frac{|G_i\cap L|}{|G_i|}\le C |L|^\sigma,\qquad
          \sigma=1-\log_{1000}(3/2)>0,\quad |L|\le1
       \tag{F2}\label{flatfrost}
\]
for all intervals $L$, including the unit prototype for cubes.
To prove it, first take an intersection of $k$ selected masks.
At most $1+\log_{1000}(1/|L|)$ of their meshes are at least
$|L|$. Drop those masks. At the first finer mesh cover $L$
by cells of total length at most $3|L|$ and drop that mask
as well. For the later masks multiply the factors
$b^{-1}(1+2^{-p-4})$ at their respective steps $p$.
The product of the error factors is bounded independently
of the number of steps by the balance bounds of
Theorem~\ref{smallimage}, with $b=3/2$. More precisely, if
$j$ masks were dropped the bound is $C|L|b^{-(k-j)}$,
also when no finer mesh occurs. Sum over the ordinary and
column intersections using the sum of their nominal masses
$\lesssim |G_i|$ from Theorem~\ref{cutoffimage}. This
proves \eqref{flatfrost}. A scale bounded below would put
half the normalized mass in a fixed finite number of
intervals of lengths tending to zero, a contradiction.

Consequently any such sequence eventually uses just one
branch per row. Indeed the finitely many distinct roots
have pairwise disjoint neighbourhoods with positive
separation, while the projection diameter is at most
the source scale. On each branch the horizontal projection
differentiates indicators by Theorem~\ref{cutimages} and
the local $C^1$ change of variable in
Proposition~\ref{escapethreshold}. Use a countable cover by
regular coordinate charts, so each fixed test has only a
null exceptional set. This proves the asserted zero profiles
by minimality in Theorem~\ref{localclass}.
\end{proof}

\paragraph{Necessity of the conditions.}
If $U$ is empty, Theorem~\ref{constantspectrum} gives the
claim directly from the horizontal projection. Otherwise
work in a bounded coordinate $Z=(0,1)$ by a smooth target
diffeomorphism, which preserves both profiles. Write
$a=\inf U$ and $b_0=\sup U$. Each component of
$f^{-1}((0,a))$ is strictly monotone and must have an
unbounded end, since two finite endpoints would both have
value $a$. Thus each value there has at most two roots.
The same holds above $b_0$. If $a>0$ and $b_0<1$, both
outer ranges are attained by $f$ by \eqref{flatbarrier}
and surjectivity onto $Z$. They occupy opposite ends of
the line. The limits there are $0$ and $1$, respectively,
since each outer range can be attained only on its one
tail. Every flat value then has finitely many roots.
Lemma~\ref{flatboundary} and the order $0\le p\le q\le1$
prove all the necessary conditions.

For sufficiency when $U$ has compact closure in $Z$, use
a smooth diffeomorphism $g:\R\to(0,1)$ and put
\[
               F(x,y)=g(x)+\psi(g(x))\tanh y_1 ,
\]
where $\psi$ is smooth, positive on $U$, zero elsewhere,
and smaller than half the distance to the boundary of each
component of $U$ inside that component. Such functions are
obtained by summing nonnegative smooth bumps compactly
supported in $U$, positive on a countable cover, with their
norms through order $j$ and their ratios to the distance
bounded by $2^{-j-2}$ for bump $j$. Off $U$ the unperturbed
derivative is nonzero, and over $U$ the transverse derivative
is positive. The map is onto by taking $y_1=0$. This also
covers $U=\varnothing$ with $\psi=0$.

\paragraph{How to change an average by a prescribed amount.}
For the remaining case we will use many separate inverse
branches over the same interval. A change on one short part
of a branch can make a prescribed fraction of an image lie
inside a small test. We must prevent \emph{all other}
placements of both families from producing a larger fraction.
The next two lemmas give this control. They use the actual
mask hypotheses of \cite{exact}, without any independence
assumption between the two families.

For the abscissa set $G_i$ write $X_i$ for its ordinary
part and set $e_i=1/2$ for the first family and $e_i=1$
for the second family. The projection of a row over a
placement $u+sG_i$ has length at least $e_i s|G_i|$.
For the unit interval prototype of a cube use $e_i=1$.
The index $i$ includes the family and the stage throughout
the next two lemmas.

\begin{flatlemma}[Two placements within one family]\label{flatcorrelation}
Let $L(x)=u+rx$, $L'(x)=u'+sx$ with $r,s>0$, and suppose
$i,j$ are in the same family. If $i,j$ are different
prototypes, including different stages, or
$|r-s|\ge\epsilon\max(r,s)$ with $i$ sufficiently late
depending on $\epsilon>0$, then
\[
 \frac{|L(X_i)\cap L'(G_j)|}{s|G_j|}
                      \le C(1+r/s)|X_i|.
 \tag{F3}\label{flataffine}
\]
\end{flatlemma}
\begin{proof}
We spell out the two-factor use of
\cite[Appendices A.4 and C.2, (10)--(12)]{exact}.
Expand $G_j$ into the ordinary and column intersections of
Theorem~\ref{cutoffimage}, using a sum for the upper bound.
Before using any product test, enlarge each column piece by
dropping all $m$ initial common masks. In the notation of
that theorem the sum of nominal masses is now
\[
 b^{-M}\left(1+\sum_k b^{a_{jk}-\ell_k}\right)
 \le b^{-M}\left(1+b^m\sum_k b^{-x_k}\right)
 \lesssim |G_j|.
\]
Indeed $b^m\le bN$ and the sum is at most $N^{-11}$
in the first family, and $m=0$ in the second. This leaves
only the private and column masks to which the cited
product test applies.

Normalize each remaining mask by multiplying its indicator
by $b=3/2$. In the product of the two placed intersections
remove the steps in reverse order. The precise input is that
at a step numbered $p$ the change of the normalized product
integral is at most $2^{-p}\max(r,s)\sigma_p$, where
$\sigma_p\le1$ is the preceding mesh. This is the product
test (12) there, with at most two positions, allowing
arbitrary earlier factors on either map. Only maps carrying
the current mask have a separation requirement.

In particular the product test does not require the stage
orders of the two slots to coincide. At a step active in
only one slot the other slot is already a product of earlier
factors. Its breakpoints are included when the integration
interval is subdivided for the raw discrepancy estimate.
More precisely, at the private and column steps of a
stage of private depth $M$, the construction in
\cite[Section~1.1, Appendix~C.2, (10)--(12), and
Corollary~C.6]{exact} allows up to
$n_*=\lceil10b^M\rceil$ positions in either family.
An inactive position carries no current mask. Its interval
may have any location and scale and its earlier factors
may repeat those in other positions. For \eqref{flataffine}
we only need two positions. The higher order is used
in \eqref{fullorder27} below.
The first slot contains private masks only. Thus a step
can be active twice only for the very same private mask in
the same row and stage. In that case the relative separation
of the maps is
$\max(|u-u'|,|r-s|)/\max(r,s)\ge\epsilon$.
The required separation is at most $\lambda_i/16$, where the stage
parameter $\lambda_i\to0$ by the choice in
\cite[Appendix C.3]{exact}. Equivalently one may drop the
first private factor at cost $b$ and use the vanishing
previous private mesh at all subsequent private steps.
This justifies each removal. The total error is bounded
by $\max(r,s)$, and the remaining interval intersection
has length at most $\min(r,s)$. Thus each normalized integral
is at most $r+s$, independently of both depths. Undo the normalization.
The nominal mass of $X_i$ is comparable to $|X_i|$, and
the sum of the nominal masses for the enlarged second slot is
$O(|G_j|)$ as shown above. This proves \eqref{flataffine}.
\end{proof}

\begin{flatlemma}[A small set with a sharp upper bound for every placement]\label{flatselect}
Let $\theta\downarrow0$. One can choose a prototype $G_*$,
an open set $P\subset X_*$ and a number
$\gamma=|P|/(e_*|G_*|)$ such that
\[
 \begin{gathered}
   P\ \text{lies in an interval of length at most }\sqrt\theta,
   \qquad \theta\le\gamma=o(1),\qquad |G_*|\le\theta^4,\\
   \frac{|P\cap(u+sG_j)|}{e_j s|G_j|}
                     \le (1+o(1))\gamma
       \qquad(u\in\R,\ s\ge\theta^{1/4}).
 \end{gathered}
 \tag{F4}\label{flatselectineq}
\]
The estimate is uniform over both families and cubes.
The set $G_*$ meets every subinterval of $(0,1)$ of
length $\theta$, and $|X_*|/|G_*|\to1$.
\end{flatlemma}
\begin{proof}
Start with a very late first-family row $A$ and an interval
$I\subset(0,1)$ of length $\theta$ about $1/2$. Put
$P_0=X_A\cap I$ and $\gamma_0=2|P_0|/|G_A|$.
By interval balance choose $A$ with
$\gamma_0=(2+o(1))\theta$. For all first-family placements
of scale $s\ge\theta^{3/4}$ the ratio on the left of
\eqref{flatselectineq} with $P_0$ is at most
$(1+o(1))\gamma_0$. Indeed for the same row with
$s\ge1-\theta$ use $|P_0|$ directly. In every other case
\eqref{flataffine} with $\epsilon=\theta$ gives
$O((1+\theta^{-3/4})|X_A|)=o(\theta)$.
The interval prototype also satisfies this last bound
directly.

Consider second-family placements with $t\ge\sqrt\theta$.
If none satisfies
\[
       \frac{|P_0\cap(u+tG_B)|}{t|G_B|}>\gamma_0 ,
       \tag{F5}\label{flatcompetitor}
\]
take $*=A$, $P=P_0$. Otherwise fix one satisfying
\eqref{flatcompetitor}. Its index $B$ can be forced as
late as needed, uniformly in the choice, since
\[
              |G_B|<\frac{|G_A|}{2t}
                       \le\frac{|G_A|}{2\sqrt\theta}.
\]
More explicitly, first choose the lower stage for $B$ so
that $|G_B|\le\theta^4$, the relative column mass is below
$\theta^2$, the normalized interval discrepancy for $G_B$
is below $\theta^2$, the mesh and separation conditions
above hold, and $|X_B|/|G_B|\ge1-\theta^2$. These are
eventual conditions by Theorems~\ref{smallimage}
and~\ref{cutoffimage}. Choose $A$ late enough to meet the
corresponding conditions and exclude all earlier $B$ by
the displayed bound. Interval discrepancy on the pullback
of $I$ gives $\gamma_0<\theta/t+\theta^2$, so $t<1$
for small $\theta$.

Now take $*=B$ and
\[
                 P=X_B\cap (P_0-u)/t .
\]
Its length $\gamma |G_B|$ satisfies
$\gamma\ge\gamma_0-\theta^2$ and
$\gamma\le\theta/t+\theta^2=o(1)$. Its containing interval
has length at most $\sqrt\theta$. The second-family upper
bound follows from \eqref{flataffine} for $X_B$.
Indeed for a different row or a scale below $1-\theta$,
the resulting error is $O((1+\theta^{-1/4})|X_B|)=o(\theta)$.
For the same row at scale at least $1-\theta$, the ratio is
at most $\gamma/(1-\theta)$ directly. For any first-family competitor of scale $s\ge\theta^{1/4}$,
transform back by $u+t x$. For an arbitrary translation $v$,
\[
 \frac{|P\cap(v+sG_j)|}{e_j s|G_j|}
 \le \frac{|P_0\cap(u+tv+tsG_j)|}{e_j ts|G_j|}
 \le (1+o(1))\gamma_0\le (1+o(1))\gamma .
\]
Here $ts\ge\theta^{3/4}$, $u+tP\subset P_0$, and
$\gamma_0\le\gamma+\theta^2$ with $\gamma\ge\theta$.
The same argument works for cubes. This intersection step
uses no estimate involving masks from different families.
The mesh assertion follows by taking the preceding grids
sufficiently fine in each choice.
\end{proof}

\paragraph{A deformation on one sheet.}
We give quantitative details before assembling the map.
At step $n\ge3$ take $\theta=2^{-8n}$ in
Lemma~\ref{flatselect}, write $\delta_n=\theta^{1/4}$,
and let $d\in[0,1-1/n]$ be the desired fraction.
All errors below are uniform in $d$. Set
\[
                  L=\frac{d}{(1-d)\gamma}\le n/\theta .
\]
Choose $0\le w\le1$ smooth with compact support in $P$
and $\int w\ge(1-1/n)|P|$. Let $I_*$ be an interval of
length $3\sqrt\theta$ containing $P$ and meeting $[0,1]$.
Use a nonnegative smooth probability bump $\phi$ supported
there with $\|\phi\|_\infty\le C/\sqrt\theta$. Define
\[
       H(t)=t+L\int_{-\infty}^{t}
          \left(w(u)-\phi(u)\int_{\R}w\right)\,du .
       \tag{F6}\label{flatdeform}
\]
This is the identity off $I_*$ and maps $I_*$ onto itself.
Indeed $L\|\phi\|_\infty\int w\le C n|G_*|/\sqrt\theta=o(1)$,
so $H'\ge1-o(1)\ge1/2$ after omitting finitely many steps.

For a projected row $S\subset u+sG_j$ in the units of
\eqref{flatdeform}, $|S|\ge e_j s|G_j|$. Put
$B_S=L\int_S w$. Then
\[
 |H(S)|\ge (1-o(1))|S|+B_S,\qquad
 B_S\le (1+o(1))\frac{d}{1-d}|S|
                         \quad(s\ge\delta_n)
 \tag{F7}\label{flatfraction}
\]
by \eqref{flatselectineq}. The extra length $B_S$ is
entirely inside the test interval $I_*$. The same estimates
hold after moving the whole configuration by a common
translation and positive dilation. Conversely, at the
designated placement one can reach every observer of
$H(G_*)$ with test fraction at least $d-o(1)$ on $I_*$.
For a second-family row use the full parent. For a
first-family row retain a full-height strip over a subset
of $X_*$ containing the support of $w$, of length
$(1/2+o(1))|G_*|$ strictly greater than $|G_*|/2$.
This is possible since $|P|=o(|G_*|)$ and
$|X_*|\sim |G_*|$. Use finitely many rational intervals
inside the ordinary cell interiors by compact approximation.
Add strips of arbitrarily small total width at the chosen
observer abscissa and the two extreme abscissae, intersecting
with the parent. They restore its diameter and respect all
column bounds. Indeed make the total added width smaller
than $|G_*|/n$ and than every positive column allowance.
The ordinary core itself creates no charge because the
assigned columns exclude the ordinary part.
For this choice $|S|=(1+o(1))e_*|G_*|$,
$B_S=L\int w$, and the fraction is at least
$B_S/(|S|+B_S)\ge d-o(1)$. The errors in fractions are
uniform even as $d$ approaches one, since multiplying
nonnegative odds by $1+o(1)$ changes the corresponding
fraction by $o(1)$ uniformly.

\paragraph{Realization for a prescribed flat set.}
We complete the proof of Theorem~\ref{flatspectrum}.
We may assume $Z=(0,1)$, $U\ne\varnothing$ and, reflecting
the target if necessary, $\sup U=1$. Hence $J=(a,1)$ with
$a=\inf U$. There are two independent choices in the construction.
Formula \eqref{flatdeform} sets the fraction of an image
captured by a short interval. The width of the inverse
branch determines whether an observer can reach that
interval with shrinking sources. We therefore use two
groups of increasing branches. One has unit scale. In the
other the same short target distance costs at least one
unit in the source for almost every observer at late steps.
The second group can increase $q$ without increasing $p$.
A third group of branches ensures that the flat set is
exactly $T$. The separation of the branches will rule out
unintended rows using several branches at once.

\emph{Locations and scales.}
Extend the desired $p,q$ measurably to $J$ by zero off $T$.
Take continuous functions $p_n,q_n$ on $[0,1]$ with values
in $[0,1-1/n]$ converging to these extensions almost
everywhere in $J$. For instance use summably accurate $L^1$
approximations before clipping. Choose $M_n\to\infty$ so
large that
\[
                  (n/\theta) M_n^{-\sigma}\longrightarrow0
\]
with $\sigma$ as in \eqref{flatfrost}. Use a dyadic grid of
length $h_n\downarrow0$ so fine that $M_n h_n\to0$ and both
functions oscillate by at most $1/n$ over distances below
$10M_n h_n$. Retain the finitely many grid cells $C$ whose
closures lie in $J$. Every compact subinterval of $J$ is
eventually covered up to endpoints.

In each $C$ put a copy of the unit pattern of
\eqref{flatdeform} on the middle third, at scale $h_n/3$.
For clarity, if the middle third begins at $u$, write
$R(t)=u+(h_n/3)(t+\xi)$, where $|\xi|<\theta$.
Use the change $R\circ H\circ R^{-1}$ on its own sheet.
Choose finitely many shifts $\xi$ so that the sets
$R(G_*)$ cover the closed middle half of that third.
Indeed $G_*$ comes within $\theta$ of every point of
$[1/4,3/4]$, and the translated open sets have a finite
subcover. Use one group of sheets with $d=p_n(c_C)$ and
a second group with $d=q_n(c_C)$, where $c_C$ is the cell
centre. The same $P$ and the same containing interval
$I_*$ are used throughout the step. In the affine coordinate of a changed
sheet the projected set before the change is $R(S)$ and its
image after the change is $R(H(S))$. The shifted intervals
$R(I_*)$ in each cell lie in a common interval of length
at most $3\sqrt\theta\,h_n$ inside $C$. Denote the union
of these common intervals over $C$ by $E_n$. Write $D_n$
for their enlargement by $2\delta_n h_n$ on each side.
Then
\[
                  \sum_n |E_n|+\sum_n |D_n|<\infty .
        \tag{F8}\label{flatcollars}
\]
Outside $D_n$ the changes fix the observer. A projected row
through such an observer that meets a changed interval has
scale at least $\delta_n$ in pattern units, since these
two points are at distance at least $2\delta_n h_n$ and
one pattern unit has length $h_n/3$. We use these
changes on increasing sheets only.

\emph{The smooth map.}
Here are details ensuring that the sheets can be used
independently even with no bound on source diameter.
Choose alternating increasing and decreasing passages along
the $x$-axis between successive low and high values in $U$.
The low values tend to $a$ from above and the high values
tend to $1$ from below. They may be chosen monotone in
their respective sequences. Start with an increasing tail
from $0$ at $-\infty$ to the first high value. Thus the
central affine portions of the later passages exhaust $J$,
in the sense that they contain every compact subinterval
eventually. Number the bounded passages by $i\ge1$.

On passage $i$ the undeformed coordinate in its central
part is
\[
             t=t_i(x)=t_{i,0}\ \pm\ (x-x_i)/W_i,\qquad W_i\ge1 ,
\]
where $t_{i,0}$ is the midpoint of its target interval.
Outside small collars of the two ends use exactly this
coordinate. To join to constant plateaux at the ends,
smoothly flatten within intervals of target values compactly
contained in $U$, of lengths tending to zero. For example
near a low end $l$ replace $t$ by
$l+(t-l)\chi((t-l)/\epsilon_i)$, where $\chi$ increases
smoothly and strictly from zero to one between $1/4$ and $3/4$ and is
constant outside that range. At a high end use the reflected
formula. Take $\epsilon_i$ small enough on both sides.
Extend constantly to the adjoining plateaux. On the initial
tail one can start with any increasing diffeomorphism from
a half-line up to the first high value, flattening only
near that high end. On each plateau and each region where
the horizontal derivative can vanish, add a small positive
smooth coefficient times $\tanh y_1$. Use the same constant
coefficient across each plateau and its two flat joins and
cut it off smoothly inside the end collars. Its support
and size are chosen so that all affected values remain in
the same component of $U$, with amplitudes tending to zero.
Keep the coefficient positive on the constant part and into
the region where the horizontal derivative has become nonzero. Thus wherever this term is
active the transverse derivative is positive. Elsewhere
in the join the original horizontal derivative is nonzero.

Assign the changes of the two groups to distinct increasing
passages, one change per passage. Use $W_i=1$ for the first
group, and choose $W_i$ so large for the second that
$W_i\delta_n h_n\ge n$. On the appropriate central portion
replace $t$ by $R\circ H\circ R^{-1}(t)$. This uses only
the first coordinate and has positive derivative. To ensure
that the nonflat values are exactly $U$, also assign
separate passages to a countable collection of smooth
nonnegative bumps $\psi_i$ supported compactly in single
components of $U$, whose positive sets cover $U$. On each
such passage use
\[
                         t+\psi_i(t)\tanh y_1
\]
on the central portion. Keep $|\psi_i'|\le1/2$, and the
amplitude below half the distance to the ends of the
component. For these passages choose $W_i$ so large that
the distance of $\operatorname{supp}\psi_i$ from $T$ is
greater than $2/W_i$, with the empty-set distance taken as
infinite. All tasks can be assigned in order, waiting for
the required compact support to lie in the central portion
and leaving unused passages unchanged. For a changed sheet
require the full $R([0,1]\cup\overline{I_*})$ to be inside
that portion, including the extreme abscissae. There are only
finitely many changes for each fixed $n$. On each bounded passage choose the width after assigning
its task and before choosing the gaps in the source.

The resulting map is smooth and has full rank everywhere.
The modifications near the ends and on the bump passages
stay within $U$ wherever they depend on $y$. Every value
in $U$ is attained at a point with nonzero transverse
derivative, by taking $y_1=0$ in a suitable bump. At
$y_1=0$ the passages still traverse their full value
intervals. Together with the initial tail they give range
$(0,1)$. Thus the flat set is exactly $T$.

\emph{Separation in the source.}
Make the plateaux sufficiently long that the gap preceding
the $i$th bounded passage exceeds
$2^i(1+\max_{j\le i}W_j)$, increasing it further if needed.
The variable portion of a bounded passage occupies length
at most $2W_i$ in the source. We claim that for a flat
value $v\in J$ accumulated by $T$ on both sides, any sequence
of images shrinking through $v$ eventually uses only one
passage per row. Here a passage is used if the abscissa
projection of the row meets it. This assertion does not
require the source to shrink.

Indeed choose windows with flat endpoints shrinking to $v$.
By \eqref{flatbarrier}, all projected abscissae of a
sufficiently late row must satisfy $f(x)$ in the corresponding
window. Plateaux and end collars are avoided, since their
values tend to $a$ or $1$ and the finitely many earlier
collars have compact ranges in $U$. In the initial tail the
eligible abscissae lie in a bounded interval depending on
$v$. If the last passage used is $i\to\infty$ and two or
more are used, the source scale $s$ is at least the intervening
gap. In normalized coordinates the projection lies in at
most $i+1$ intervals of length at most $C_v 2^{-i}$.
By \eqref{flatfrost} this can carry at most a fraction
$C'_v(i+1)2^{-i\sigma}$ of the parent, contradicting the
required half. If the indices remain bounded, the eligible
parts on each of finitely many passages shrink to isolated
roots of $f=v$. The same estimate rules out a scale bounded
below, hence also the use of two passages.

On a single late passage, $f$ in the central coordinate has
derivative at least $1/2$ in absolute value with respect
to $t$. Thus \eqref{flatfrost} in a bracketing window of
length $h$ forces $s/W_i\le C h$. In particular all the
projected abscissae, including the observer, are in a
shrinking interval in that coordinate. For a fixed earlier
passage the analogous conclusion follows by the local
inverse. These observations justify use of the affine
coordinates above despite the large intervening plateaux.
They also show that the enclosing abscissa interval stays
in the central portion on late passages at a fixed $v\in J$.

\emph{Upper bounds.}
Fix a measurable test $E$. We check the bounds off $E$ at
almost every flat value $v\in J$. Discard endpoints of gaps,
the null exceptions to convergence of $p_n,q_n$, and the
limsup of $D_n$. On the horizontal projection family and
its reflection, use indicator differentiation at $v$ for $E$
and for the countably many sets $E\cup\bigcup_{n\ge N}E_n$
whenever $v$ is outside the set. This last requirement
holds for large $N$ by \eqref{flatcollars}. At each such $v$
fix one $N=N(v)$ before taking the limit along rows.
Only countably many tail tests are involved. Each fixed
passage contributes zero exterior density almost everywhere
on the relevant flat values. In fact near the root the
fixed passage is horizontal, including on a bump passage
because its bump has compact support disjoint from $T$.
Use the local diffeomorphism argument of
Lemma~\ref{flatboundary} on a countable cover.

It remains to consider sequences escaping to late passages.
For the simultaneous rule a bump passage cannot reach its
bump from $v$ once $s<1$, by the distance condition on
$W_i$. Likewise a second-group passage cannot reach the
changed interval from $v\notin D_n$, since this would
require $s\ge W_i\delta_n h_n$. For the image-only upper
bound we need consider only $v\in\operatorname{int}T$,
where a small bracketing window excludes all bumps.
Unchanged affine portions contribute zero under either
rule by horizontal differentiation.

On a remaining changed passage write $S$ for the projected
row in pattern units as in \eqref{flatfraction}. Before
applying $H$ the row $R(S)$ contains $v$ and shrinks to it.
In the integral computing the test length after the change,
the part from the baseline derivative one, divided by $|S|$,
is $o(1)$. Indeed the preimage of $E$ in the unmodified
target coordinate is contained in $E\cup E_n$, and the
preceding differentiation assertion applies with a fixed
sufficiently late tail. The subtracted term in
\eqref{flatdeform} is nonpositive. Thus the fraction is at most
\[
             \frac{o(1)|S|+B_S}{(1-o(1))|S|+B_S}.
\]
When $s/W_i>M_n h_n$, \eqref{flatfrost} gives
$B_S/|S|\le C(n/\theta)M_n^{-\sigma}=o(1)$, since $w$
is supported inside one pattern interval of bounded length.
Otherwise, if the change is met, $v$ is within
$10M_n h_n$ of $c_C$ and the pattern scale is at least
$\delta_n$. Equation \eqref{flatfraction} bounds the fraction
by $d+o(1)$, and $d$ differs from the appropriate value
$p_n(v)$ or $q_n(v)$ by at most $1/n$. This proves the
upper bounds $p$ and $q$ since $p\le q$. To pass from
bounds for each test to bounds on the sharp profiles,
use the attaining sets of Theorem~\ref{localclass} with
measures tending to zero.

\emph{Attaining the bounds.}
In each retained cell a fixed positive fraction, the middle
half of its middle third less $D_n$, is reached by the
designated placements of both groups at the stated test
fractions on $E_n$. More precisely the covered length is at least
$h_n/6-O(\delta_n h_n)$ per cell. Take $v$ in the remaining part.
For some shift $v\in R(G_*)$, and all shifts fix $v$ under
the corresponding change since $v\notin D_n$. The
construction following \eqref{flatfraction} supplies the
row in the assigned passage. Its image diameter is
$O(h_n)$, and in the first group its source diameter is
also $O_D(h_n)$. The limsup of these covered sets has full
measure in $J$. Indeed each fixed dyadic interval compactly
contained in $J$ has a fixed positive covered fraction at
every sufficiently late step. The limsup in that interval
has at least this fraction by continuity of measure on
decreasing tail unions. Its complement therefore has no
dyadic density point in $J$.

For any tail test $\bigcup_{n\ge N}E_n$, on this full
limsup the two lower fractions tend along the successful
subsequence to at least $p(v)$ and $q(v)$, respectively,
at almost every flat $v\in J$. The second group needs
only shrinking images. The tail costs tend to zero by
\eqref{flatcollars}, so the sharp profiles dominate the
prescribed functions almost everywhere. Outside $J$ the
conclusion follows from finite multiplicity, apart from
the irrelevant endpoint. This proves
Theorem~\ref{flatspectrum}. \hfill$\square$

\begin{imagecorollary}[Analytic rigidity]\label{flatanalytic}
Let $F$ be a $C^1$ scalar submersion such that
$x\mapsto F(x,y)$ is real analytic on $\R$ for every fixed
$y$. Then either $T$ is discrete in $Z$ or $T=Z$ and both
exterior profiles vanish almost everywhere. In particular the nontrivial prescriptions on
a flat set of positive measure require more freedom than
real analyticity allows.
\end{imagecorollary}
\begin{proof}
If distinct flat values tend to $v\in Z$, then $v\in T$.
At a root of $f=v$, invert $f$ locally to obtain abscissae
$x_j$ tending to this root over the distinct flat values.
For each fixed $y$, the analytic function
$x\mapsto F(x,y)-f(x)$ vanishes at every $x_j$ by
\eqref{flatbarrier}. It vanishes identically by the
one-dimensional identity theorem. Now apply the horizontal
case of Theorem~\ref{constantspectrum}.
\end{proof}

\section{Nonconstant profiles when every fibre is nonflat}

The two shrinking rules can differ even when every level is a
graph and the transverse derivative is strictly positive. The
next result describes the range of the profiles as the map varies.

\begin{nextimage}[The two profiles on nonflat fibres]\label{nonflatpair}
Keep either basis of Theorem~\ref{cutimages} in dimension
$D\ge2$. On the nonflat values of any $C^1$ scalar submersion
on $\R^D$ one has, almost everywhere,
\[
 (p,q)\in\mathcal P:=\{(0,0),(0,1)\}
       \ \cup\ \{(a,b):2/3\le a\le b\le1\}.
 \tag{N1}\label{pairspectrum}
\]
Conversely, on any open interval $Z$, every measurable
$\mathcal P$-valued pair is realized almost everywhere by a
single smooth surjection $F:\R^D\to Z$ for both bases.
It may be chosen to depend only on $x,y_1$, with
$F_x,F_{y_1}>0$ everywhere. In particular $U=Z$ and every
fibre is connected. One may arrange $r(v)>0$ almost everywhere
on $\{p=0\}$ and $r(v)=0$ almost everywhere on $\{p>0\}$.
\end{nextimage}

For example, in $Z=(0,1)$ one may take $(0,0)$ on the
first third, $(0,1)$ on the second, and
\[
       p(v)=v,\qquad q(v)=(1+v)/2
\]
on the last. In the second third a small test can occupy
almost the entire image repeatedly. The sources of these
images must stay away from zero diameter at almost every
such observer outside the test.

\begin{proof}
Necessity follows from Proposition~\ref{fibrepaths},
Theorem~\ref{localdichotomy} and $p\le q$. In particular,
if $p=0$ the second coordinate is binary. In the presence
of even one entirely flat fibre the first two alternatives
are excluded almost everywhere on $U$.

For sufficiency work on $Z=\R$ by
Proposition~\ref{escapethreshold}, using increasing changes
of variable. Denote the prescribed pair by $p_0,q_0$.
Write $y=y_1$ and suppress the unused variables. We construct
$F$ by solving $x=X(y,v)$ for $v$. Each small part of the
target has copies at many different heights $y$. A part of
a level with $-X_y$ very small allows the private and common
masks to produce fractional densities. A factor $W$
multiplying target distances in the inverse coordinate
determines how small a source can produce a given effect.
The changes between prescribed regions require care since a
rapid change of slope can itself give density one.

\paragraph{Assignment of intervals.}
At step $n\ge3$ divide $[-n,n]$ into finitely many dyadic
intervals $I$ of length $h_n\le2^{-n}$. Assign one pair of
constant labels per interval, approximating $p_0,q_0$.
Almost everywhere the labels converge and eventually have
the correct types $0$, $1$ or $[2/3,1)$ for each coordinate.
Indeed first round both coordinates down on the same finite
grid of $[2/3,1]$ of mesh at most $1/n$, retaining $0$ and
$1$ exactly. Approximate the resulting finite partition
by a dyadic one with misclassified length below $2^{-n}$,
using dyadic differentiation. Put
$\epsilon_n=2^{-n-6}$, $m_n=\epsilon_n h_n$. Exclude the
limsup of the $4m_n$-neighbourhoods of the interval endpoints,
a null set since their total length at step $n$ is
$O(n\epsilon_n)$. Call the remaining points with the required
label convergence and eventual types good values. For each
interval choose a smooth cutoff $B$ supported in its interior,
between zero and one, equal to one at distance at least
$2m_n$ from its ends inside it, with $|B'|\le C_0/m_n$.

For each positive first label assign a finite group of
disjoint horizontal strips at different heights. Use another
group for the positive second label. A zero label requires
no strip. The strips are in order of steps, with no finite
accumulation. In groups for the first label put $W=1$.
In groups for the second label choose the constant $W\ge1$
as large as required after the normalized data have been fixed.

\paragraph{A smooth change of slope.}
For a fractional label choose $\nu=2\rho_N$ as in
Theorem~\ref{smallimage}, using a first-family stage $N$
as large as necessary. There is a smooth function $C$
supported in $(-1,1)$ for which
\[
 b=1-C',\quad \nu\le b\le2,\quad
 b=\nu\ \text{near }0,\quad
 \avg_L |b-b_L|\le \nu/n^2
 \tag{N2}\label{meanpulse}
\]
on every interval $L$, where $b_L=\avg_L b$. In addition
$\int|b-1|\le\nu/n^2$. Take a smooth $0\le\phi\le1$,
supported in $(-1,1)$ and equal to one on $[-1/2,1/2]$.
Form
\[
 P(t)=\frac{1-\nu}{K}\sum_{k=1}^K\phi(2^{k+2}t).
\]
On $L$ the terms with $2^{k+2}|L|\le1$ have total
oscillation $O(1/K)$ after weighting, by the geometric
sum of the derivative bounds. The other terms have total
average $O(1/K)$ by their support lengths. Also
$\int P=O(1/K)$. Put $C'=P-(\int P)\phi_0$ for a fixed
smooth probability bump in $(1/2,3/4)$, and integrate from
$-\infty$. Choosing $K$ sufficiently large proves
\eqref{meanpulse} and the integral bound. For a label one
use $C=0$, $b=1$. In both cases take a fixed smooth cutoff
$0\le\eta\le1$ supported in $(-3,3)$ and equal to one on
$[-2,2]$.

\paragraph{The inverse coordinate.}
On the constant-width part of strip $j$ choose a centre
$y_j$ and put $Y=(y-y_j)/W$. Let $\ell>0$ be small compared
with $m_n$, and let $H$ be an increasing smooth diffeomorphism
of the line, to be specified below. With $K_0=H^{-1}$ put,
for $|v|\le 2n$,
\[
 X(y,v)=Wv-y+WB(v)\left\{
            \ell C(Y/\ell)+\eta(Y/\ell)(K_0(v)-v)\right\}.
 \tag{N3}\label{stripmap}
\]
Choose $\ell/m_n\le 1/n$ and $\|K_0-\mathrm{id}\|_\infty/\ell$
sufficiently small. Specifically, require
\[
 \begin{split}
 \|B'\|_\infty(\ell\|C\|_\infty+
             \|K_0-\mathrm{id}\|_\infty)
     &<\tfrac14\min(1,\inf K_0'),\\
 \|\eta'\|_\infty\|K_0-\mathrm{id}\|_\infty/\ell
     &<1/4 .
 \end{split}
\]
All first derivative bounds for $H$ and $K_0$ will be fixed
before choosing $\ell$, and the period of $H-\mathrm{id}$
can then be taken arbitrarily small. Thus $X_v>0$, since
apart from the term with $B'$ its normalized derivative
is a convex combination of $1$ and $K_0'$. On the support
of $C'$ one has $-X_y=1-B(v)C'$, and off it
$3/4\le-X_y\le5/4$.

For completeness extend the base term $Wv-y$ to
\[
       v+(W(y)-1)\varphi_n(v)-y .
\]
Here $\varphi_n$ is smooth and nondecreasing, equals $v$
on $[-2n,2n]$ and is bounded by $2n+1$ in absolute value.
The added term in \eqref{stripmap} is already zero off $I$.
Keep $W$ constant for $|Y|\le 5$ and join it smoothly to
one on either side with $|W'|\le1/(4(2n+1))$. Leave a gap
at width one before the next excursion. Take $\ell<1/10$.
All joins have $X_v\ge1$ and $-X_y\ge3/4$. Elsewhere use
$X=v-y$. This defines a smooth function with $X(y,\cdot)$
onto and increasing for each $y$. Its inverse $F$ has
$F_x=1/X_v>0$, $F_y=-X_y/X_v>0$. In these coordinates
$R=-X_y$. At a good value with $p_0=0$, all sufficiently
late fractional strips have $B(v)=0$. The finitely many
earlier ones have strictly positive lower slope bounds.
At a good value with a fractional label recurring at
arbitrarily late steps we have $r(v)=0$ by
\eqref{meanpulse}, taking $N\to\infty$. In each interval
with first label one include one extra first-label strip
with the slope \eqref{meanpulse} and $H=\mathrm{id}$.
Assign it the data of a fractional strip with $d=2/3$,
including the stage and length choices below.
This gives $r=0$ on almost every remaining value of
$\{p_0>0\}$. No lower test is needed there from this
extra strip. These assertions about $r$ use the good-value
condition. In the middle of a recurring fractional strip,
$B(v)=1$ and $-X_y(y_j,v)=\nu$. Outside the support of
$B$ the change of slope is absent. At a zero first label
the second label can only be zero or one, and the strips
for label one have $-X_y\ge3/4$.

\paragraph{Strips giving density one.}
Use one strip for each label one. Take $H$ repeating by
translation with period $r_j$, fixing its period endpoints
and carrying the initial $9/10$ of each period to length
at most $\zeta_n r_j$, with $\zeta_n=2^{-n}$. One may
integrate a positive periodic derivative equal to $\zeta_n$
except for a smooth nonnegative bump in the last tenth
restoring mean one. Take $r_j$ arbitrarily small compared
with $\ell$ and $m_n$, and use only whole periods inside
$\{B=1\}\cap I$.

Where $\eta=B=1$, $C=0$, the direct formula is
$F=H((x+y)/W)$. Take a first-family parent with
$|X_i|>3|G_i|/4$. Write $a_i=\inf G_i$,
$\Delta_i=\diam G_i$. At scale $s=Wr_j/(1+\Delta_i)$
place its parameter $(x+y)/W$ over a full period, with
$Y$ in the central interval. Its normalized position in
that period is
\[
              (x'-a_i+y')/(1+\Delta_i),
       \qquad (x',y')\in G_i\times(0,1).
\]
The ordinary core with $0<y'<3/4$ has volume greater than
half the parent and lies below $7/8$. At each normalized
position in $(9/10,1)$ there is a full-parent point, by
taking $x'$ sufficiently close to $\sup G_i$. Use rational
interior approximation of the core and tiny boxes at this
point and the extreme corners as in Theorem~\ref{spikemap}.
The core has positive image length. Make the added images
of total length below $1/n$ times that length while keeping
all column slacks. Use the image of the initial nine tenths as the test.
For every observer in the image of the last tenth, the
corresponding variant has test fraction at least $1-1/n$.
The variant may depend on the observer. The reached part
has relative length at least $1-\zeta_n$. The unused ends near the boundaries of $I$
cost $O(m_n+r_j)$ per interval. All image diameters are
at most $r_j$.

In second-label strips of this type take $W$ so large that
on any source cube of side at most one meeting the change
in the central part, $X_v$ along the inverse graph varies
by a factor at most $1+1/n$ on the relevant bounded target
range. Indeed in coordinates $((x+y_j)/W,Y)$ the derivative
$X_v/W$ on the graph is smooth, bounded above and away
from zero, with bounded first derivatives for the fixed
data. For this estimate extend the normalized formula with
base term $v-Y$ to all $v$. It agrees with the actual
formula on $|v|\le2n$, and the physical derivatives of its
logarithm are divided by $W$. The bound is uniform over the central part with the
extended base formula. On each fixed bounded target
interval the extension agrees with the original for all
late steps. In applying it to a whole cube we first use
the localization following \eqref{localwidth}. Since
$3/4\le-X_y\le5/4$ on these strips, a vertical section
retaining at least half its length then gives image length
comparable to the entire hull for shrinking sources. This
is the reason the second group can give $(0,1)$.

\paragraph{Strips for a fractional label.}
For a label $d\in[2/3,1)$ put
\[
           M=\frac{2d-1}{1-d},\qquad
           d=\frac{1+M}{2+M}.
\]
Use the periodic changes $H=H_j$ of
Theorem~\ref{continuumimage}, with $H_j=\mathrm{id}$ if
$M=1$. Use $L_N$ strips for the label, where the integer
$L_N\ge4$ satisfies $L_N\nu\ge n$ and is large enough
that the mean $\overline D_N$ there is at most two.
The periods $P_j=L_N r_j$ may differ among the strips.
We use the bounds
\[
 \begin{gathered}
  1/2\le H_j'\le M,\quad
  \sup H_j'/\inf H_j'\le M,\quad
  \|H_j-\mathrm{id}\|_\infty\le C_M r_j,\qquad
  \|H_j''\|_\infty\le B_j/r_j,\\
  \operatorname{Var}_{[a,a+P_j]} H_j'\le C_M,\qquad
  \int_a^{a+P_j}|H_j'-1|\le C_M r_j .
 \end{gathered}
\]
Here $B_j\ge1$ and the bounds are independent of phase.
Take $N\ge n$ large for the finitely many labels at step $n$,
before fixing the lengths. Choose $r_j$ so small that the
vertical interval of length $r_j$ about $Y=0$ lies where
$b(Y/\ell)=\nu$ and $\eta=1$. There the direct formula on
the prescribed target interior is
\[
              F=H_j((x+y)/W-\ell C(Y/\ell)).
\]
On a source of scale $Wr_j$ the inner expression therefore
has the exact form $\sigma_j+r_j(x'+\nu y')$ for any chosen
phase $\sigma_j$, by horizontal translation. Indeed its
derivatives in $x,y$ are $1/W,\nu/W$ respectively there.
Keep only periods whose entire output lies in the region
where $B=1$. The inverse equation then verifies the formula
on the whole placed parent.

Use the full-section variants of Theorem~\ref{smallimage}
there. As in the lower bound of Theorem~\ref{continuumimage},
one period gives a common test of length $O_M(r_j/N)$,
success at fraction at least $d-1/n$ and reached length
at least $c r_j$ with an absolute $c>0$. Indeed the weight
on $[0,1]$ is $(1+(M-1)\psi_N)/\overline D_N$,
with limiting integrals $(1+M)/2$ on the unit interval
and $1/2$ on the left half for fixed $M$. By interval discrepancy, after division by $r_j(3/2)^{-m_*}$
with $m_*$ the common depth, the common length tends to
$(1+M)/2$ and the additional length is at most $1/2+o(1)$.
Dividing the common length by the sum gives the claimed fraction.
The reached length follows from $H_j'\ge1/2$. These estimates
hold for all the labels by increasing $N$, since the list at
each step is finite. The test is the transformed common
part. No strict adjustment at the limiting fraction is needed.

Choose periods below $m_n/10$, and retain copies wholly
in the interior where $B=1$. On the middle half of $I$
varying the phase translates the entire periodic pattern.
Each point there is reached with probability at least
$c/L_N$ for a uniform phase over one period. Select the
phases successively to cover at least this fraction of
the still uncovered part of the middle half each time.
Thus a fixed positive fraction of $I$ is reached.
There are at most $|I|/(L_N r_j)$ whole periods per strip,
so the test lengths are at most $C_M|I|/(NL_N)$ per strip
and $C_M|I|/N$ in total.
Take $N$ so large that this is at most $2^{-n}|I|$
for all the labels. The individual images have length
$O_M(r_j)$, which we require to be less than $h_n$.
In the second-label strips take $W$ sufficiently large that
\[
                  W\nu r_j/B_j\ge n .
 \tag{N4}\label{slowwidth}
\]
This will remove the extra distortion for shrinking sources.

\paragraph{An auxiliary family of comparison intervals and sets.}
Here is the one additional restriction on the lengths.
Index all fractional strips in order. For each retain the
finite list of parents from both families whose pre-stage
mesh is at least $\nu$. On the entire line include the sets
\[
 H_j(a+tG_i),\qquad a\in\R,\qquad
       \nu r_j/B_j\le t\le r_j/\nu
 \tag{N5}\label{nonflatbands}
\]
for that list. The union over the strips with $M\le m$
has a finite halo at every level for each integer $m$.
To arrange this use the dyadic argument for \eqref{bands}.
For clarity, choose a dyadic coarse length above $M r_j/\nu$
and a fine length so small that replacing a function
$0\le h\le1$ by its fine conditional expectation changes
every average in \eqref{nonflatbands} by at most $1/j$.
There are only finitely many component counts and a positive
lower length bound per strip. All choices are uniform in phase.
At a given step first fix $N,L_N$ for the finite list of
labels, then $\ell$ and the successively smaller $r_j$.
After the phase choices take $W$ large enough, and finally
choose the strip locations. Decreasing $r_j$ preserves the
bounds that precede the choice of phase.
Make the next coarse length smaller than the preceding fine
one by decreasing the next $r_j$. These are only upper
restrictions, made before choosing phases and widths.

For $h=\ind_A$ and fixed height $\lambda>0$, a successful
observer outside $\{M_{\rm int}h>\lambda/12\}$ sees coarse
averages at most $\lambda/4$ on its whole comparison set.
For $1/j<\lambda/4$ the difference of fine and coarse
expectations therefore has absolute value above $\lambda/4$
on at least fraction $\lambda/4$ of the set. Changing back
by $H_j$ and applying the horizontal halo estimate bounds
the reached length for that index by $C_{\lambda,m}$ times
the squared $L^2$ norm of the difference. Sum by orthogonality.
The remaining finite indices and the interval exceptional set
are controlled directly. This proves the assertion, also
including the undeformed horizontal parents.

\paragraph{Lower bounds almost everywhere.}
Combine all the designated tests at each step. Their
total lengths are summable, since they are $O(n2^{-n})$.
For either coordinate the reached sets cover a fixed
fraction of every interval with positive label, uniformly
for late steps. Their limsup has full measure on the set
where the corresponding prescribed function is positive.
Indeed in any fixed bounded dyadic interval the limsup has
measure at least the same fixed fraction of the measure
of that positive set, by eventual label agreement and
reverse Fatou. Apply dyadic differentiation to exclude a
positive-measure difference. The images shrink and in the
first group the sources shrink too. Using every tail union
of the tests and then letting its cost tend to zero proves
$p\ge p_0$, $q\ge q_0$ almost everywhere.

\paragraph{Localization for the upper bounds.}
Fix a measurable test $E$. Consider a good value $v\notin E$
of interval density zero for $E$, and any sequence of rows
through $v$ with shrinking images and test fractions bounded
away from zero. The ratio of image length to hull length
must tend to zero. Suppose we are checking a coordinate
whose prescribed value at $v$ is less than one. For $p$
require also that the source diameters tend to zero.

Write $s$ for the source scale. By the horizontal section
bound following Corollary~\ref{extdensity} there are two
abscissae on one section at height $y_0$ separated by at
least $\kappa s/2$. Since their values approach $v$,
\[
                     s/W(y_0)\longrightarrow0.
 \tag{N6}\label{localwidth}
\]
Indeed on a bounded range of heights this follows by
smoothness of $X$ on compact sets. At escaping heights,
on bounded target intervals, $(X+y)/W$ differs from the
identity by $O(\ell+\|K_0-\mathrm{id}\|_\infty)=o(1)$ in a
late strip and equals the identity in late joins and gaps.
The Lipschitz bound on $W$ now makes $W(y)/W(y_0)\to1$
uniformly over the enclosing cube. Also $W(y_0)=O(1+|y_0|)$, so when $|y_0|\to\infty$
the entire vertical span escapes. If the heights stay
bounded along a subsequence, its relevant $x,y$ coordinates
are bounded and $s\to0$. Positivity of $F_y$ and boundedness
of both derivatives on compact sets contradict the vanishing
ratio by a vertical section of length at least $s/2$ in
projection. Such a section exists by the retained volume
bound, also after integrating out the unused coordinates.

Consequently we may restrict attention to escaping heights.
If the vertical span misses every active region $|Y|<3\ell$,
the formula on a bounded target interval is $F=(x+y)/W(y)$.
Its values on the enclosing cube stay near $v$ by
\eqref{localwidth} and the bound on $W'$, so its vertical
derivative is comparable to $1/W(y_0)$ and its gradient is
$O(1/W(y_0))$. This again contradicts the vanishing ratio.
If the span meets an active region, it is contained in that
one constant-width portion by \eqref{localwidth}. Put
$t=s/W$. On the whole cube the values differ from $v$
by $O(t+\ell)$. To see this first vary $(x+y)/W$ from
its value at the observer and then use the uniform perturbation
bound in \eqref{stripmap}. In this argument one can solve
the normalized equation with base term $v-Y$ globally.
Its solution stays in $[-2n,2n]$ for late steps and so is the
actual solution.

If $t/\ell\to\infty$ along a subsequence, deleting the
active region from a retained vertical section leaves
normalized length at least $t/2-6\ell$. Its image has at
least this length by monotonicity and the unchanged slope
there. The hull is $O(t)$, a contradiction. Thus
$t=O(\ell)$. Since $\ell=o(m_n)$, goodness makes $B$
constant throughout the relevant target window, equal to
one for the interval assigned to $v$, zero for every
other interval. The latter case is affine and impossible.
This localization is uniform over all strips of the step.

For $q_0(v)<1$ neither label at $v$ eventually uses a
binary strip of value one. For $p_0(v)<1$ such a strip
can only be a second-label strip. Its bounded relative
derivative variation for $s\to0$ proved above excludes it.
This already settles both zero bounds, since an eventual
zero first label allows no fractional second label either.
For the remaining fractional strips, the distortion bounds
$M$ are eventually bounded by an integer $m=m(v)$.
Indeed at a good observer each recurring fractional type
has a limit in $[2/3,1)$, by eventual agreement of types.
The bound on $M$ need only hold along this observer's
late strips. The exceptional sets used below are taken for
all integer bounds simultaneously.
For $p_0(v)=1$ both upper bounds are automatic.

On these fractional strips $X_v/W$ is bounded above and
below by positive constants depending only on $m$, and
the hull is $O_m(t)$. If $t/\ell$ stays bounded below
along a subsequence, the integral bound following
\eqref{meanpulse} shows that $-X_y\ge1/2$ outside a
set of $Y$-length $o(t)$. The vertical half-section again
gives a contradiction. Hence $t/\ell\to0$. The span must meet
$|Y|\le\ell$, since elsewhere $-X_y\ge3/4$. It lies
entirely where $\eta=1$. In normalized source coordinates
the image is therefore
\[
  H_j(a+tB_*),\qquad
  B_*=\{x'+u(y'):(x',y',\ldots)\in V\},
  \quad u(0)=0,\quad
  u'(y')=b((Y_0+ty')/\ell),
 \tag{N7}\label{normalrows}
\]
where $V$ is the normalized source row and $Y_0$ is the
lower normalized height. Set $w=u(1)\ge\nu$.
In \eqref{meanpulse} the mean of $b$ on the rescaled
vertical interval equals $w$. Hence the set
$\{u'<(1-1/n)w\}$ has length at most
$(\nu/n^2)/(w/n)\le1/n$. Delete that set without
renormalizing the remaining measure. A vertical fibre
with at least half the unit length retained still has
length at least $1/2-1/n$ after deletion. Its image length
is at least $t(1-1/n)w(1/2-1/n)/2$ since $H_j'\ge1/2$.
The hull is $O_m(t)$, so $w\to0$. Likewise a horizontal
section of length at least $|G_i|/2$ has image length
at least $t|G_i|/4$, forcing the stages to tend to infinity.
Both sections exist by Fubini, also in the presence of
unused transverse coordinates.

\paragraph{Control of all placements.}
We detail the adaptation of \eqref{bandweight} to
\eqref{normalrows}. Set
$D'=\min(2^{p_*/2},w^{-1/2})$, where $p_*$ is the first
global mask step of the parent stage. Use the private depth
$k$ in the proof of \eqref{imprivate}, with preceding mesh
at least $D'w$, and put $a'= (3/2)^{-k}$. Write $U_f$ for the product of
the normalized finer private factors on $(0,1)$. Removing them
in reverse order in \eqref{imraw} gives, for every interval
$J\subset(0,1)$,
\[
 \left|\int_J(U_f-1)\right|
 \le \sum_{p\ge p_*}2^{-p}D'w
 \le 2^{1-p_*}D'w=o(w),
\]
since every removed factor has preceding mesh below $D'w$.
The empty product is one. After the deletion just made the
vertical law has density at most
$(1-1/n)^{-1}\ind_{[0,w]}/w$. Its convolution with the
fine product is at most $1+o(1)$, directly by that interval
discrepancy. Consequently the restricted ordinary probability
has image density at most $(1+o(1))/a'$ and mass at least
$1/2-o(1)$ in the inner coordinate. In particular $k=0$
is impossible by the vanishing ratio. The pre-stage mesh
is at least $D'w\ge\nu$, as required by \eqref{nonflatbands}.

Here is the pointwise version of the observer exclusion.
For every integer $m$ the auxiliary sets above differentiate
indicators by compact approximation. For positive rational
$\xi$ and integer $l\ge1$ apply this to the open sets
\[
          O_{\xi,l}=\{M_{\rm int}^{\,1/l}\ind_E>\xi\},
\]
where the superscript bounds interval length. Localize to
bounded intervals if necessary. Apart from one null set we
can do this for all $m,\xi,l$. For each $\xi$ choose $l$
so $v\notin O_{\xi,l}$ by interval differentiation.
Write the observer as $H_j(a+t(x_*+u_*))$ with
$0\le u_*\le w$. In the band \eqref{nonflatbands} compare
with $H_j(a+t(G_i+u_*))$. Outside it use the affine map
agreeing with $H_j$ at the observer parameter, tangent
for $t<\nu r_j/B_j$ and of slope one for $t>r_j/\nu$.
On $a+t[0,1+w]$ the respective errors are
$O(B_j t^2/r_j)$ and $O_m(r_j)$ by the second derivative
and displacement bounds. In their respective ranges both
are $O_m(t\nu)=O_m(tw)$. These
comparison sets shrink through $v$. Hence only $o(|G_i|)$
of their abscissae are marked by membership in $O_{\xi,l}$.

Put $A(x')=H_j'(a+tx')$, $T_*=\{x':H_j(a+tx')\in E\}$,
and let $O$ be the inner image of the ordinary part of $V$.
A coarse private cell $Q$ of depth $(k-1)_+$ containing
an unmarked ordinary point has its enlarged image and that
comparison point together in an interval of length
$O_m(t|Q|)$, since $|Q|\ge D'w$. With $l$ fixed this
length is eventually below $1/l$. Its test intersection
therefore costs at most $O_m(\xi t|Q|)$. The wholly marked
cells have total parameter length $o(a')$ by the balance
calculation in \eqref{imprivate}. Summing and letting
$\xi\downarrow0$ gives $\int_{O\cap T_*}A=o(a')$ and the
same bound on the test part of the entire ordinary enclosure.

The common and column enclosures in \eqref{imhit} and the
ordinary probability estimate now give
\[
 \begin{split}
 \int_{B_*\cap T_*} A&\le a'\left(\int_0^1 A+o(1)\right),\\
 \int_{B_*\setminus T_*} A&\ge a'\big(m(A)-o(1)\big),
 \end{split}
 \tag{N8}\label{nonflatweight}
\]
where $m(A)$ is the integral on the lower half in measure
of the weights on $[0,1]$. For precision, if $t\le P_j$,
$A$ has bounded variation on $[0,2]$ uniformly in this
subsequence. This justifies the common-mask estimate
against $A$ by interval discrepancy. For the second bound
take a median $c$ of $A$. Against the restricted ordinary
measure of mass at least $1/2-o(1)$, the integral of $A$
is at least
$c/2-\int_0^1(c-A)_+-o(1)=m(A)-o(1)$.
Indeed before restriction the ordinary distribution has
vanishing interval discrepancy from uniform length, since
$0\le u\le w\to0$. Use bounded variation for the negative
part and then the density bound $(1+o(1))/a'$ to return
to length. If $t>P_j$, the deviation of $A$ from one has
integral $O_m(1/L_N)$ on $[0,2]$. This is $o(a')$ because
$a'\ge(2/3)D'w\ge(2/3)D'\nu$ by the mesh estimate in
Theorem~\ref{continuumimage}. Apply the same estimates
with constant weight first. This proves \eqref{nonflatweight}
in both cases.

Finally $m(A)/\int_0^1 A\ge1/(1+M)$. The test fraction is
therefore at most $(1+M)/(2+M)+o(1)=d+o(1)$.
For the second-label strips under simultaneous shrinkage,
\eqref{slowwidth} gives $tB_j/r_j\le s\nu/n\to0$.
The weight then has oscillation $o(1)$, improving this bound
to $2/3+o(1)$. Thus a first-label strip respects both
prescriptions, and a fractional second-label strip respects
the first because it occurs there only when $p_0\ge2/3$.
Taking the almost-everywhere limits of the labels proves
the asserted bounds off each test. Minimality in
Theorem~\ref{localclass} completes the proof.
\end{proof}

\subsection{Prescribing flat and nonflat parts together}

Prescribing the flat set is an additional requirement.
Here is a case in which there is no further interaction
between the two parts beyond the necessary bounds.

\begin{nextimage}[Joint prescription up to an end of the range]\label{jointpair}
Let $\varnothing\ne T\subset Z$ be relatively closed,
$U=Z\setminus T\ne\varnothing$. Suppose the closure of $U$
in $Z$ is not compact. For the same pair of bases the
exact conditions on the two measurable profiles are those
of Theorem~\ref{flatspectrum} on $T$ and
\[
                      2/3\le p\le q\le1
                     \quad\text{a.e. on }U .
\]
They are necessary for $C^1$ submersions and sufficient
for a single smooth submersion onto $Z$ with flat set $T$.
\end{nextimage}

\begin{proof}
Necessity follows from Proposition~\ref{fibrepaths} and
Theorem~\ref{flatspectrum}. Work as there with $Z=(0,1)$
and $J=(a,1)$ after a target change and possible reflection.
On $J$ use the prescribed labels on both parts in the
construction of Theorem~\ref{flatspectrum}, instead of
extending by zero on $U$. All lower estimates for the
changed passages in that proof apply to every value in the
covered portions of the cells. The resulting lower bounds
therefore hold on $U$ too.

Make three choices in assembling the passages.
Take a locally finite cover of $U$ by open intervals with
compact closures in $U$, still locally finite in $U$ after doubling
and with the doubled closures in $U$. For example exhaust
each component by nested compact intervals and use finite
covers of successive closed layers, keeping the doubled
intervals clear of the layer two steps earlier. Take one
smooth bump positive on each covering interval and zero
outside, so small that all its affected outputs stay in
the doubled interval. Keep also the size and derivative
requirements in Theorem~\ref{flatspectrum}. At the joins,
choose amplitudes tending to zero, supported on one interval
per plateau including the adjoining flat ends, positive
throughout its interior. Finally keep all plateaux and
passages locally finite in $x$, with the same large gaps.
These choices leave the proof on $T$ unchanged.

Fix $v\in U$. Near this value all sufficiently late
passages are purely horizontal wherever they can give
values in the neighbourhood. Indeed late plateaux and
collars tend to $a$ or $1$, and local finiteness excludes
all late bumps. The admissible abscissae of these passages
therefore satisfy the same localization as in the proof on
$T$, now directly from the output window. The initial tail
tends to zero at its unbounded end. The remaining finitely
many earlier pieces can be enclosed, as far as this
neighbourhood is concerned, in a fixed compact abscissa
interval. If two pieces are used and the last index tends
to infinity, the argument with \eqref{flatfrost} and
the preceding gap still gives the impossible bound
$1/2\le C_v(i+1)2^{-i\sigma}$. On single late passages
the changes are exactly those already estimated in
\eqref{flatfraction}. The proof with the summable collars
and horizontal differentiation applies without alteration.

We give the local argument for the remaining compact
abscissa ranges, since a fixed earlier passage may have
nonzero transverse derivative. On them write
\[
       F(x,y)=g(x)+\psi(x)\tanh y_1,\qquad \psi\ge0.
\]
Exclude critical values of $g,g+\psi,g-\psi$ and the
values of $g$ at support endpoints of the bumps. This costs
a null set by the one-dimensional Sard theorem and countability.
Work on a countable exhaustion by compact abscissa intervals.
For rows with projected abscissae in a fixed such interval,
the scale $s$ is bounded by the horizontal span bound.
It must tend to zero. Otherwise pass to $s\ge c>0$.
If the $y_1$ intervals escape, the functions converge
uniformly on this compact range to $g+\psi$ or $g-\psi$
along a subsequence. All the projected abscissae must
approach finitely many regular roots. This contradicts
\eqref{flatfrost}. If the intervals stay bounded, at least
a third of the parent abscissa measure has sections retaining
at least a quarter of the transverse volume, by the half
volume condition. On those abscissae the image length
is at least $c'\psi(x)s$ for a fixed $c'>0$, by projection
onto $y_1$. Hence $\psi(x)\to0$ uniformly there, and the
same contradiction follows using the roots of $g=v$.

Pass to a limiting abscissa. Where $\psi$ vanishes on
a neighbourhood, horizontal differentiation applies.
Support endpoints were excluded. Where $\psi>0$, bounded
$y_1$ gives a uniform positive image-to-hull ratio locally.
It remains to consider $y_1$ escaping to one end. Write
$h=g\pm\psi$ for the limiting map, and work in a local
chart of its inverse about the regular value. In this
chart $P=h^{-1}\circ F$ satisfies, on the shrinking squares,
\[
 P_x=1+o(1),\qquad
 |P_{y_1}|=(1+o(1))w,\qquad w\longrightarrow0 ,
\]
where $w$ is the absolute vertical derivative at the lower
left corner. The relative estimate follows from the
positive smooth factor $\psi/|h'(P)|$ and the bounded
logarithmic derivative of $\operatorname{sech}^2 y_1$.
For the horizontal error, set $\sigma=\pm1$ at the chosen
end and $\Delta=\tanh y_1-\sigma$. On the shrinking square
$|\Delta|=\operatorname{sech}^2 y_1/(1+|\tanh y_1|)\asymp w$,
as $\psi$ stays bounded below. From
$h(P)=h(x)+\psi(x)\Delta$ one gets $|P-x|=O(w)$ and
\[
 P_x-1=\frac{h'(x)-h'(P)+\psi'(x)\Delta}{h'(P)}
       =O(w).
\]
Consequently after subtracting the lower left corner
value and dividing by $s$ the map is $x'+O(w)$ on the
unit square. In each injective chart use the transformed
test $h^{-1}(E\cap\operatorname{range}h)$ with $h$ restricted
to that chart.

For clarity the upper estimate is $2/3$ in this chart.
In the density argument preceding \eqref{nonflatweight},
at each fixed output the possible abscissae lie in an
interval of length at most $(1+o(1))w$. Indeed, if two
abscissae $\xi_1<\xi_2$ give the same normalized value at
heights $\eta_1,\eta_2$, compare first along the horizontal
segment at $\eta_1$ and then vertically at $\xi_2$. This
gives $(1-o(1))(\xi_2-\xi_1)\le(1+o(1))w$ independently
of the sign of $h'$. The inverse vertical
density is at most $(1+o(1))/w$. The same interval
discrepancy $o(w)$ thus bounds the ordinary density by
$(1+o(1))/a'$. In the marking argument translate the
horizontal parent by the observed displacement $O(w)$
in normalized units. Symmetric enlargement of all coarse
cells by $O(w)$ costs a relative $O(1/D')$. With constant
weight the two bounds of \eqref{nonflatweight} are now
$a'(1+o(1))$ for the part hit and $a'(1/2-o(1))$ for
the part missed. As before, only late stages can have
vanishing image-to-hull ratio. These estimates prove the
claim for either sign of the vertical derivative.
One may cover the regular branches of each of $g,g+\psi,g-\psi$
by countably many intervals of injectivity with compact
subintervals exhausting each chart. For a fixed test, the
union of the corresponding exceptional sets is null, since
the chart changes preserve null sets in both directions.
In particular the exceptional set is fixed before the
subsequence of escaping heights is chosen. A local change of target
preserves the exterior fractions in the limit by the proof
of Proposition~\ref{escapethreshold}. Thus the early pieces
contribute at most $2/3$ almost everywhere off a fixed
test, as required. Minimality gives both upper bounds.
\end{proof}

\paragraph{What happens if the nonflat range stays between flat values?}
There is an additional restriction in a natural subclass.
It comes from having a fixed horizontal distance to a flat
plane. The following argument does not require a uniform
bound on any derivative.

\begin{nextimage}[A restriction from horizontal sections]\label{confinedpair}
Suppose $\varnothing\ne U$ has compact closure in $Z$.
Assume that for almost every $v\in U$ there is $k_v<\infty$
such that for every sufficiently small $h>0$ and every
$y\in\R^{D-1}$ the set
\[
                 \{x: |F(x,y)-v|<h\}
\]
is a union of at most $k_v$ intervals. Then $p=q$ almost
everywhere on $U$. In particular this holds if every
horizontal section of $F$ is monotone. The conclusion still
holds if $k_v$ is replaced by $k_v(h)$ growing more slowly
than every positive power of $1/h$ as $h\downarrow0$.
\end{nextimage}
\begin{proof}
We first prove a local observation for any scalar submersion.
Use $\theta<1$ of \eqref{cubeprop}. At almost every
$v$ with $p(v)<1$ there are $\delta>0$, $A\ge2$ such that
every open cube $Q$ of side below $\delta$ with
$\diam F(Q)<\delta$ satisfies
\[
 |Q\cap\{|F-v|<h\}|>\theta |Q|
      \quad\Longrightarrow\quad F(Q)\subset(v-Ah,v+Ah)
                    \qquad (h>0).
 \tag{N9}\label{localspread}
\]
Otherwise, at a point where this fails take arbitrarily
small cubes, in both diameters, for which the ratio of
the farthest image distance from $v$ to $h$ is arbitrarily
large. The exceptional condition is measurable. For fixed $Q,h$
the preimage volume is lower semicontinuous in $v$ by
Fatou's lemma and the supremum distance is continuous.
For each integer use strict excess over that integer,
an arbitrary union of open conditions. Intersect over
the integers, also requiring both diameters to tend to zero.
Taking larger integer factors absorbs any equality at the
original stopping threshold. Write $L$ for that farthest distance
(the supremum). Then $L$ tends to zero and the image
interval has length at least $L-h$ inside $(v-L,v+L)$.
By \eqref{cubeprop} it is reached at any fixed height
$\lambda<1$ by the test $(v-h,v+h)\cap Z$, using sources
and images of arbitrarily small diameters as the cubes shrink.

More explicitly, if the exceptional set with $p<\lambda<1$
has positive measure for some rational $0<\lambda<1$, take
a bounded positive-measure subset and work at its density
points. At step $n$ require both diameters of the witnessing
rows below $1/n$ and $h/L<2^{-n-4}$. The symmetric intervals
of radius $L$ form a Vitali cover in a fixed bounded
enlargement of that subset, and can be restricted to
have at least $9/10$ of their length in the subset.
Take finitely many disjoint ones covering at least half
the subset in measure. The reached intervals cover a fixed
positive measure of the subset. In fact $L-h\ge(1-2^{-n-4})L$ and at most $L/5$ of
each symmetric interval lies outside the subset. Thus at
least a third of its length is both reached and in the
subset. The test costs are summable since the symmetric
intervals have bounded total length and the ratio of each
test length to its covering length is at most $2^{-n-4}$.
Reverse Fatou followed by the tail-union argument of
\eqref{vanishlocal} contradicts $p<\lambda$. This proves
\eqref{localspread}.

Here is a consequence at any such $v$. In cubes of a
fixed side $l<\delta$ where a fraction $\beta>0$ lies in
$\{|F-v|<h\}$, the entire cube has values within
$C_\beta h$ of $v$ for sufficiently small $h$. The constants
are independent of location. Indeed iterate the source
expansion in Proposition~\ref{cubegrowth} inside such a
cube $C$. At radius $u$ about $v$, start from each point
of $B=C\cap\{|F-v|<u\}$ and dilate $C$ from that point.
Stop when the fraction of the dilate in $B$ first drops
to $\theta'=(1+\theta)/2$, at first
maximum distance $2Au$ from $v$ on the closed dilate, or
at the whole cube, whichever comes first. The second stop,
including a tie, is impossible by \eqref{localspread}
when $4Au<\delta$. Indeed at a putative distance stop the
open dilate has fraction at least $\theta'>\theta$ over
the window of radius $u$ and its diameter in the target
is at most $4Au$. The conclusion of \eqref{localspread}
bounds the distance even on its closure by $Au$, a
contradiction. Every stopped open cube is therefore
in $\{|F-v|<2Au\}$. Unless the whole cube is reached,
the same disjoint selection increases the volume by a
factor at least $1+(1-\theta')5^{-D}$ at the next radius
$2Au$. Starting from $\beta$ gives the assertion in a
bounded number of steps. It also propagates along any
bounded number of successive cubes of side $l$ overlapping
in at least half their volume, using $\beta=1/2$ at the
subsequent steps.

In fact one obtains power decay, even without the section
hypothesis. Fix such a $v\in U$ and confine the horizontal
positions of the cubes of side $l$ to a bounded interval.
There are constants $C_1,u_0>0$ such that
\[
 \frac{|C\cap\{|F-v|<h\}|}{|C|}
      \le C_1 h^\alpha,\qquad
 \alpha=\frac{\log(1+(1-\theta')5^{-D})}{\log(2A)}>0
             \quad(0<h<u_0).
 \tag{N10}\label{confinedpower}
\]
Indeed a bounded number of overlapping horizontal translates
suffices to reach a fixed plane of a flat value different
from $v$. The propagation with $\beta=1/2$ shows that no
initial cube can lie entirely over $(v-u_0,v+u_0)$ for
$u_0$ small enough, since the final cube would have values
within a fixed multiple of $u_0$ of $v$. Reduce $u_0$ so
$4Au_0<\delta$. The volume must therefore grow by the stated
factor for at least $\lfloor\log(u_0/h)/\log(2A)\rfloor$
steps, proving \eqref{confinedpower}. Indeed, with
$g=1+(1-\theta')5^{-D}$ and $j=\lfloor\log(u_0/h)/\log(2A)\rfloor$,
the initial fraction is at most $g^{-j}\le g(h/u_0)^\alpha$.
An earlier whole-cube stop would put the cube inside the
forbidden window of radius $u_0$.

Suppose a sequence of shrinking images through $v$ uses
scales $s$ bounded below. All projected abscissae lie
in a fixed bounded interval. Indeed bracket $v$ by flat
values outside $\overline U$ and use \eqref{flatbarrier}
and the opposite limits of $f$ at the two ends proved in
Theorem~\ref{flatspectrum}. The horizontal span bound also
bounds $s$ above. Thus \eqref{confinedpower} holds, with
a different constant, on the enclosing cubes by a bounded
cover with cubes of side $l$.

Put $h$ equal to twice the image diameter. On at least one
third of the transverse cube the horizontal section retains
at least a quarter of the parent abscissa length. By
\eqref{confinedpower} and Fubini, on at least one sixth
of the transverse cube both this holds and the total
length in $\{|F-v|<h\}$ on the enclosing horizontal
interval is at most $C_2 s h^\alpha$. If that open set
on the interval has $k$ components of lengths $s l_i$,
\eqref{flatfrost} and concavity give
\[
       1/4\le C_3\sum_i l_i^\sigma
           \le C_3 k^{1-\sigma}(C_2 h^\alpha)^\sigma .
\]
Consequently, on this positive fraction of sections,
\[
            k\ge c\,h^{-\alpha\sigma/(1-\sigma)} .
 \tag{N11}\label{componentcost}
\]
The same lower bound is automatic for infinitely many
components. Intersecting with an interval cannot increase
the number of interval components. This contradicts even
the weaker growth hypothesis in the statement. Thus where
$p<1$ the images force the sources to shrink almost
everywhere under that hypothesis. Where $p=1$ equality
is immediate. Minimality gives the result.
\end{proof}

\section{A gap between the two rules in a confined range}

We now count components without assuming any upper bound
on their number. The components being counted belong to
horizontal sections of an inverse image of a target interval.
They need not be components of a cut.

\begin{nextimage}[Complexity of a witness]\label{cost25}
Let $F$ be a $C^1$ scalar submersion with nonempty $U$
relatively compact in $Z$. For almost every $v\in U$ with
$p(v)<1$ the following holds for every $s_0>0$. Consider any
row $V$ of either basis with $v\in F(V)$, scale $s\ge s_0$,
and enclosing cube $I\times Q$ of side $s$. Put
$h=2\diam F(V)$. For $h$ sufficiently small there is a
measurable set $Q'\subset Q$, $|Q'|\ge |Q|/6$, on which
simultaneously for $h\le u\le2h$ the component count satisfies
\[
 \begin{aligned}
 k_y(u)&=\#\{\text{components of }\{x\in I:|F(x,y)-v|<u\}\}\\
       &\ge \exp\{c_v\log^2(1/h)\}\qquad(y\in Q').
 \end{aligned}
 \tag{N12}\label{loggrowth25}
\]
There is also a variation bound
\[
       \frac1{|Q|}\int_Q\int_I |F_x(x,y)|\,dx\,dy
                  \ge c h\exp\{c_v\log^2(1/h)\}.
\]
The positive constants and the cutoff may depend on $v,s_0$ and $F$.
In particular $p=q$ almost everywhere on $U$ if for each
bounded interval $J$ one has
\[
 \sup_{a\in\R^{D-1}}\int_{a+(0,1)^{D-1}}\int_J
                               |F_x(x,y)|\,dx\,dy<\infty .
\]
\end{nextimage}

\begin{proof}
Use \eqref{confinedpower} with radius $2h$. On the same
fraction of transverse sections as in the argument for
\eqref{componentcost}, the window of radius $h$ carries
at least a quarter of the parent abscissa mass, while the
window of radius $2h$ has normalized length $O_v(h^\alpha)$.
The two conditions defining this set of sections are
measurable by Fubini and independent of $u$. The estimates
are uniform over rows with $s\ge s_0$ once $h$ is small.
Indeed the flat barriers confine the admissible abscissae
to a common bounded interval, and the horizontal span
bound confines $s$ to a compact subinterval of $(0,\infty)$.
The exceptional set of values can be taken from
\eqref{localspread} before choosing $s_0$. Cubes and
any fixed finite list of parent stages are excluded for
small $h$, since their normalized abscissa lengths have
a positive minimum. Thus the parent stage must tend to
infinity. Discard the columns, whose mass relative to
the parent tends to zero. On each such section the
window of any radius $u\in[h,2h]$ thus carries at least
$1/8$ of normalized ordinary mass. Call its normalized
abscissa set $L$, and write $k$ for its number of components.

Let $\rho_l$ be the mesh of the $l$th private mask of this
parent. Taking the empty earlier product in \eqref{imraw}
on a single grid cell gives $\rho_l\le2^{1-p(l)}\sigma_{p(l)}$,
since $|b\ind_{Z_{p(l)}}-1|\ge1/2$. Thus
$\rho_l\le2^{-l(l-1)/2}$, since $p(l)\ge l$ and
$\sigma_{p(l)}\le\rho_{l-1}$ with $\rho_0=1$. Take
$r=\lfloor\alpha\log(1/h)/(2\log b)\rfloor$.
If there are fewer than $r$ private masks, the ordinary
mass in $L$ is $O(b^r|L|)=o(1)$, impossible. Otherwise
enclose $L$ in cells at depth $r$. By balance of the remaining
masks and dropping the first $r$ conditions,
\[
         1/8\le C b^r (|L|+2k\rho_r).
\]
Indeed, in normalized coordinates $|L|\le C h^\alpha$.
The cells meeting $L$ have total length at most $|L|+2k\rho_r$.
On each, the proportion left by the last $M-r$ private
masks is at most $C b^{-(M-r)}$, whereas $|X_i|\asymp b^{-M}$.
Since $b^r|L|=O(h^{\alpha/2})$, finite $k$ must satisfy
\[
       \log k\ \ge\ \tfrac12 r(r-1)\log2-r\log b-O(1).
\]
This implies \eqref{loggrowth25} uniformly in $u$. Infinite
$k$ already satisfies that inequality.

For almost every $u$ each component except possibly one
contributes a distinct crossing of $|F-v|=u$ inside the
section. Here one can discard the critical values on that
section. Integrating in $u$ and using the one-dimensional
area formula bounds the integral of $k-1$ above by the
horizontal variation. Average over the transverse cube.
A bounded number of unit transverse cubes suffices since the
source scales stay between positive constants. This proves
the variation assertion. If $p<q$ on a set of positive
measure, take the simultaneous attaining tests of
Theorem~\ref{localclass} with costs tending to zero. Outside
each test, a sequence tending to the larger density cannot
have a subsequence with shrinking sources. This gives the
required witnesses. Their enclosing intervals lie in a
fixed bounded interval by the flat barriers and the upper
bound on scale. Since their scales also have a positive lower
bound, the uniform variation hypothesis bounds the mean
variation, contradicting its divergent lower bound.
\end{proof}

\paragraph{A weaker growth assumption for equality.}
In particular $p=q$ almost everywhere on $U$ if, for almost
every $v\in U$ and every bounded open interval $J$ with rational
endpoints, the number $k_{J,y}(h)$ of components of
$\{x\in J:|F(x,y)-v|<h\}$ satisfies
\[
 \log\!\left(1+\operatorname*{ess\,sup}_{y} k_{J,y}(h)\right)
                  =o\!\left(\log^2(1/h)\right).
\]
Indeed choose $J$ containing all the enclosing intervals in
a witnessing sequence as in the preceding proof. At each term
use \eqref{loggrowth25} at $u=h$ and the fact that restriction
to a subinterval never increases the count. For measurability,
$k_{J,y}(h)\ge m$ can be tested by $m$ ordered rational points
in the open sublevel set such that between consecutive points
the maximum of $|F(\cdot,y)-v|$ is at least $h$. The maximum
on each fixed closed segment depends continuously on $y$.
For example, even a bound by $\exp((\log(1/h))^{3/2})$
for all sufficiently small $h$ would suffice.

\paragraph{The full product estimate gives a stronger bound.}
Use the hypotheses and notation of Theorem~\ref{cost25}.
For the two families constructed in \cite{exact} one has,
on the same $Q'$ and for every $u\in[h,2h]$,
\[
 k_y(u)\ \ge\ \exp(c h^{-\alpha}),\qquad
 \frac1{|Q|}\int_Q\int_I |F_x(x,y)|\,dx\,dy
                       \ \ge\ \exp(c' h^{-\alpha}),
 \tag{N12a}\label{fullorder27}
\]
for sufficiently small $h$, with $\alpha$ from
\eqref{confinedpower} and $c,c'>0$. We give the additional
hypothesis explicitly. At private depth two we use the
product estimate in Lemma~\ref{flatcorrelation} with up to
$\lceil10b^M\rceil$ positions and unrestricted inactive
positions. The proof of \eqref{loggrowth25} used only
the single-map estimate \eqref{imraw} and balance.

\begin{proof}
For $y\in Q'$ let $L\subset(0,1)$ be the entire inverse
window on $I$ in normalized coordinates. Set $B_0=b^M$.
The two bounds on the section give
\[
 c_0 B_0^{-1}\le |X_i|/8\le |L\cap X_i|
                    \le |L|\le C h^\alpha.
\]
Thus $B_0\ge c_1h^{-\alpha}$ and in particular $M\ge2$
for small $h$.

Let $Z_1',Z_2'$ be this row's first two private masks.
Choose a cell $J_2$ of the second private grid inside
$Z_1'$. Such cells exist by nesting and positive balance.
Its length is $\rho_2$, and the second mask is constant
on its interior. At the global step $p(2)$ apply
\cite[Appendix~A.4 and Appendix~C.2, (12)]{exact} with
$n_*=\lceil10B_0\rceil$ positions. Use the identity as
the only active map with multiplier $b\ind_{Z_2'}$.
Use one inactive interval $J_2$ with no multipliers and
$n_*-2$ inactive identity maps each carrying the earlier
factor $b\ind_{Z_1'}$. There is no pair of active maps
to separate. The comparison before and after removal is
therefore
\[
 \begin{aligned}
 \tfrac12 b^{n_*-2}\rho_2
 &\le \left|\int_{J_2}(b\ind_{Z_1'})^{n_*-2}
                  (b\ind_{Z_2'}-1)\,dx\right|\\
 &\le 2^{-p(2)}\sigma_{p(2)}\le1 .
 \end{aligned}
\]
The lower estimate uses $b=3/2$. The same mesh bound also
follows directly from the raw interval tolerance
$2^{-p(2)}\sigma_{p(2)}/(K_{p(2)}b^{p(2)n_*})$ used to
construct these masks, by testing one cell with the identity
and $K_{p(2)}\ge1$.

For finite $k=k_y(u)$ the cell covering argument in the
preceding proof, now stopped at depth two, gives
\[
  1/8\le C b^2\big(|L|+2k\rho_2\big).
\]
The term involving $|L|$ tends to zero uniformly in $u$.
It follows that $k\ge c_2/\rho_2\ge c_3 b^{n_*-2}$,
which proves the first bound of \eqref{fullorder27}.
The infinite case is immediate. The area formula on each
good section and $|Q'|\ge |Q|/6$ give a lower bound
$h(\exp(c h^{-\alpha})-1)/6$ for the mean variation.
Decreasing $c$ to a positive $c'<c$ absorbs the prefactor.
\end{proof}

\paragraph{Using the specified mesh tolerances.}
With the raw interval tolerances used in \cite[Appendix~C.2,
(12)]{exact}, both estimates in \eqref{fullorder27} hold
even with $\alpha$ replaced by
$\alpha(1+\log_b 2)$. Indeed, at every private step
$p=p(l)$, $l\ge2$, the specified piece count
$K_p=1+2n_*+2n_*\sum_{q<p}(1+\rho(q)^{-1})$ includes the
reciprocal of the preceding global mesh $\rho(p-1)=\sigma_p$.
Testing the raw interval discrepancy on a single cell gives
\[
 \rho_l\le\frac{2^{1-p}\sigma_p}{K_p b^{p n_*}}
          \le \rho_{l-1}^2 b^{-n_*}.
\]
Here $\rho(q)$ denotes the global mesh and $\rho_l$ the
private one. For the first inequality test the identity
on the interior of a cell in \cite[Appendix~A.4, (4)]{exact}.
The absolute discrepancy there is at least $\rho_l/2$.
For the second, $K_p\ge1/\sigma_p$ and $\sigma_p\le\rho_{l-1}$.
Consequently
$\log(1/\rho_r)\ge(2^{r-1}-1)n_*\log b$ for $r\ge2$.
Choose $r=\lfloor\alpha\log_b(1/h)\rfloor-C_0$ with a
fixed sufficiently large integer $C_0$. The lower bound
$B_0\ge c_1 h^{-\alpha}$ ensures $r\le M$, and $r\ge2$
for small $h$. Taking $C_0$ larger if needed ensures
$C b^r|L|\le1/16$ in the cell covering estimate. Hence
\[
 \log k\ \ge\ \log(1/\rho_r)-r\log b-O(1)
       \ \gtrsim\ B_0\,2^r
       \ \gtrsim\ h^{-\alpha(1+\log_b 2)} .
\]
This holds on the same sections, simultaneously for $h\le u\le2h$.
The variation estimate follows by integration as before.
The exponent here refers to the particular $\alpha$ in
\eqref{confinedpower}. This refinement requires the specified
raw tolerances. The product estimate alone suffices for
\eqref{fullorder27}.

Consequently the equality $p=q$ almost everywhere on $U$
follows for these families under the weaker growth condition
\[
 \log\!\left(1+\operatorname*{ess\,sup}_y k_{J,y}(h)\right)
           =o(h^{-\delta})\quad\text{for every }\delta>0,
 \tag{N12b}\label{growth27}
\]
for almost every $v$ and every bounded open interval $J$
with rational endpoints. Indeed at an observer admitting
a witnessing sequence choose a rational $0<\delta<\alpha$
and one such $J$ containing all its enclosing intervals.
The estimate at $u=h$ holds on a positive-measure set for
each member of the sequence, contradicting \eqref{growth27}.
For instance a bound on the counts by
$\exp(\exp(\sqrt{\log(1/h)}))$ suffices. No matching
upper bound on the complexity of the example below is claimed.

The next construction shows why these restrictions do not
give equality in general. We use the original masks of the
two bases, without imposing any relation between the two
sequences of grids.

\begin{nextimage}[Confined nonflat values with distinct profiles]\label{confinedgap25}
For each $D\ge3$ there is a smooth scalar submersion
$F:\R^D\to\R$ onto the line with nonempty relatively compact
nonflat range $U$ and a nondegenerate interval $K\subset U$
on which, for both bases,
\[
                    p=2/3,\qquad q=1
              \qquad\text{almost everywhere}.
 \tag{N13}\label{confinedresult25}
\]
\end{nextimage}

\begin{proof}
Only three coordinates $x,y,z$ are used, with $x$ the
distinguished abscissa. In the construction a late parent
has most of its abscissae in a set of very small amplitude,
but one of its columns sees a large amplitude. Small copies
of other rows, including small copies of the same parent,
cannot exploit these low amplitudes in the same way.
We first prove the estimate that makes this distinction
uniform.

\paragraph{An amplitude on the abscissa line.}
Choose a late first-family parent $i$ with at least $L$
initial private rounds interleaved with common masks.
Use its first $L$ consecutive private depths, $L\le m$,
where $m$ is the number of initial common rounds. Write
$\rho_l$ for their meshes, $1\le l\le L$.
Extend the private masks periodically with period one.
Choose a fixed small $\tau>0$. On the cells omitted by
private mask $l$ take a smooth function $\phi_l$ between
zero and one, one except within distance $\tau\rho_l$ of
the endpoints, zero near the endpoints and zero on retained
cells. Use rescaled copies of a single function. Put
\[
        A_i(x)=2^{-L}+\sum_{l=1}^L2^{-l}\phi_l(x).
 \tag{N14}\label{amp25}
\]
Then $2^{-L}\le A_i\le1$ and $A_i=2^{-L}$ on $X_i$.
There is $x_i^*\in G_i$ with $A_i(x_i^*)\ge1/2$.
Indeed take a cell omitted by the first private mask
within a surviving first common cell. In its middle half
the later common masks and the masks of any prescribed
column, including its private suffix, have a point in
common. To justify the first step after taking the middle
half, use balance on the whole cell. More than half the
cell is retained by that step, leaving a whole finer cell
in the middle half by the mesh ratio. Continue by balance.
If intervening steps are unused, take a whole intervening
cell in the middle half first. The chosen column skips
all the initial private rounds. This proves the assertion
for $\tau<1/4$.

Here and below constants in the amplitude estimates are
independent of $L$ and the late parent. For a competing
first-family parent $G_j$, $0<s<1/2$, and $I=(a,a+s)$,
we claim
\[
 \sup_I A_i\ge c s,\qquad
 \frac{|\{x\in a+sG_j:A_i(x)<c\sup_I A_i\}|}
      {s|G_j|}<1/8
 \tag{N15}\label{ampbound25}
\]
for a fixed $c>0$. The second estimate holds also for the
unit interval prototype. We supply the details of the
scale dependence of the product test.

Let $k$ be the first $l$ with $\rho_l\le s$, putting
$k=L+1$ if needed. For any fixed integer $J\ge1$ with
$k+J\le L$ the proportion of a competitor lying in all
the retained masks of indices $k+1,\dots,k+J$ is
$\le C b^{-J}$, with $C$ independent of $J$.
For this estimate split at integer endpoints in $I$
if necessary, using the corresponding translated unit
intervals for the first position. Expand the competitor
as in the proof of \eqref{flataffine}, dropping the initial
common conditions in its column terms. In each normalized
product remove the steps in reverse order down to and
including the first of the $J$ selected steps. The preceding
global mesh for every removed step is at most $s$.
The two positions have scales $1$ and $s$, so their separation
is at least $1/2$ whenever both carry the current mask.
At the first selected step the preceding mesh is at
most $\rho_k\le s$, since selection begins at $k+1$.
Thus the product test used in \eqref{flataffine} costs
at most $2^{-p}s$ at every removed global step $p$,
even if the largest active scale there is one. For a
normalized enlarged competitor term $V_j$ and normalized
selected product $U$, this gives, on each unit piece $J_0$,
\[
  \int_{I\cap J_0} U(x)V_j((x-a)/s)\,dx
     \le s\int_0^1 V_j^{\,\mathrm{early}}(t)\,dt
                         +s\sum_{p\ge1}2^{-p}\lesssim s .
\]
Here $V_j^{\,\mathrm{early}}$ retains only the competitor
factors before the first selected step. Its integral is
bounded by balance. The split uses at most two pieces. The other position
has only its unit interval restriction left. Undoing the
normalizations gives the asserted bound by the nominal
mass sum in \eqref{flataffine}. Indeed the contributions
are multiplied by $b^{-J}$ and by the nominal masses of the
enlarged competitor terms, which sum to $O(|G_j|)$. Division
by $s|G_j|$ leaves $O(b^{-J})$ uniformly even when $i=j$.
For the interval prototype
one uses the same test with no competitor factors.

We also need the narrow endpoint strips where $\phi_l$
is not one on an omitted cell. For each of the $J$ masks
their union is contained, in competitor coordinates, in
periodic strips of relative width $2\tau$ and period
$d=\rho_l/s\le1$. For a late competitor first discard its
columns at a total cost $o(1)$ in probability. In its
normalized ordinary product drop the first private factor
of mesh $\le d$ at cost $b$, if such a factor occurs.
Remove the subsequent factors by \eqref{imraw}, keeping
all earlier factors except the dropped one. The strips
inside $(0,1)$ form at most $C/d$ intervals, and every
removed factor has preceding mesh $\le d$. The total
error is $O(2^{-p_*})$, with $p_*$ the competitor stage's
first global step. On each cell of the remaining product,
of length at least $d$, the strips occupy a fraction
$O(\tau)$. Its integral is bounded by balance. This
also handles the case of no dropped factor. For a finite
list of early competitors use the ordinary length estimate
$O(\tau)$ divided by their minimum parent length.

Choose $J$ first so that $C b^{-J}<1/32$. Choose the
late competitor cutoff so the combined column and
discrepancy errors are below $1/32$, then take $\tau$
small enough for all remaining strip errors together to
be below $1/32$. Consequently outside a fraction less than
$1/8$ at least one of the $J$ functions is one, so
$A_i\ge2^{-k-J}$. If $k+J>L$, the floor $2^{-L}\ge2^{-k-J}$ gives
the same lower bound everywhere. On $I$ the oscillation of
$A_i$ is $O_\tau(2^{-k})$. For $l<k$ sum
$C_\tau 2^{-l}s/\rho_l$ by the mesh ratios and bound
the remaining tail directly. Since $s\le C2^{-k}$,
these estimates give \eqref{ampbound25}. In using the
oscillation bound, if the supremum is more than twice
that bound all points are good. Otherwise the lower bound
$2^{-k-J}$ on the good part suffices.

\paragraph{A map of full rank.}
Take $K=[-1/8,1/8]$. At generation $n\ge3$ subdivide $K$
into intervals of length $h_n=2^{-n}$, with centres $c_i$.
For each centre use a distinct, successively later parent
as above with $L=L_i\ge4n$. Write $d_i=2^{-L_i}$.
Use disjoint intervals on the positive $y$-axis, in the
order of these choices, escaping to infinity. Each interval
has a central subinterval of length at least four. On this
subinterval set $c(y)=c_i$ and use the amplitude $A_i$.
Take a smooth cutoff $\chi_i(y)$ equal to one there and
zero outside the interval, with $0\le\chi_i\le1$ and
$|\chi_i'|+|\chi_i''|\le d_i$, by making the transition
regions long enough. Keep $c=c_i$ on the interval and a
unit collar, interpolate smoothly between successive constants
with bounded first two derivatives in the intervening gaps,
and use $c=0$ on the negative tail. Arrange $|c|\le1/8$.

Fix smooth $0\le\kappa,\psi\le1$ with $\kappa=1$ on
$[0,1]$, supported in $(-2,2)$, and $\psi=1$ on
$[-4,4]$, positive on $(-5,5)$ and zero elsewhere.
Take a smooth nondecreasing $f$ which vanishes on $[-3,3]$,
has $|f(x)|\ge4$ for $|x|\ge4$, is strictly increasing
with positive derivative for $|x|>3$, and tends to the
respective infinite endpoints. Put
\[
 \begin{split}
 A(x,y)&=1-\kappa(x)\sum_i\chi_i(y)(1-A_i(x)),\\
 F(x,y,z)&= f(x)+\psi(x)
      \left[c(y)+A(x,y)\{\sin P(y)+e\tanh z\}\right],
                       \qquad e=1/8 .
 \end{split}
 \tag{N16}\label{wave25}
\]
The unused coordinates do not occur in $F$. The derivative
$F_z$ is positive when $|x|<5$ and $F_x>0$ elsewhere.
The map is onto. Its nonflat values are exactly the image
of the strip $|x|<5$, a bounded open interval containing $K$.
A sufficiently small cube with an observer over $K$ lies
in $|x|<4$, since the bracket in \eqref{wave25} has absolute
value at most $5/4$ and $|f|$ is already larger near those
outer endpoints. We use $\psi=1$ throughout such cubes.

Write $\omega=P'$. Choose $\omega>0$ smooth, tending to
infinity at both ends, with $|\omega'|\le\omega$. On each
chosen interval and its unit collar take $\omega$ to be
a constant integer multiple of $2\pi$. Choose these constants
so large that on $|x|\le4$
\[
 \frac{1+\sum_{1\le|\beta|\le2}
       (|\partial^\beta A|+|\partial^\beta f|
                              +|\partial^\beta c|)}
                 {A\omega}\le 10^{-3}.
 \tag{N17}\label{fast25}
\]
Here derivatives are in $x,y$. Require also that the quotient tend uniformly to zero as
$|y|\to\infty$. This is possible because
$A\ge d_i$ throughout the $i$th interval and equals one
in the gaps. First choose the constants increasing, bounding
the required norms on each interval and allowing also for
the fixed bounds in gaps. Join their logarithms by smooth
steps of slope at most one, lengthening gaps as needed.
Use exponential growth with a smooth join on the negative
tail. Integrate $\omega$ to obtain $P$.

\paragraph{A fixed source scale.}
Within the central part of each interval take a unit
$y$-interval starting where $\sin P=-e$. The same identity
holds at its other endpoint. Use the parent of scale one
with abscissae $G_i$ and with $z\in(Z_i,Z_i+1)$, choosing
$Z_i$ large enough that $e(1-\tanh Z_i)<d_i$.
On the ordinary part the image lies in
$E_i=(c_i-2d_i,c_i+2d_i)$. Its source volume exceeds
half the parent for all our choices, by taking sufficiently
late stages. The two opposite extreme corners also have
images in $E_i$, regardless of the amplitudes there.
At $x_i^*$ a full vertical period sweeps out every value of
the assigned target interval. First keep a finite union of rational boxes inside
the ordinary open cell interiors, still of volume greater
than half the parent. The boundaries of these cells are
null and the volume inequality is strict. This core has
positive image length by openness and uses no constrained
column mass. For each such observer add tiny rational boxes
at its preimage and at the two corners, intersecting with
the parent. The corners use the actual horizontal endpoints
$\inf G_i,\sup G_i$ and the opposite endpoints in every
other coordinate. In these instructions rationality refers to
normalized coordinates. The additions can respect every
column slack, restore the diameter and have total image
length less than $1/n$ times the positive core image length.
By continuity they may be restricted to the interval of
radius $2h_n$ about $c_i$ in the target. Thus the test
fraction exceeds $1-1/n$ and the image diameter is at most
$4h_n$. The source diameter stays bounded below.
Since $\sum_i |E_i|\lesssim\sum_n 2^n2^{-4n}<\infty$,
tail unions give $q=1$ almost everywhere on $K$.

\paragraph{Rows seeing a positive portion of a period.}
Fix a measurable test $E$ and an observer $v\in K\setminus E$
of interval density zero for $E$. For the upper bound on $p$
consider a sequence through $v$ with \emph{both} diameters
tending to zero and positive limiting test fraction. Its
ratio of image length to hull length must vanish, since
the hull is a shrinking interval through $v$. Write
$s\to0$ for the source scale and $y_0$ for the lower
$y$-coordinate. We show first that such a sequence requires
$s\omega(y_0)\to0$.

Otherwise pass to $s\omega(y_0)\ge c_0>0$. Throughout the
$y$-interval the frequency is within factors $\exp(\pm s)$
of $\omega(y_0)$. In a fixed positive fraction of a vertical section
one cannot concentrate the sine in arbitrarily short
intervals relative to its amplitude. More precisely, discard
$|\cos P|<\epsilon$. The discarded relative length is
$O_{c_0}(\epsilon)$ by changing phase and counting periods,
including two possible partial ones. For fixed $x,z$ the
remaining intervals have derivative in $y$ of magnitude
at least $\epsilon A(x,y_0)\omega(y_0)/3$ for late rows.
Indeed $|A_y|\le A$ on the chosen intervals,
$c'=0$ there, and in the gaps $A=1$, $c'$ is bounded.
The number of remaining intervals is $O(1+s\omega(y_0))$.
Choose $\epsilon$ so the discarded length is at most
$s/8$. For an open section of length at least $s/4$ with
image $J$, summing the inverse derivative bounds on these
monotonicity intervals gives
\[
 \frac{s}{8}\le
       \frac{C(1+s\omega(y_0))\,|J|}
            {\epsilon A(x,y_0)\omega(y_0)}.
\]
Thus $|J|\ge c_1 A(x,y_0)$, even allowing for overlapping
images. The constants here may depend on $c_0$.

For a cut, a third of the parent abscissa mass retains at
least a quarter of the transverse volume. On such a section
one can fix the other variables and retain at least a
quarter of the $y$-length. By \eqref{ampbound25} one may
also insist on amplitude comparable to the supremum on
the enclosing horizontal interval, and at least $c_2s$.
Indeed at height $y_0$ the amplitude is
$1-\lambda(x)+\lambda(x)A_i(x)$ with
$\lambda=\kappa\chi_i$, or identically one. It dominates
$A_i$ and $1-\lambda$. In the nonconstant case choose a
retaining abscissa $x$ outside the exceptional eighth in
\eqref{ampbound25}. With $M_I=\sup_I A_i$ we have
$A(x,y_0)\ge c M_I\ge c^2s$ and
\[
 \sup_I A(\cdot,y_0)\le M_I+1-\lambda(x)+O(s)
                           \lesssim A(x,y_0),
\]
since $\lambda$ has a uniformly bounded $x$ derivative.
This proves the comparison also in the cutoff zones.
The entire hull has length at most a constant times that
supremum plus $O(s)$, using $|A_y|\le A$ and bounded
$f',c'$. Thus the ratio cannot vanish.

For a full parent, including the second family, one can
use the supremum over its actual abscissae. If the cube
meets the varying amplitude region it lies where $f=0$
and $c$ is constant, by the collars and $s\to0$. The hull
is then bounded by a constant times this actual supremum.
Else $A=1$. The section estimate alone now suffices.
Ordinary cubes have interval images. This explains why
no comparison between the two mask families is required.

\paragraph{Rows shorter than a period.}
Use a lower corner $(x_0,y_0,z_0)$ of the enclosing cube,
and write $F_0$ for its value, $A_0=A(x_0,y_0)$ and
$\omega_0=\omega(y_0)$. Derivatives without arguments in
the next display are at that corner. Define
\[
 \begin{gathered}
 H=s F_x,\qquad B=s(|F_y|+|F_z|)+A_0(s\omega_0)^2,\\
 R_s(\xi,\eta,\zeta)=
 \frac{F(x_0+s\xi,y_0+s\eta,z_0+s\zeta)-F_0-H\xi}{B}.
 \end{gathered}
 \tag{N18}\label{normal25}
\]
For $s\omega_0\to0$, after a subsequence $R_s$ converges
in $C^1$ on the unit cube to a polynomial $R$ of degree
at most two. For every fixed $\xi$ it is nonconstant in
$(\eta,\zeta)$. We verify the uniformity, including the
case of unbounded second derivatives. In the region
$\psi=1$ let $S=\sin P+e\tanh z$. Direct differentiation
gives
\[
 \begin{aligned}
 F_y-A\omega\cos P&=c'+A_y S,\\
 F_{yy}+A\omega^2\sin P
     &=c''+A_{yy}S+2A_y\omega\cos P+A\omega'\cos P .
 \end{aligned}
\]
On division by $A\omega$ and $A\omega^2$, respectively,
both right sides are smaller than $1/100$ in absolute
value, by \eqref{fast25}, $|S|\le9/8$, $\omega\ge10^3$
and $|\omega'|\le\omega$. Both ratios tend uniformly to
zero as $|y|\to\infty$.

When $|y_0|\to\infty$, $\omega/\omega_0\to1$ on the cube,
and $A/A_0\to1$ by \eqref{fast25} applied to $\log A$.
All Hessian entries except the $yy$ entry are
$o(A_0\omega_0^2)$ there by \eqref{fast25}. The $yy$
entry is
$-A_0\omega_0^2\sin P(y_0)+o(A_0\omega_0^2)$ uniformly,
since the phase variation is $o(1)$. Taylor's formula for
the function and its first derivatives therefore leaves
only the two transverse linear terms and this quadratic
term, up to $o(1)$ in \eqref{normal25}. Take limits of the
bounded coefficients. If the linear part disappears,
$B\sim A_0(s\omega_0)^2$ and $F_y/(A_0\omega_0)\to0$,
forcing $\cos P(y_0)\to0$. The quadratic coefficient
then has absolute limit $1/2$.

For bounded $y_0$ use compactness in $x,y$ and smooth
convergence of translates of $\tanh z$ even when $z_0$
escapes. Taylor expansion again has $o(1)$ remainder
in $C^1$ after division by $B\gtrsim s^2$. If the
quadratic scale divided by $B$ tends to zero the transverse
linear part survives. Otherwise $F_y\to0$ and
\eqref{fast25} implies $|\cos P(y_0)|<1/10$ eventually.
The $yy$ term is bounded away from zero relative to
$A_0\omega_0^2$, by the same derivative bounds and
$|\omega'|\le\omega$. Hence a nonzero $\eta^2$ coefficient
survives independently of $\xi$. This proves the claim.

\paragraph{The sharp upper bound at short scales.}
We give the density argument since merely bounding a vertical
density by a constant multiple of its mean would lose the
sharp fraction. For each fixed $\xi_0$ and $\epsilon>0$,
on some neighbourhood of $\xi_0$ the vertical laws of
$R_s(\xi,\cdot)$, after deleting less than $\epsilon$ of
the transverse volume, have a common bounded step-function
majorant $g$ for their densities, with $\int g\le1+\epsilon$.
This holds for all sufficiently late indices. To see it,
the transverse gradient of $R(\xi_0,\cdot)$ is nonzero
almost everywhere by the polynomial assertion. Keep finitely
many disjoint rectangles of regularity with total volume
greater than $1-\epsilon$. On each box one transverse
partial derivative has fixed sign and magnitude bounded
below on the closure. Integrate first in that variable.
At $\xi_0$ the inverse density on the resulting interval is
continuous up to both ends. Uniformly in the other variables
the endpoint functions and the inverse weights on the closed
intervals vary continuously, using projection to the nearer
endpoint for extension. More explicitly, on a box where
the chosen partial derivative is bounded below in modulus by
$\gamma>0$, a perturbation of size $\delta$ in the function
moves the clamped inverse by at most $2\delta/\gamma$.
This follows by projecting the target point onto each range
interval and applying the mean value theorem. Uniform
continuity of the limiting derivative on the closed box,
together with $C^1$ convergence, now gives uniform convergence
of the extended reciprocal derivatives. For nearby $\xi$ and late indices
one may thus enlarge these intervals by $\delta$ on each
side and the extended weights by $\delta$, for any fixed
small $\delta>0$. Integrating in the remaining variables
costs $o(1)$ excess as $\delta\downarrow0$. For an explicit
step majorant replace each enlarged interval by all cells of
a fine common output grid it meets and on each use the
supremum of the extended weight. The endpoint loss is at
most two cell lengths times a uniform bound and the weight
error tends uniformly to zero. Sum over boxes, taking
$\delta$ and the mesh small enough. The discarded transverse
set may be fixed throughout this neighbourhood. Use a finite
subcover in $\xi$.

If $|H|/B$ stays bounded, a vertical section retaining at
least half the transverse volume has image length $\gtrsim B$.
Indeed at least $1/2-\epsilon$ of the transverse volume
survives the deletion. Use $\epsilon<1/4$ and divide this
mass by the maximum of the finitely many $L^\infty$ norms
of the density majorants, then rescale by $B$. The hull is $O(B)$,
a contradiction. Thus $w=B/|H|\to0$. Normalize by the
signed $H$ to obtain
\[
                   \xi+\operatorname{sgn}(H)wR_s .
\]
Some horizontal section has length at least $|G_i|/2$
in normalized coordinates. Its derivative in the last
display is $1+O(w)$ uniformly, while the hull has bounded
length. The vanishing length ratio therefore forces
$|G_i|\to0$ and the stages escape. As in \eqref{nonflatweight}
put $D'=\min(2^{p_*/2},w^{-1/2})$ for the first global step
$p_*$ of the stage. Take $k$ to be the last private depth
having preceding mesh at least $D'w$, or zero if none, and
put $a'=b^{-k}$. In this paragraph the ordinary probability
is $|X_i|^{-1}\ind_{X_i}(\xi)\,d\xi$ times unit transverse
volume. Restrictions to the cut and all subsequent deletions
are made without renormalization. At a fixed normalized
output $u$ the contributing $\xi$ satisfy $|\xi-u|\le Cw$,
where $C$ bounds $\|R_s\|_\infty$.
For all late indices this entire interval intersected with
$[0,1]$ is covered by one of the neighbourhoods above, by
the Lebesgue number property. To avoid choosing the deletion
after fixing $u$, partition the $\xi$ interval into finitely
many subintervals lying in these neighbourhoods, with a
positive margin to their relative boundaries. On each
subinterval use its own deletion. This fixes the entire
partition and the deleted sets for this subsequence and
$\epsilon$ before estimating a single output density. Away from the $Cw$-neighbourhood
of a partition endpoint the ordinary image density after
deletion is bounded by
\[
 \frac{1+o(1)}{a'}\int_0^1 U_f(\xi)
     \frac1w\,g\left(\operatorname{sgn}(H)(u-\xi)/w\right)d\xi
            \le \frac{1+\epsilon+o(1)}{a'} .
\]
Indeed $|X_i|\sim b^{-M}$, so dropping the first $k$
mask conditions bounds the ordinary probability density
in $\xi$ by $(1+o(1))U_f/a'$. Here $U_f$ is the product
of the $M-k$ normalized fine private factors. Its interval
discrepancy is at most $2^{1-p_*}D'w=o(w)$ by \eqref{imraw}.
The integral against each fixed step of $g$ therefore
changes by $o(1)$ on replacing $U_f$ by one, uniformly
in $u$ even at the two ends of the unit interval.
There are only finitely many steps for fixed $\epsilon$.
Discard also abscissae within $3Cw$ of partition endpoints.
The extra loss tends to zero in ordinary probability by
interval discrepancy, and no output from these remaining
abscissae is near an endpoint. Thus a mass at least
$1/2-\epsilon-o(1)$ survives on the ordinary part of
the cut, including the case of a full parent.

For almost every observer off a fixed test, the marking
argument of \eqref{nonflatweight} now applies with constant
weight. Explicitly, write $v=F_0+H(\xi_*+\delta_*)$
at the observed source point, where $|\delta_*|\le Cw$.
The comparison row $F_0+H(G_i+\delta_*)$ contains $v$
and shrinks since $H=sF_x$ and the normalized image has
span bounded below. For the latter assertion project onto
a retaining horizontal section and use the span bound
and the derivative $1+O(w)$. In particular $|H|\to0$
even if $F_x$ is unbounded. Use horizontal parents and
their reflections according to the sign of $H$. For each
rational $\xi_0>0$ choose $l$ so the observer is outside
$O_{\xi_0,l}$ defined in the proof of \eqref{nonflatweight}.
Differentiation of these countably many indicators by both
horizontal families and their reflections gives a marked
fraction $o(1)$ for almost every such observer. The
comparison displacement is $O(w)$ in normalized coordinates. The image of every coarse cell is in its
symmetric $Cw$-enlargement. Hence the hit length in the
ordinary enclosure is $o(a')$ and the column contribution
is at most $a'(1+o(1))$, by the same balances as in
\eqref{imprivate} and \eqref{imhit}. If $k=0$, the preceding density
bound with $a'=1$ and $\epsilon<1/4$ gives a positive
lower bound for the normalized image length while the hull
length stays bounded. Thus depth zero cannot occur along
an infinite subsequence. The missed length is at least
\[
                a'\left(\frac{1/2-\epsilon}{1+\epsilon}
                                   -o(1)\right).
\]
Letting $\epsilon\downarrow0$ gives the upper fraction
$2/3$. This limit may be taken through $\epsilon=1/j$,
$j\ge5$. The exceptional sets used in marking are those of
ordinary intervals and the two reflected or unreflected
horizontal families, independent of which subsequence or
vertical polynomials were chosen. This proves $p\le2/3$
almost everywhere on $K$ by Theorem~\ref{localclass}.
The reverse inequality follows from
Proposition~\ref{fibrepaths}, since $T\ne\varnothing$ and
$K\subset U$. This finishes \eqref{confinedresult25}.
\end{proof}

\clearpage
\section*{What the confined example leaves open}
The fixed-scale rows of the construction have precisely
the sort of exceptional abscissae required by
\eqref{confinedpower} and \eqref{componentcost}.
The lower bounds \eqref{loggrowth25} and \eqref{fullorder27}
quantify how many components the inverse windows must have. Their short competitors satisfy a different
estimate because their placement scales separate in
\eqref{ampbound25}. This proves existence of a gap in every dimension
$D\ge3$. Two different questions remain.

\smallskip
\noindent\emph{The planar case.}
Can a smooth scalar submersion of $\R^2$ with nonempty
$U$ relatively compact in its range have $p<q$ on a set of
positive measure? In \eqref{wave25} the $z$ derivative is
strictly positive throughout the oscillating region. Dropping
this variable leaves critical points. Indeed, on an open
ordinary cell in a central interval, $f=0$, $c$ is constant
and $A=d_i$. At an extremum of $\sin P$ both derivatives
of the reduced map vanish. A planar construction would have
to preserve rank there or use a different mechanism.

\smallskip
\noindent\emph{Prescription on a confined set.}
Given an open interval $Z$ and a nonempty relatively compact
open set $U\subset Z$, which measurable pairs
$2/3\le p\le q\le1$ on $U$ arise from a smooth scalar
submersion with exactly this nonflat set? The values on
$Z\setminus U$ are fixed almost everywhere by
Theorem~\ref{flatspectrum}. Theorem~\ref{confinedgap25}
prescribes a pair on one interval for a constructed $U$.
Controlling the other values for a specified $U$ is an
additional requirement.

\section*{Acknowledgments}
The author conceived the research and devised its mathematical
framework. AI tools were used to assist with mathematical
deductions and manuscript preparation.

\renewcommand{\bibliofont}{\fontsize{9.2}{10.9}\selectfont}

\end{document}